\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.04in,headheight=15pt,headsep=19pt,footskip=30pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,enumitem}
\usepackage{xcolor,fancyhdr,titlesec,needspace}
\usepackage[unicode]{hyperref}
\usepackage{bookmark}
\definecolor{ink}{HTML}{162E41}
\definecolor{teal}{HTML}{005E62}
\definecolor{grayblue}{HTML}{405668}
\hypersetup{colorlinks=true,urlcolor=teal,linkcolor=teal,citecolor=teal,
  pdftitle={Superlinear and subcubic bounds for positive intersections of a trinomial and an m-nomial},
  pdfauthor={Alexander Whatley},pdfsubject={Real algebraic geometry and fewnomials},
  pdfkeywords={fewnomials, positive solutions, trinomials, Wronskians, real zeros},
  bookmarksopen=true,bookmarksopenlevel=1,bookmarksnumbered=true}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\setlist{leftmargin=1.75em,itemsep=2pt,topsep=4pt}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection}{.65em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{teal}}{\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{16pt plus 3pt minus 2pt}{6pt}
\titlespacing*{\subsection}{0pt}{11pt plus 2pt minus 2pt}{4pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}\newcommand{\Z}{\mathbb Z}
\newcommand{\ord}{\operatorname{ord}}\newcommand{\dist}{\operatorname{dist}}
\newcommand{\diam}{\operatorname{diam}}\newcommand{\Var}{\operatorname{Var}}
\newcommand{\im}{\operatorname{Im}}\newcommand{\re}{\operatorname{Re}}
\newcommand{\dt}{\mathcal D}\renewcommand{\wr}{\operatorname{Wr}}
\newcommand{\abs}[1]{\left|#1\right|}\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\der}{\partial_z}
\newcommand{\scount}{\operatorname{sc}}
\newcommand{\Vol}{\operatorname{vol}}
\newcommand{\arx}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:#1}}}
\newcommand{\doilink}[1]{\mbox{\href{https://doi.org/#1}{doi:\,#1}}}
\newcommand{\I}{\mathrm i}
\newcommand{\eps}{\varepsilon}
\newcommand{\stephead}[1]{\par\addvspace{5pt}\Needspace{3\baselineskip}\noindent\textbf{#1}\enspace\ignorespaces}
\newcommand{\guide}[3]{\ref{#1}--\ref{#2}& #3 & \pageref{#1}\\}
\title{Superlinear and subcubic bounds for positive intersections of a trinomial and an \(m\)-nomial}
\author{Alexander Whatley}
\date{December 13, 2026}
\makeatletter
\renewcommand{\maketitle}{%
  \thispagestyle{plain}
  \begin{center}
  {\color{ink}\fontsize{18}{22}\selectfont\bfseries
   Superlinear and subcubic bounds for positive\\[2pt]
   intersections of a trinomial and an \(\boldsymbol{m}\)-nomial\par}
  \vspace{9pt}
  {\large\@author\par}
  \vspace{3pt}
  {\small\@date\par}
  \end{center}
  \vspace{3pt}}
\makeatother
\renewenvironment{abstract}{\begin{list}{}{\leftmargin=1.6em\rightmargin=1.6em}\item\relax\small\noindent\textbf{Abstract.}\enspace}{\end{list}}
\begin{document}
\maketitle
\begin{abstract}
How many times can two plane curves meet in the positive quadrant if one equation has three terms and the other has \(m\)? Let \(N(3,m)\) be the largest possible number of isolated intersections. We prove
\[
     c\,m\log m \ \le\ N(3,m)\ \le\ C\,m^{11/4}(\log(em))^{19/8}
\]
for all sufficiently large \(m\). Earlier general lower bounds grew linearly and upper bounds grew cubically. For the lower bound we construct integer polynomials with nonsingular intersections. By grouping terms in a binary tree, we use the same terms to produce sign changes on several disjoint intervals. For the upper bound we allow arbitrary real exponents. We stop the usual sequence of differentiations early, count zeros for groups of terms separately and bound how often the same polynomial roots enter these counts.
\end{abstract}

\section{The two bounds}\label{intro}
Consider two equations in \(X,Y>0\). A term is \(cX^aY^b\) with \(c\ne0\) and \(a,b,c\in\R\). Count distinct exponent pairs in each equation after collecting like terms. Following Li, Rojas and Wang \cite{LRW}, let \(N(3,m)\) be the supremum of the number of isolated positive solutions when the two equations have exactly three and \(m\) terms. We count each isolated point once, even if the two gradients there are linearly dependent. In particular, the upper bound includes isolated singular intersections. The lower bound already holds if one counts only nonsingular solutions of ordinary polynomial systems. All logarithms are natural unless a base is indicated.

\begin{theorem}[Lower bound]\label{lower}
For each \(0<c<1/(120\log 2)\) and all sufficiently large \(m\), there are integer polynomials \(X^d+Y-1\) and \(Q(X,Y)\), with \(d\ge1\) and exactly \(m\) terms in \(Q\), having at least \(c\,m\log m\) positive intersections. The gradients at these intersections are linearly independent. In particular,
\[
              \liminf_{m\to\infty}\frac{N(3,m)}{m\log m}
                     \ \ge\ \frac{1}{120\log 2}.
\]
\end{theorem}

\begin{theorem}[Upper bound]\label{main}
For \(a_i,b_i,c_i\in\R\), suppose
\[
         F(x)=\sum_{i=1}^n c_i x^{a_i}(1-x)^{b_i},\qquad 0<x<1,
\]
is not identically zero. Its number of zeros, counted with multiplicity, is at most
\(C n^{11/4}(\log(en))^{19/8}\) for an absolute constant \(C\). Consequently,
\[
                      N(3,m)\le C' m^{11/4}(\log(em))^{19/8}.
\]
\end{theorem}

\clearpage
\subsection{Comparison with earlier results}\label{previous}
The first two rows give constructions. The next three give upper bounds for systems with finitely many positive intersections. In the last row the constants \(c,C>0\) are independent of the degrees.

\begin{center}
\small
\renewcommand{\arraystretch}{1.24}
\begin{tabular}{@{}lcc@{}}
\toprule
Source & Lower bound & Upper bound\\
\midrule
Gomez, Niles and Rojas \cite[Thm.~1]{GNR} & \(2m-1\) & \\
Besevic \cite[Thm.~3]{Besevic} & \(3m-4\) & \\
Koiran, Portier and Tavenas \cite[Cor.~16]{KPT} && \(\tfrac23m^3+5m\)\\
M\"uller and Regensburger \cite[Thm.~10]{MR} && \(\tfrac13m^3-m^2+\tfrac83m-2\)\\
El Hilany and Tavenas \cite[Thm.~1.1]{ET} && \(\tfrac13m^3-\tfrac32m^2+\tfrac{25}6m-3\)\\
\midrule
This paper, for large \(m\) & \(c\,m\log m\) & \(C\,m^{11/4}(\log(em))^{19/8}\)\\
\bottomrule
\end{tabular}
\end{center}

The first construction works for \(m\ge3\). The recent preprint \cite{Besevic} reports the second for \(m\ge4\). Li, Rojas and Wang \cite[Thm.~1]{LRW} had proved \(N(3,3)=5\) and \(N(3,m)\le 2^m-2\) for \(m\ge4\). The Wronskian method of \cite{KPT} brought the upper bound down to a polynomial. The refinements in \cite{MR,ET} retained the cubic power.

The improvements here concern growth as \(m\) tends to infinity. Indeed,
\[
            \frac{N(3,m)}{m}\longrightarrow\infty,
             \qquad  \frac{N(3,m)}{m^3}\longrightarrow 0 .
\]
For the second limit we use \((\log(em))^{19/8}=o(m^{1/4})\). The logarithmic factor remains in our estimate. The constants in the proof are large, so the displayed bounds give little information for small \(m\).

\subsection{Why one variable suffices}\label{reduction}
Suppose the trinomial has a positive zero. One term has sign opposite to the other two. Divide through by its absolute value and rearrange to obtain \(x+y=1\), where \(x,y\) are positive multiples of monomials in \(X,Y\). If the three exponent pairs are noncollinear, the map from \((\log X,\log Y)\) to \((\log x,\log y)\) is invertible and affine. The second equation becomes a sum of at most \(m\) monomials. Substituting \(y=1-x\) gives the function in Theorem~\ref{main}. If the function vanishes identically, the whole curve consists of solutions and none is isolated. This reduction is from \cite{LRW}.

For collinear exponent pairs, division by a monomial leaves an equation in one monomial coordinate. Complete it to two invertible coordinates. The first equation has at most two positive roots. On each resulting line the second equation has at most \(m-1\) positive roots unless it vanishes identically there, in which case the line contributes no isolated points. Both estimates follow by taking logarithms of the variable, dividing by the first exponential, differentiating and using Rolle's theorem inductively.

There is a useful distinction here. For integer exponents on \(x+y=1\) there are at most \(2m-2\) isolated positive intersections. Indeed put \(x=u/(1+u)\), clear a common power of \(1+u\) and apply Avenda\~no's coefficient bound \cite[Prop.~7]{Av} and Descartes' rule of signs. A common monomial first clears any negative integer exponents. In Theorem~\ref{lower} the substitution \(x=X^d\) introduces fractional powers. This explains why the linear bound for the line does not apply to our construction.

\clearpage
\section{A construction with many sign changes}\label{construction}

We prove Theorem~\ref{lower}. The main difficulty is to make the same terms contribute to the root count more than once. We first explain how to give each term a starting time. We then arrange those times so that the terms already present produce a new sequence of sign changes whenever a group is half complete.

\subsection{From prescribed signs to polynomial intersections}\label{switch}

Consider a sum of \(M\) real exponential terms, each with its own starting time,
\[
                        L(t)=\sum_{\tau_i<t}c_i e^{a_i t}.
\]
We sample \(L\) at finitely many times different from the \(\tau_i\), always obtaining nonzero values. We count intervals between samples of opposite signs, with no start in the interval and with disjoint interiors. In particular we never count a jump of \(L\) as a zero.

\begin{lemma}\label{realize}
If there are \(R\ge1\) such intervals, then for each \(m\ge M\) two integer polynomials of the form in Theorem~\ref{lower} have at least \(R\) nonsingular positive intersections.
\end{lemma}

\begin{proof}
Translate all times to be positive, absorbing the translation into the coefficients. Replace the \(a_i\) by distinct rational numbers and the \(c_i\) by nonzero rationals, keeping the finitely many strict signs. For a large positive integer \(p\) set
\[
     x=e^{-pt},\qquad y=1-x,\qquad B_i=\lfloor e^{p\tau_i}\rfloor .
\]
Use one monomial \(c_i x^{-a_i/p}y^{B_i}\) for the \(i\)th term. Its first power gives exactly \(e^{a_i t}\). The second acts as a switch, since at any fixed sample
\[
         -B_i\log(1-e^{-pt})\sim e^{p(\tau_i-t)}\qquad(p\to\infty).
\]
Thus \(y^{B_i}\) tends to zero before the start and to one after it. A single finite \(p\) preserves all signs.

Choose \(d\) to clear the denominators of the exponents \(-a_i/p\) and put \(x=X^d,\ y=Y\). Multiplying by a power of \(X\) gives an ordinary polynomial \(Q\). Its \(M\) monomials are distinct because the rates are distinct. Add \(m-M\) new monomials with sufficiently small nonzero rational coefficients. This preserves the signs on \(Y=1-X^d\). The change of variable \(X=e^{-pt/d}\) is strictly monotone, so the intervals still have disjoint interiors.

To ensure simplicity choose one term of \(Q\) and divide the restriction \(Q(X,1-X^d)\) by its monomial \(X^u(1-X^d)^v>0\). The resulting rational function takes both signs. Its derivative therefore has only finitely many zeros in \((0,1)\). Changing the chosen coefficient by a rational number \(\delta\) translates the function by \(\delta\). Choose \(\delta\) small enough to preserve the support and signs, avoiding the negatives of the finitely many critical values. Every zero in the interval is then simple. On the graph, the Jacobian determinant of \(X^d+Y-1\) and the adjusted \(Q\) equals
\[
                         -\frac{d}{dX}Q(X,1-X^d).
\]
It is nonzero at these zeros. Clearing coefficient denominators finishes the construction.
\end{proof}

\subsection{How one set of terms contributes at many levels}\label{treeexample}
Let \(D=2^H\) and let \(S\) be an integer with \(S\ge4D^2\log(2D)\). Form \(D\) groups of \(S\) terms each, in order. Join adjacent pairs, then adjacent pairs of pairs, and so on. This gives a binary tree with the full group at depth zero and the \(D\) smallest groups, called leaves, at depth \(H\). We use two copies of the tree and subtract their sums, using \(2DS\) terms in all. Corresponding leaves in the copies start together, from left to right.

The gap between two successive starts marks the completion of the left half of exactly one group. In that gap write the leaves already started as a union of maximal complete subtrees. Their sizes are the decreasing powers of two in the binary expansion of the number of leaves started, multiplied by \(S\). The last subtree is the left half just completed.

For example, with eight leaves the following table shows which group we use in each gap. Group sizes in the middle column are in units of \(S\).
\begin{center}
\small
\begin{tabular}{@{}ccc@{}}
\toprule
Leaves started & Sizes of completed groups & Leaves used in this gap\\
\midrule
1 & 1 & 1\\
2 & 2 & 1--2\\
3 & \(2+1\) & 3\\
4 & 4 & 1--4\\
5 & \(4+1\) & 5\\
6 & \(4+2\) & 5--6\\
7 & \(4+2+1\) & 7\\
\bottomrule
\end{tabular}
\end{center}
The terms of leaf 1, for instance, belong to the groups used after 1, 2 and 4 starts. At every depth the left halves contain \(DS/2\) terms of one copy altogether. We will obtain at least \((s-1)/10\) sign changes in the gap belonging to a left half of size \(s\), simultaneously for all gaps when \(D\) is large. This is the source of the logarithm.

Two small parameters serve different purposes. We choose weights so a completed group of size \(s\) first contributes at order \(\eps^{s-1}\). The smallest completed group then determines the sign whenever its leading coefficient is nonzero. A second parameter \(\lambda\) measures the difference between the two copies. We arrange for the leading coefficient of that difference to oscillate at specified times. We choose the sample times first, then \(\lambda\), and finally \(\eps\).

\subsection{Weights for a completed group}\label{weights}
For the two roots of \((X-u)(X-v)\), the reciprocals of the derivatives at the roots are \(1/(u-v)\) and \(1/(v-u)\). They sum to zero. We use the same cancellation at every level, with the roots allowed to move.

Write \(T_k(\cos\theta)=\cos(k\theta)\) for the Chebyshev polynomials and put \(B(X)=2T_S(X-2)\). Both copies start with the same real analytic function \(Y_0(w)\) near zero. For a group at depth \(j-1\) give its children the two solutions of
\[
        Q_j(Y_j,w)=Y_{j-1}(w),\qquad Q_j(y,w)=2y^2-1-\Delta_j(w).
\]
The first copy uses small real analytic shifts \(\Delta_j\). In the second they are zero. We choose \(Y_0\) in Section~\ref{poles} so that with zero shifts the values at \(w=0\) are distinct at each depth, belong to \((-1,1)\), and are nonzero at positive depths. The same properties hold for small shifts. The two square roots defining the children then give analytic functions near zero.

For fixed \(w\) compose the quadratics, starting with \(Q_H\) on the inside, to form
\[
        P(X,w)=Q_1\circ\cdots\circ Q_H(B(X))-Y_0(w),
\]
where the second input of each \(Q_a\) is \(w\). At \(w=0\) each leaf gives \(S\) distinct roots in \((1,3)\) from \(B(X)=Y_H(0)\). Indeed \(\cos(S\theta)\) takes the prescribed value \(Y_H(0)/2\) once on each of its \(S\) monotone pieces in \((0,\pi)\). All \(DS\) roots of \(P(X,0)\) are simple since the subsequent derivatives \(4Y_j(0)\) are nonzero.

For a group \(b\) at depth \(j\), write \(Y_a\) for the successive values on the path to it. Its size is \(s=S2^{H-j}\). Define
\[
 G_b(w)=\prod_{a=1}^{j}\frac{1}{4Y_a(w)},\qquad
 P_b(X,w)=\frac{Q_{j+1}\circ\cdots\circ Q_H(B(X))-Y_j(w)}{A_j},
\]
where the empty composition leaves \(B(X)\) unchanged. The leading coefficient \(A_j>0\) of the numerator is the same in both copies. Thus \(P_b\) is monic of degree \(s\). At each root of \(P_b\), the quotient \(P/P_b\) equals \(A_j/G_b\). This follows by factoring the upper composition at its input \(Y_j\) and using the chain rule.

Now set \(w=\eps X\). For small positive \(\eps\) the implicit function theorem continues the simple roots to real roots \(x_i\) of \(P(X,\eps X)=0\). Use the rates and weights
\[
      a_i=\eps x_i,\qquad
      c_i=\left(\left.\frac{d}{dX}P(X,\eps X)\right|_{X=x_i}\right)^{-1}.
\]
The derivative includes the change in the second input. Apply the minus sign for the second copy after computing its weights.

\begin{lemma}\label{contribution}
In either copy, before the overall sign is applied, the contribution of a completed group at any fixed time \(t\) is
\begin{equation}\label{lores}
 \sum_{i\in b}c_i e^{\eps x_i t}
   =\frac{\eps^{s-1}}{A_j}[w^{s-1}]\big(e^{tw}G_b(w)\big)+O(\eps^s).
\end{equation}
Here \([w^k]\) means the coefficient of \(w^k\) in the Taylor series at zero.
\end{lemma}
\begin{proof}
Take small disjoint circles around the original roots of the group. On each, integrate
\[
                     \frac{e^{\eps Xt}G_b(\eps X)}{A_jP_b(X,\eps X)}
\]
counterclockwise and divide by \(2\pi\I\), where \(\I^2=-1\). Each circle encloses precisely the corresponding moved root for small \(\eps\). The quotient identity above shows that the residue there is \(c_i e^{\eps x_i t}\). The sum of the integrals with this normalization is the left side of \eqref{lores}.

Expand in \(\eps\) on the fixed circles. Apart from \(1/A_j\), the coefficient of \(\eps^k\) is
\[
 X^k[w^k]\frac{e^{tw}G_b(w)}{P_b(X,w)}
  =X^{k-s}[w^k](e^{tw}G_b(w))+O(X^{k-s-1})\qquad(X\to\infty).
\]
It is rational in \(X\), with possible finite poles only at the original roots of the group. The sum of its residues there equals the coefficient of \(X^{-1}\) in the expansion for large \(X\), as one sees by partial fractions. This coefficient is zero for \(k<s-1\) and has the required value for \(k=s-1\).
\end{proof}

In each gap all the earlier completed groups are larger than the last one. By \eqref{lores} they contribute only higher powers of \(\eps\). It remains to prescribe the signs of the difference of the two leading coefficients for that last group.

\subsection{A conjugate pair of poles for each gap}\label{poles}
We want the difference between the two copies to produce a cosine in each gap.
The reason for introducing complex numbers is the identity
\(e^{\I rt}+e^{-\I rt}=2\cos(rt)\).
We will extract a Taylor coefficient by integration. Two poles at \(\pm\I r\)
will supply these two exponentials. The other possible poles must cancel.
The following choice of \(Y_0\) lets us arrange this for every gap at once.

Number the gaps between successive leaves by \(n=1,\ldots,J=D-1\).
Put \(R_n=(1000D)^n\), \(\gamma=(1000D)^{-4}\), and
\(\eta=e^{\pi\I/(4D)}\). Set
\begin{equation}
 g(z)=\gamma\sum_{n=1}^{J}\frac{R_n^2}{z+R_n^2},\qquad
 W(w)=\eta\,\frac{1+\I g(w^2)}{1-\I g(w^2)},\qquad
 Y_0(w)=\frac{W(w)^D+W(w)^{-D}}2.                               \label{Wdef}
\end{equation}
With \(\zeta_j=e^{2\pi\I/2^j}\), the unshifted branches for \(0\le j\le H\) are
\begin{equation}
 Z_{j,k}(w)=\tfrac12(\xi+\xi^{-1}),\qquad
 \xi=\zeta_j^k W(w)^{D/2^j},\qquad 0\le k<2^j.                  \label{branch}
\end{equation}
For \(j\ge1\), applying \(T_2\) squares \(\xi\), giving parent index \(k\bmod 2^{j-1}\).
Fix an order for the two children of every parent. The branches are even
rational functions, real on the real axis, since \(W(\bar w)=1/\overline{W(w)}\).
The angle of \(W(0)\) is \(\pi/(4D)+2\arctan(J\gamma)\), strictly between
\(0\) and \(\pi/D\). A zero at positive depth, an endpoint value \(\pm1\),
or equal values at two distinct indices at the same positive depth would
force \(W(0)^{2D}=1\) by \eqref{branch}. Thus the branches have the properties required in Section~\ref{weights}.

\stephead{Location and separation of the poles.} Let \(E=\{w:W(w)^{2D}=1\}\). Each \(2D\)-th root of unity \(\omega\) occurs
as \(W(w)\) at exactly one pair \(w=\pm\I r\) per scale \(n\), with
\(.99R_n<r<1.01R_n\). Thus there are \(4D\) points per scale. All are simple preimages. At each scale,
distinct points are at distance at least \(cR_nD^{-7}\), and at each such
point \(|Z'_{j,k}(w)|\le CD^7/R_n\). Here and below constants in estimates
are absolute.

To verify these facts, \(W=\omega\) is equivalent to \(g(w^2)=u\), where
\(u=\tan(\arg(\omega/\eta)/2)\), with argument in \((-\pi,\pi)\).
The angles are spaced by \(\pi/D\) and stay at least \(\pi/(4D)\) from
\(0,\pm\pi\). Hence \(c/D\le|u|\le CD\), and distinct targets differ
by at least \(c/D\). Write \(z=R_n^2(y-1)\). On \(|y|\le1/100\),
\[
 g(z)=\gamma/y+h_n(y),\qquad |h_n|\le CD\gamma,\qquad |h_n'|\le C\gamma.
\]
Indeed, a larger scale contributes \(O(\gamma)\) with derivative
\(O(\gamma R_n^2/R_k^2)\), and a smaller scale contributes
\(O(\gamma R_k^2/R_n^2)\) to both. The sums of the ratios are geometric.
On the real interval \(g\) decreases on each side of the pole. Its
endpoint magnitudes are below \(|u|\), so it takes the value \(u\) once,
simply, near each pole. The numerator of \(g-u\) has degree \(J\), which
accounts for every preimage in \(z\). They are negative, giving the imaginary pairs.

At such a preimage, \(c\gamma/D\le |y|\le C\gamma D\). Two different
targets satisfy
\[
 |u-u'|\le\bigl(\gamma/|yy'|+C\gamma\bigr)|y-y'|
              \le (CD^2/\gamma)|y-y'|.
\]
For two upper points, \(|r-r'|=R_n^2|y-y'|/(r+r')\), giving the asserted
separation. The lower points follow by conjugation, and opposite signs of
the imaginary part give distance comparable to \(R_n\). Also
\(|g'(z)|\le CD^2/(\gamma R_n^2)\). The map \(u\mapsto(1+\I u)/(1-\I u)\)
has derivative of modulus at most \(2\) for real \(u\). In the chain rule,
\(w\mapsto w^2\) contributes \(2r\) and \eqref{branch} contributes at most
\(D\) on \(|W|=1\). This gives the stated derivative bound.

\subsection{Canceling all but the prescribed pair}\label{cancelling}
For gap \(n\), let \(b\) be the left child just completed, at depth \(j\)
with parent index \(k\). Select a root of unity \(\omega\) for which
\(\zeta_{j-1}^k\omega^{D/2^{j-1}}=-1\). For example take \(\omega=\exp(\I\pi(2^{j-1}-2k)/D)\), so \(\omega^{2D}=1\). Select its pair \(\rho=\I r,\bar\rho=-\I r\) at scale
\(R_n\). At these points only this parent at depth \(j-1\) has value
\(-1\), and its two children have simple zeros. Simplicity follows
from \(W'\ne0\) and \(\xi=\pm\I\) in \eqref{branch}. At any point of
\(E\), at most one branch on a fixed path vanishes, since its successive
ancestors have values \(-1,1,1,\ldots\).

Each parent occurs at exactly one gap, between its two children.
Let \(E_j\) consist of the pairs selected at depth \(j\). Use the shifts
\[
 p_j(w)=\prod_{\sigma\in E_j}(w-\sigma)^2
            \prod_{\sigma\in E\setminus E_j}(w-\sigma)^3,\qquad
 \Delta_j(w)=\lambda^{H-j+1}p_j(w)
\]
in the first copy. The \(p_j\) are real and even. The powers of \(\lambda\) make the shift
at the last split on a path larger than the shifts above it as \(\lambda\to0^+\). Write \(Z_a\) for the
unshifted branch along the path to \(b\). The branches are analytic in the
shifts on a small disk about zero. All earlier shifts have higher powers
of \(\lambda\), so differentiating at the last split gives
\begin{equation}
 \frac{G_b(w,\lambda)-G_b(w,0)}{\lambda^{H-j+1}}
 \xrightarrow{\lambda\to0^+} F_b(w)=-\frac{p_j(w)}{4Z_j(w)^2}
                              \prod_{a=1}^j(4Z_a(w))^{-1}.         \label{lovariation}
\end{equation}
Indeed \(\partial Y_j/\partial\Delta_j=1/(4Y_j)\) with the parent fixed.
The convergence is uniform on a smaller disk and therefore holds coefficientwise.

\stephead{Why just two poles remain.} The only finite poles of \(F_b\) are a simple pole at \(\rho\) and its
conjugate. Every zero of a branch belongs to \(E\), and its reciprocal
extends across the zeros and poles of \(W\). At a point of \(E\) the
order of the pole before multiplication by \(p_j\) is at most three.
Triple zeros cancel it off \(E_j\). At a pair selected for another parent
at depth \(j-1\), \(Z_j\ne0\) on this path, so a double zero suffices.
At the selected pair the factor \(Z_j^{-3}\) leaves a simple pole after
multiplication by \(p_j\). Write the singular term at the upper pole as
\(A/(1-w/\rho)\). Evenness and conjugation give the same real \(A\ne0\)
at the lower pole when written as \(A/(1-w/\bar\rho)\).

\stephead{Bounding the remaining integral.} On \(|w|=3r\), one has
\begin{equation}
                   |F_b(w)|\le |A|\exp(C_0D^2)                    \label{contour}
\end{equation}
for an absolute \(C_0\). To see this, put \(p_j(w)=(w-\rho)^2 h(w)\).
Directly from \eqref{lovariation},
\[
 |A|=\frac{|h(\rho)|}{16r|Z'_j(\rho)|^3}\prod_{a<j}\frac1{4|Z_a(\rho)|}
      \ \ge\ r^2 D^{-C_1}|h(\rho)|.
\]
Here \(|Z_a(\rho)|\le1\), \(4^H=D^2\), and Section~\ref{poles} bounds \(Z_j'\).
In \(|h(w)/h(\rho)|\), each factor \(|w-\sigma|/|\rho-\sigma|\) at a
different scale is \(O(1)\). The \(O(D)\) factors at this scale are at
most \(CD^7\) by separation. There are \(O(D^2)\) factors altogether,
counting multiplicity, so their product is \(\exp(O(D^2))\) or smaller.
On the same circle, \(|g(w^2)|\le2D\gamma\) by scale separation. Thus
\(W=\eta+O(D\gamma)\). At \(W=\eta\), the branch values are
\(\cos((8k+1)\pi/(4\cdot2^a))\), of modulus at least \(c/D\).
Changing \(W\) by \(O(D\gamma)\) changes these values by \(O(D^2\gamma)\).
The product of the reciprocal factors in \eqref{lovariation} is thus at most
\((CD)^{H+2}\). Using \(|w-\rho|\le4r\) proves \eqref{contour}.

\subsection{Counting the crossings}\label{crossings}
Let \(s\) be the size of the selected left child and \(q=s-1\). Deforming
the coefficient contour from a small circle to \(|w|=3r\) gives
\begin{equation}
 [w^q](e^{tw}F_b(w))=2A r^{-q}\cos(rt-q\pi/2)+I_q(t),           \label{cosine}
\end{equation}
where \(I_q(t)\) is the outer integral of \(e^{tw}F_b(w)w^{-q-1}\) divided
by \(2\pi\I\). The upper pole contributes \(A\rho^{-q}e^{t\rho}\), and the
lower pole its conjugate. Take the time interval
\[
                       -q/(3r)\le t\le-q/(100r).
\]
There \(|e^{tw}|\le e^q\) on the contour. By \eqref{contour},
\[
 \frac{|I_q(t)|}{|A|r^{-q}}
      \le \exp\!\left(C_0D^2-(\log 3-1)q\right)<1
\]
uniformly for large \(D\), since \(q\ge S-1\ge4D^2\log(2D)-1\).
At consecutive multiples of \(\pi\) in the cosine phase the signs
therefore alternate. The phase spans an interval of length
\((1/3-1/100)q\). These times give at least
\((1/3-1/100)q/\pi-2\ge q/10\) intervals for all sufficiently large \(D\).

\stephead{One choice of parameters for all gaps.} The sampling intervals occur in the required order. For consecutive gaps,
\(q_{n+1}/q_n\le D\), whereas
\(r_{n+1}/r_n\ge(.99/1.01)1000D>(100/3)(q_{n+1}/q_n)\).
Start the first leaf in each copy before the first interval, the last
after the final interval, and each intervening leaf between its two
neighboring intervals. For fixed \(D,S\) the list of endpoint signs is
finite. Choose \(\lambda>0\) so small that \eqref{lovariation} preserves
all of them. With this \(\lambda\) fixed, choose \(\eps>0\) so small
that \eqref{lores} preserves them in the sum of all terms that have started. The larger completed
groups contribute only higher powers of \(\eps\).

\begin{proof}[Conclusion of the proof of Theorem~\ref{lower}]
At depth \(j\) we use \(2^{j-1}\) left halves, each of size \(S2^{H-j}\).
All the intervals just counted have disjoint interiors. Applying
Lemma~\ref{realize}, we obtain at least
\begin{equation}\label{lowcount}
 \frac1{10}\sum_{j=1}^H 2^{j-1}\big(S2^{H-j}-1\big)
                 =\frac{DSH}{20}-\frac{D-1}{10}
\end{equation}
nonsingular positive intersections for every \(m\ge2DS\).

For any sufficiently large \(m\), take the largest power of two \(D\) satisfying
\[
                       2D\lceil4D^2\log(2D)\rceil\le m,
       \qquad  S=\left\lfloor\frac{m}{2D}\right\rfloor .
\]
Then \(S\ge4D^2\log(2D)\) and \(2DS=m-O(D)\).
The same inequality fails with \(2D\) in place of \(D\). Hence \(m\)
lies between positive constant multiples of \(D^3\log(2D)\), so
\[
       \frac{H}{\log m}=\frac{\log D}{(\log 2)\log m}
                      \longrightarrow\frac{1}{3\log 2}.
\]
Divide \eqref{lowcount} by \(m\log m\) to get the stated constant.
\end{proof}
\clearpage
\section{Why the upper bound is subcubic}\label{overview}

We now turn to Theorem~\ref{main}. The proof is independent of the construction in Section~\ref{construction}. We describe the main estimates here, suppressing powers of \(\log(en)\) on this page only.

Write \(f_i=x^{a_i}(1-x)^{b_i}\). To remove one term from a sum, divide by that term and differentiate. Rolle's theorem relates the zeros before this operation to those afterwards. Repeating it introduces ratios of determinants of derivatives, called Wronskians. At step \(k\), the polynomial part of such a determinant can have degree \(\binom{k}{2}\). Summing these degrees for \(k\le n\) gives a cubic bound.

Instead, remove \(q\) terms and divide the remaining ones into groups. The first \(q\) steps contribute \(O(q^3+q)\) to the count. A group of \(s\) terms considered separately contributes at most \(Cs(1+q^2+s^2)\). If \(q\) and each \(s\) were at most \(n^{3/4}\), these estimates would sum to \(O(n^{5/2})\). There are two obstacles. A group can contain nearly all the terms, and cancellation between different groups can introduce new zeros.

\stephead{When can we add the counts?}
We surround the real interval by a thin rectangle in the complex \(\log x\) plane. If groups are separated as in Proposition~\ref{addprop}, their separate counts in this rectangle control the real zeros of their sum. A failure of this assertion would force a polynomial of degree below \(k\) to change sign at least \(k\) times.

\stephead{What happens to a large group?}
On the half \(0<x\le1/2\), the logarithmic slope of a term is
\[
          \frac{d\log f_i}{d\log x}=a_i-b_i\,\frac{x}{1-x}.
\]
A gap in the \(b_i\) therefore has very different effects at different \(x\). We mark the places where \(x\) times such a gap is one. Intervals with small total weight can be joined into longer intervals. There we can arrange that within each group the ratios of the second factors are nearly constant. We use Taylor expansion near zero and bound the number of independent coefficients we must keep. On intervals crowded with marks, we divide the interval further and reuse the same Wronskians across several pieces.

\stephead{How the powers combine.}
There are at most \(O(n^{1/4})\) intervals to consider. Each ordinary interval contributes at most \(O(n^{5/2})\) each. On the exceptional ones some terms in the estimate must be summed over all intervals together. Both contributions are of order at most \(n^{5/2+1/4}\), up to logarithms.

\begin{center}
\small
\renewcommand{\arraystretch}{1.09}
\begin{tabular}{@{}lll@{}}
\toprule
Sections & Steps in the upper bound & Page\\
\midrule
\guide{basic}{global}{Removing terms and deducing the theorem from three estimates}
\guide{adding}{density}{Adding zero counts and proving the sign-change inequality}
\guide{growth}{projection}{Controlling cancellation after some terms have been removed}
\guide{long}{tail}{Ordinary intervals and the limit as \(x\) tends to zero}
\guide{part}{short}{Exceptional intervals and the sum over all their subdivisions}
\ref{powersummary} & Collecting the powers of \(n\) and \(\log(en)\) & \pageref{powersummary}\\
\bottomrule
\end{tabular}
\end{center}

\clearpage
\subsection{What happens with two terms}\label{twoterms}

Consider the sum \(F=c_1f_1+c_2f_2\) of two distinct powers \(f_i=x^{a_i}(1-x)^{b_i}\), with both coefficients nonzero. The first term disappears when we divide by \(f_1\) and differentiate. Multiplication by \(x(1-x)>0\) clears the denominators without changing the zeros. Write \(D=x(1-x)\,d/dx\). Directly,
\[
 D\!\left(\frac{F}{f_1}\right)
  =c_2\frac{f_2}{f_1}\big((a_2-a_1)(1-x)-(b_2-b_1)x\big).
\]
The expression in parentheses is a nonzero affine polynomial, so the derivative has at most one zero. Rolle's theorem gives at most two zeros of \(F\), counted with multiplicity. The bound is attained by \(F=x(1-x)-1/8\).

The same affine polynomial can be written as a determinant divided by the two powers,
\[
 \frac{1}{f_1f_2}
      \begin{vmatrix} f_1 & f_2\\ Df_1&Df_2\end{vmatrix}
                 =(a_2-a_1)(1-x)-(b_2-b_1)x.
\]
This is the first example of the polynomial \(P_E\) in Section~\ref{basic}. With many terms, we have to choose which terms to remove, how to group those left over, and when to stop. These choices account for much of the length of the proof.

\subsection{Notation for the upper bound}

We start afresh with the notation of Theorem~\ref{main}. The letters \(D\) and \(S\) used in the construction no longer denote numbers of groups or terms per leaf. The following notation recurs in several sections. Other parameters are defined where they are used.

\begin{center}
\small
\renewcommand{\arraystretch}{1.32}
\begin{tabular}{@{}l p{.65\linewidth} r@{}}
\toprule
Symbol & Meaning & Section\\
\midrule
\(n,\ell\) & Number of terms before splitting the sum, and \(\log(en)\) & \ref{global}\\
\(E,I\) & Lists of indices removed and retained in a given sum & \ref{basic}\\
\(q,s\) & Their respective lengths \(|E|\) and \(|I|\) & \ref{basic}\\
\(P_E\) & Wronskian of the functions in \(E\) divided by their product & \ref{basic}\\
\(S_E,H_{E,I}\) & Operator removing \(E\), and its value on the sum over \(I\) & \ref{basic}\\
\(z,t\) & Complex coordinate \(\log(x/T)\) and its real part & \ref{rect}\\
\(K,S\) & Bounds up to constants on the numbers of removals on ordinary intervals and on shorter pieces, respectively & \ref{global}\\
\(H_*\) & Length in \(\log x\) of an extended exceptional interval & \ref{global}\\
\(N,L_N\) & Local list size and its error bound for logarithms of norms & \ref{growth}\\
\(m_h(t)\) & Maximum of \(|h|\) on a small disk about \(t\) & \ref{growth}\\
\(p(J)\) & Weighted count of roots with logarithmic radii in \(J\) & \ref{localend}\\
\bottomrule
\end{tabular}
\end{center}

\clearpage
\section{Removing terms and counting zeros}\label{basic}
Write $f_i=x^{a_i}(1-x)^{b_i}$. There may be relations such as $x+(1-x)=1$. Express $F$ in a linearly independent sublist and discard zero coefficients. We may take $n$ to be the number of terms after this reduction, since the desired bound increases with $n$. From here on $n$ is fixed, even when we pass to shorter lists. The constants in $O(\cdot)$ are absolute unless a dependence is specified. We work with sufficiently large $n$. The elementary cubic estimate below handles bounded $n$.

For a nonzero analytic function $h$, let $Z_J(h)$ denote the number of zeros in $J$, counted with multiplicity. For an ordered list $I$ of indices put $F_I=\sum_{i\in I} c_i f_i$. The Wronskian of $k$ functions is the determinant with one column per function and rows given by derivatives of orders $0$ through $k-1$. A subscript specifies the differentiation operator. Use
\[
 D=x(1-x)\frac{d}{dx},\qquad
 P_E=\frac{\wr_D(E)}{\prod_{i\in E}f_i},\qquad
 \dt_E H=\frac{\wr_D(E,H)}{\wr_D(E)},\qquad S_E H=P_E\dt_E H.
\]
Here $E$ denotes the list of functions with the specified indices. The empty list gives $P_\emptyset=1$ and the identity operators. The expression $D^j f_i/f_i$ is a polynomial of degree at most $j$, by induction from
\[
                         Df_i/f_i=a_i(1-x)-b_i x.
\]
Thus $P_E$ is a polynomial of degree at most $\binom{|E|}{2}$. It is nonzero. Indeed, at an interior point one can use constant column operations to give the functions distinct initial Taylor orders. The leading coefficient of their Wronskian is a nonzero multiple of the product of the pairwise differences of these orders, by the Vandermonde determinant formula.

By expansion in the last column, the coefficient of $D^{|E|}$ in $\dt_E$ is one. We call such an operator monic. Its value on every term of $E$ is zero because the determinant then has two equal columns. We call applying $S_E$ \emph{removing} $E$. This changes the other terms as well. Multiplication by $P_E$ removes its possible poles. In particular, for $I$ disjoint from $E$ the function we will count is
\begin{equation}\label{res}
              H_{E,I}=S_E F_I=\sum_{i\in I} c_i f_i P_{E,i}.
\end{equation}
Subtracting a common pair of exponents from \emph{all} terms leaves every $P_E$ unchanged and divides every $H_{E,I}$ by the same nonvanishing function. This follows by triangular row operations and will let us estimate differences of exponents even when the exponents themselves are large.

Two identities will be useful. First,
\begin{equation}\label{monic}
 \wr_D(\dt_E f_i:i\in I)=\frac{\wr_D(E,I)}{\wr_D(E)}.
\end{equation}
In the combined determinant use $D^j\dt_E$ in its last $|I|$ rows, $0\le j<|I|$. These are monic row operations, and the lower left block becomes zero. In particular the images of the remaining functions are independent.

Second, we keep track of the successive derivatives in a coordinate that measures ratios of radii. For $x=T e^z$ we have $D=(1-x)\partial_z$. Write $I_j$ for the first $j$ indices of $I$ and $i$ for its $j$th index. For any $H$ set $U_j=P_E\dt_{E,I_j} H$. Then $U_0=S_E H$ and
\begin{equation}\label{system}
  \der U_{j-1}=
 \left(a_i-\frac{b_i x}{1-x}+
    \der\log\frac{P_E P_{E,I_j}}{P_{E,I_{j-1}}}\right)U_{j-1}
       +\frac{U_j}{1-x}.
\end{equation}
Indeed, to pass from $\dt_{E,I_{j-1}}$ to the next monic operator one applies $D$ minus the logarithmic derivative in $D$ of its image of $f_i$. That image is $f_i P_{E,I_j}/P_{E,I_{j-1}}$. This gives \eqref{system} after including the multiplier $P_E$. If $H$ is a combination on $I$, then $U_{|I|}=0$. Thus each equation involves only one unknown function and the next one. We use this triangular structure to estimate the functions starting with the last equation.

\subsection{Real zeros}
Suppose $E$ has $q$ terms and $I$ comprises the remaining terms. For any real interval $J\subset(0,1)$ we have
\begin{equation}\label{real}
                Z_J(F)\le C(q^3+q)+Z_J(H_{E,I})
\end{equation}
when $I$ is nonempty. We recall the Wronskian argument in a form that includes multiplicities. Compare \cite{VP} and \cite[Theorem~9]{KPT}.

Put $W_j=\wr_D(E_j)$, $N_j=\wr_D(E_j,F)$, $W_0=1$, $N_0=F$. Row elimination gives
\[
                    D(N_{j-1}/W_j)=W_{j-1}N_j/W_j^2 .
\]
Off the zeros of $W_j$, apply Rolle on each component. At a zero of $W_j$ of order $a$, differentiation lowers the order of a meromorphic function by at most one. Thus
$\ord N_{j-1}+a-1\le\ord W_{j-1}+\ord N_j$.
There are at most $1+\#\{W_j=0\}$ components off those points. At each excluded point the term $a-1$ above is nonnegative. Combining the two counts gives
\[
             Z_J(N_{j-1})\le Z_J(N_j)+Z_J(W_{j-1})+Z_J(W_j)+1.
\] Sum up to $q$ and use the degree bounds. Here $N_q$ differs from $H_{E,I}$ by a nonzero factor. Included endpoints can be handled by a small enlargement. Stopping just before the last term also gives the elementary cubic bound. If a proposed removal exhausts the list, use this bound with the actual number of terms.

\subsection{Why complex zeros enter the count}\label{rect}
For the rest of the proof it suffices to treat $0<x\le1/2$, since reflection exchanges the exponents. We often use $z=\log(x/T)$ with $T>0$ chosen for convenience and write $t=\re z$. We specify a real interval in either $x$ or $t$ and pass between them by $x=Te^t$. By a rectangle of size $w$ about an interval we mean the rectangle in the complex $z$ plane of half-height $w$ whose real projection extends the logarithmic interval by $w$ at each end. Take the branch $\log x=\log T+z$ and the branch of $\log(1-x)$ that is zero at $x=0$. The neighborhoods for the zero counts have $|x|<.8$. In an auxiliary estimate after reflection we use the same convention for $1-x$.

Suppose that after division by a common factor $x^a(1-x)^b$ the $s=|I|$ remaining functions $f_i$ each have bounded total variation of argument along each side of a rectangle of height less than one. Then
\begin{equation}\label{straight}
            \#\{H_{E,I}=0\text{ in the rectangle}\}
                       \le C s(1+(q+s)^2).
\end{equation}
The same bound holds for the variation of the argument of the divided sum along a straight segment satisfying the same hypothesis. Work first on generic segments avoiding the finitely many zeros and poles used in the proof, and take limits for closed rectangles with a little room around them.

Write $\Var\arg$ for the total variation of a continuous choice of argument, that is, the sum of all increases and decreases in angle in absolute value. We use the straight-segment form of the Rolle inequality of Khovanskii and Yakovenko \cite[Section~2, Corollary~2]{KY}. For a nonvanishing curve $\gamma$ with nonvanishing derivative,
\[
                     \Var\arg\gamma\le\pi+\Var\arg\gamma'.
\]
For analytic curves this follows by applying Rolle to each generic real projection and integrating the crossing counts over directions modulo $\pi$. Indeed a monotone portion of the argument contributes its absolute change to that integral. Constant arguments are immediate. Thus $x-\zeta$ contributes $O(1)$ in variation along a straight segment of imaginary extent less than one, since its derivative there is a constant times $e^z$.

In \eqref{system} the diagonal coefficient is the logarithmic derivative of
$Q_j=f_i P_E P_{E,I_j}/P_{E,I_{j-1}}$. To obtain $U_j$ divide $U_{j-1}$ by $Q_j$, differentiate and multiply by $(1-x)Q_j$. Hence the variation for $U_{j-1}$ is bounded by that for $U_j$ plus $2\Var\arg Q_j+O(1)$. End at a multiple of the last $Q_j$. Polynomial factors contribute $O(1)$ per degree. This proves the segment bound and then \eqref{straight} by the argument principle.

For example, on horizontal and vertical sides the hypothesis holds if $w(|a_i|+|x b_i|)\le C$ for the shifted exponents throughout a rectangle of size $O(w)$. On a horizontal side $\im\log(1-x)$ is monotone and has magnitude $O(|x|\cdot|\im z|)$. Thus the estimate is independent of the horizontal length.

\subsection{Counting zeros in a disk}\label{disk}
Suppose $h$ is analytic on a disk of radius $8r$, $\log|h|\le M+A$ there, and $\log|h|\ge M-A$ at a point within $r/8$ of the center, with $A\ge1$. On the concentric disk of radius $2r$ there are $O(A)$ zeros. The total variation of the argument on a straight subsegment avoiding zeros is $O(A)$. At distance at least $\xi\le r$ from all zeros we have
\begin{equation}\label{disklower}
                  \log|h|\ge M-CA(1+\log(r/\xi)).
\end{equation}
Here and below Jensen's formula compares the logarithm of the modulus at the center with its mean on a circle. For a center $z_0$ with $h(z_0)\ne0$ and a circle of radius $R$ free of zeros, it reads
\[
 \frac1{2\pi}\int_0^{2\pi}\log|h(z_0+Re^{i\theta})|\,d\theta
       -\log|h(z_0)|
   =\sum_{|\zeta-z_0|<R}\log\frac R{|\zeta-z_0|},
\]
where the sum repeats zeros by multiplicity. In particular, Jensen's formula about the sample gives $O(A)$ zeros through radius $5r$ about the center. Normalize by $e^{M+A}$ and divide by the Blaschke factors of the zeros on a disk of radius between $4r$ and $5r$ with zero-free boundary. For a disk centered at zero with radius $R$, the factor for a zero $\zeta$ is $R(z-\zeta)/(R^2-\bar\zeta z)$, whose modulus on the boundary is one. Translate this formula for any other disk. The negative log modulus of the quotient is nonnegative harmonic and is at most $2A$ at the sample. Harnack's inequality and the interior gradient estimate give the assertions for the quotient. Each removed factor contributes $O(1)$ to argument variation and $O(1+\log(r/\xi))$ to the loss in the lower bound.

\section{Three estimates that imply the upper bound}\label{global}
Here are the three results used to prove Theorem~\ref{main}. We state them first so that the reader can check the exponents independently of the longer analytic arguments. Fix $\gamma=1/4$ and put $\ell=\log(en)$. We use
\[
          K=\lceil n^{1-\gamma}\ell^{11/8}\rceil,\qquad S=\lceil n^{1-2\gamma}\ell^{3/4}\rceil .
\]
We remove $O(K)$ terms on long intervals and $O(S)$ on the shorter pieces. We allow fewer removals on short intervals because we will subdivide each of them many times.

\begin{prop}[Adding counts for separated groups]\label{addprop}
Let $J$ be a nondegenerate compact interval in $0<x\le1/2$, $0<w<1/100$, and let $H_i$, $1\le i\le p\le n$, be nonzero real analytic functions, analytic on a neighborhood of the rectangle of size $10w$ about $J$. Suppose $H_i$ has $d_i=O(n^3)$ zeros there, counted with multiplicity. Choose a reference $x^{a_i}(1-x)^{b_i}$ for each $H_i$. Suppose that on generic straight segments of each disk in the $z$ plane of radius $w$ about a point of $J$, the variation of the argument of $H_i/(x^{a_i}(1-x)^{b_i})$ is $O(n^3)$.

Put $\tau_i=-a_i$ and $s_i(x)=a_i-b_i x/(1-x)$. For some $h\ge n^{13000}/w^2$, suppose the $\tau_i$ lie in disjoint intervals of length at most $h$, with gaps greater than $3h$. For any two indices in the same interval require
\[
                |s_i(x)-s_j(x)|> n^{1000}\sqrt h
                \quad\text{throughout }J,\quad i\ne j .
\]
Then
\[
                  Z_J\left(\sum_{i=1}^p H_i\right)
                             \le \sum_{i=1}^p(d_i+2)-1 .
\]
\end{prop}
The real interval $J$ need not be short. What matters is separation between groups. The numbers $s_i$ are the slopes of the logarithms of the references as functions of $\log x$. We prove Proposition~\ref{addprop} in Section~\ref{adding}.

For the second estimate define
\[
   G=n^{3-5\gamma}\ell^{7/4},\qquad L=n^{3-4\gamma}\ell^{7/4},\qquad Y_l=\exp(10^9 n^{\gamma}\ell^{5/8}).
\]
Thus $G/L=n^{-\gamma}$. The exponents of $G,L$ are $7/4,2$, respectively. We will use intervals of width at most $L$ and discard a proportion $O(G/L)$ to obtain gaps of at least $2G$.

\begin{prop}[A group with close second exponents]\label{longprop}
Let $J=[T_l,T_r]\subset(0,1/2]$. Let $s=|I|$, $q=|E|$, $s+q\le n$ with $q=O(K)$. Suppose
\[
 \diam\{a_i:i\in I\}\le nU,\quad 1\le U\le Y_l^{1/10},\qquad
 T_r \diam\{b_i:i\in I\}\le n^{-26}.
\]
Suppose there is a grid of step $L$ on the first axis such that every $a_i$ in $I$ is at distance at least $G$ from the grid and at every grid line $c$ we have
\begin{equation}\label{ldensity}
   \#\{i\in I:|a_i-c|\le d\}\le C n d/L \qquad(d\ge G).
\end{equation}
For
$Y_l^{-1}\le w\le n^{-10}/(1+nU)$, the number of zeros of $H_{E,I}$ in the rectangle of size $10w$ about $J$ is
\begin{equation}\label{longbound}
                             O\big(s n^{2-2\gamma}\ell^{11/4}\big).
\end{equation}
There is no condition on the exponents in $E$ or the ratio $T_r/T_l$.
\end{prop}
We prove this in Sections~\ref{long}--\ref{tail}. The conclusion is uniform even as the left endpoint tends to zero.

\begin{prop}[An interval of prescribed logarithmic length]\label{shortprop}
Put $H_*=\lceil 10^7 n^{\gamma}\ell^{5/8}\rceil$. Consider $O(n^\gamma\ell^{-3/8})$ intervals of the form $[T e^{-H_*},T]$, $0<T\le1/2$, with overlap bounded by an absolute constant. Assume that only a bounded number of these have $T\ge n^{-100}$. Then, for a fixed sum $F$ with arbitrary exponents,
\begin{equation}\label{shortbound}
               \sum_T Z_{[T e^{-H_*},T]}(F)=O(n^{11/4}\ell^{19/8}).
\end{equation}
\end{prop}
Sections~\ref{part}--\ref{short} prove this estimate. Sections~\ref{growth} and \ref{projection} provide the common estimates for Propositions~\ref{longprop} and \ref{shortprop}. All constants are absolute for the fixed choices of the constants implicit in the bounds on removals.

\subsection{Choosing gaps without removing too many terms}
We use a simple counting rule on a list of at most $n$ real numbers, repetitions allowed. The weight of a point is its multiplicity. Merge adjacent points in order of increasing gap, breaking ties consistently. At a merge, assign to the gap the smaller of the two group sizes. The sum of these weights is at most $n\log_2 n$. Each term counted in a smaller group belongs afterwards to a group at least twice as large.

Cut the list first at gaps greater than $g_2$, then within each resulting group at gaps greater than $g_1$, where $0<g_1<g_2$. Keep one largest subgroup in each group. The number discarded is at most the sum of gap weights in $(g_1,g_2]$. Indeed, following the larger predecessor backwards through the merges leads to one subgroup. All terms outside it have been counted, and a largest subgroup contains at least as many terms. The kept subgroups have width at most $ng_1$ and mutual gaps greater than $g_2$.

\subsection{Choosing a grid with few points near its cuts}\label{grid}
We will need a count of the terms near a cut, at all distances simultaneously. The following two bounds hold for the same translation of the grid.

\begin{lemma}\label{gridlemma}
Let $k\le n$ points on a line have multiplicities included in $k$. Given a grid step $L_0$ and a distance $G_0$ with $n^{-1}\le G_0/L_0\le1/4$, one can translate the grid and discard $O(kG_0/L_0)$ points so that all remaining points are at distance at least $G_0$ from the grid, and
\begin{equation}\label{gridpair}
   \#\{i:\dist(u_i,\text{grid})\le d\}\le C k d/L_0
                            \qquad (d\ge G_0).
\end{equation}
Here $u_i$ are the original coordinates, and the estimate counts even those points that were discarded. The same upper bound holds for any sublist.
\end{lemma}
\begin{proof}
View translations as points on a circle of circumference $L_0$ and reduce the given coordinates modulo $L_0$. For $k>0$, call an arc of radius $d>0$ too crowded if it contains more than $20kd/L_0$ points. Then $d<L_0/20$. If every center admitted such a closed arc, enlarge each slightly to an open arc retaining the strict inequality and take a finite subcover. Greedily select disjoint arcs in order of decreasing radius, skipping those meeting an earlier selection. Tripling the selected radii covers the circle, since each skipped arc meets a selected one with at least its radius. Yet the sum of the selected radii is less than $L_0/20$ by disjointness and the total count $k$. This contradiction gives a center satisfying \eqref{gridpair} for every positive $d$. Discard the points within $G_0$ of its grid.
\end{proof}

\subsection{Summing over all distances from zero}
\begin{proof}[Proof of Theorem~\ref{main} from the three propositions]
Fix an arbitrary finite truncation of $\log x\le\log(1/2)$. Let
\[
              P=n^{100},\qquad J_0=\lceil n^{\gamma}\ell^{-3/8}\rceil .
\]
Apply the first counting rule to the list of $b_i$. Place the weight of each positive gap $g$ at $-\log g$ on the log axis. This is where the scaled gap $xg$ equals one.

Divide that axis into intervals of length $5000(J_0+1)\log P$. Translate the division points slightly so that none coincides with a weight. Mark each interval whose total weight exceeds $K/10$. Call the marked intervals and their immediate neighbors exceptional. There are $O(n\ell/K)=O(n^{\gamma}\ell^{-3/8})$ of them. The length of each is
\[
              5000(J_0+1)\log P\le 10^6 n^{\gamma}\ell^{5/8}\le H_*
\]
for all sufficiently large $n$. Clip at the ends of the desired range. Cover each such interval by extending it to length $H_*$ to the left, keeping its physical right endpoint fixed. These extensions have bounded overlap because before clipping the lengths are comparable to $H_*$. At most two grid intervals are clipped. Also $100\log n=o(H_*)$, so only a bounded number can have right endpoint at least $n^{-100}$. Apply Proposition~\ref{shortprop} to these extensions together.

On each remaining stretch greedily join consecutive intervals up to weight $K/2$. Except for the last group in each stretch, every group has weight at least $.4K$, as the next interval weighs at most $K/10$. We get $O(n^{\gamma}\ell^{-3/8})$ intervals, called ordinary. Enlarged by one original grid interval at each end, each has weight at most $K$ since neither outside neighbor can be marked. One may start with a finite grid containing the desired range, all weight locations and their neighbors, then clip at the ends.

\stephead{One ordinary interval.} Write its physical endpoints as $T_l,T_r$. For the first exponents use the gap weights on the entire list of $a_i$. Choose $U=P^{1000j}$, $1\le j\le J_0$, to minimize the sum of the weights in the two ranges
\[
                     (U,P^{1000}U],\qquad (U^2,P^{1000}U^2].
\]
The ranges in each family are disjoint as $j$ varies. The union of the sets discarded by the counting rule at these two pairs of thresholds has $O(n\ell/J_0)=O(K)$ terms. Call the groups from the $U^2$ cut the wider groups, and those from the $U$ cut the narrower groups. The narrower ones are nested in the wider ones, by the ordering of the cuts. The widths are at most $nU^2,nU$, respectively, and the gaps exceed $P^{1000}U^2,P^{1000}U$. We have $\log U\le (\log Y_l)/10$ for large $n$.

For the second exponents use the two thresholds
\[
                        n^{-27}/T_r,\qquad P^{1000}U^2/T_l .
\]
All weights in this range lie in the enlarged ordinary interval since
$27\log n+\log(P^{1000}U^2)<5000(J_0+1)\log P$. The retained groups have widths at most $n^{-26}/T_r$ and gaps greater than $P^{1000}U^2/T_l$. In each intersection of a narrower first-exponent group with a second-exponent group, use Lemma~\ref{gridlemma} on the first exponents with step $L$ and distance $G$. This gives both the clearance $G$ and \eqref{ldensity} for each intersection, since proximity to any given grid line implies proximity to the grid. This last step discards at most $O(nG/L)=O(K)$ terms in all.

The terms discarded to form gaps are removed by differentiation before we count the zeros of the remaining groups. Their effect is included in the count through \eqref{real}. The union $E$ of the discarded terms has size $q=O(K)$. Remove it by \eqref{real}. We keep each remaining nonempty intersection $I$ together, including all its occupied grid intervals, and use the function $H_{E,I}$. Put $w=P^{-10}/U$. This satisfies the two bounds of Proposition~\ref{longprop}, since $P=n^{100}$ and $\log U\le (\log Y_l)/10$. The total count for the separate functions on rectangles of size $10w$ is therefore
\[
                          O(n\cdot n^{2-2\gamma}\ell^{11/4})=O(n^{3-2\gamma}\ell^{11/4}).
\]
Use any original term in each intersection as reference. Equation~\eqref{straight} on short segments gives the required argument bound, since the differences of first and scaled second exponents are at most $nU$ and $O(n^{-26})$, respectively.

For Proposition~\ref{addprop} use $h=P^{200}U^2$ and the wider first-exponent groups, with signs reversed. They have widths less than $h$ and gaps greater than $3h$, while $h\ge n^{13000}/w^2$. Within a wider group, two intersections using different second-exponent groups have slope distance at least $P^{1000}U^2-nU^2$, since $x/(1-x)\ge T_l$. If they use the same second-exponent group, the gaps in first exponents give slope distance at least $P^{1000}U/2$. Both lower bounds exceed $n^{1000}\sqrt h$. We can thus add the separate counts. The term $O(q^3+q)$ of \eqref{real} fits the same bound.

\stephead{Final sum.} The $O(n^{\gamma}\ell^{-3/8})$ ordinary intervals together contribute at most
\[
             O(n^{3-2\gamma}\ell^{11/4}\cdot n^\gamma\ell^{-3/8})
                           =O(n^{11/4}\ell^{19/8}),
\]
including the real removals. The exceptional intervals have the same total bound by \eqref{shortbound}.
The constants are independent of the truncation. Exhaust the left half and reflect to cover the right half. The reduction of Section~\ref{reduction} completes the deduction.
\end{proof}

\section{Adding the zero counts of separated groups}\label{adding}
Even if two functions never vanish, their sum can have many zeros. For example, $1$ and $-1+\tfrac12\sin(kx)$ have this property as $k$ grows. The separation hypotheses give us a way to rule out this kind of cancellation.

We prove Proposition~\ref{addprop}. The idea is to divide each $H_i$ by a polynomial containing its nearby zeros. After this division its derivatives, relative to those of its reference, are controlled. We then multiply each quotient by successive powers of one variable. If a Wronskian of the first $k$ functions of the resulting list vanished, we could build a nonzero polynomial of degree less than $k$ satisfying $k$ derivative conditions. The next lemma shows why these conditions require at least $k$ changes of sign.

\subsection{An inequality for sign changes of polynomials}
Fix $0<r\le1$ and set
\[
   \Phi_r(y)=y-\log\left(1+\frac{1-e^{-ry}}{r}\right),\qquad
   \mathcal T_v=\exp\{v\Phi_r(\partial)\},\quad \partial=d/dX .
\]
Near zero, $\Phi_r(y)=(1+r)y^2/2+O(|y|^3)$ on a disk of fixed radius, uniformly in $r$. On a polynomial in $X$ every series in $\partial$ is truncated at the degree of that polynomial. Thus $\mathcal T_v$ makes sense for any real $v$ and $\mathcal T_v\mathcal T_{v'}=\mathcal T_{v+v'}$.

Write $\scount_J p$ for the number of strict sign changes of a polynomial on a real interval $J$, counting only changes in its interior. A real zero of odd order accounts for one sign change, and a zero of even order accounts for none.

\begin{lemma}\label{variation}
Let $M$ be a sufficiently large integer, $d<M$, $A\ge1$, and $v\ge M^{2000}A^2$. Write $C(y)=1+\sum_{j=1}^d c_j y^j$ with real $|c_j|\le A^j$. For nonzero real polynomials $p$ of degree at most $d$, the operator $C(\partial)\mathcal T_v$ takes a positive weighted average of translates of $p$ by distances at most
$R_v=M^{100}\sqrt{(1+r)v}$. Moreover, for any nondegenerate real interval $J$, possibly unbounded,
\begin{equation}\label{variationineq}
            Z_J(C(\partial)\mathcal T_v p)
                      \le \scount_{J+[-R_v,R_v]}p .
\end{equation}
\end{lemma}

Section~\ref{density} proves the lemma. To control sign changes we need a property stronger than positivity of the average. We construct an averaging density whose translation matrices have nonnegative minors up to the required order and prove the sign-change assertion including multiplicities.

\subsection{Division by the nearby zeros}
Use the coordinate $u=-\log(1-x)$, which is one-to-one on the rectangles in Proposition~\ref{addprop}. Let $Q_i$ be the monic polynomial in $u$ whose roots are the $u$ coordinates of all zeros of $H_i$ in the closed rectangle of size $5w$, repeated with multiplicity. Its coefficients are real by conjugation. Write
\[
       G_i=H_i/Q_i,\qquad
       l_i=\text{the smallest even integer strictly greater than }\deg Q_i .
\]
All removable values are filled in. The function $G_i$ has no zeros on this smaller rectangle. The list
\begin{equation}\label{lists}
                G_i,\ uG_i,\ \ldots,\ u^{l_i-1}G_i
\end{equation}
spans $H_i$. Its length is at most $d_i+2$. Put $M=n^6$, which exceeds the total length of all the lists for large $n$.

At a fixed real $x$ take $r=x/(1-x)$ and write $u'=u+ry$. The corresponding $x'$ satisfies
\[
 \frac{x'}x=1+\frac{1-e^{-ry}}r,\qquad \frac{1-x'}{1-x}=e^{-ry}.
\]
In particular, with the notation of Proposition~\ref{addprop},
\begin{equation}\label{coefidentity}
 \frac{(x')^{a_i}(1-x')^{b_i}}{x^{a_i}(1-x)^{b_i}}
             =\exp\{s_i(x)y+\tau_i\Phi_r(y)\}.
\end{equation}
Define $C_i(y)$ by dividing $G_i(u+ry)/G_i(u)$ by the right side of \eqref{coefidentity}. Then $C_i(0)=1$ and the order $j$ Taylor coefficients of both $C_i$ and $1/C_i$ satisfy
\begin{equation}\label{cauchyC}
                  |[y^j]C_i|,\quad |[y^j](1/C_i)|
                        \le (n^{20}/w)^j,\quad j\ge1 .
\end{equation}
Indeed each $u-\zeta$ has bounded argument variation on a straight segment of a disk in the $z$ plane of radius $w$, by the segment inequality applied to its derivative, a constant times $x/(1-x)$. Dividing $H_i$ by $Q_i$ therefore adds $O(d_i)$ to the variation. The imaginary part of an analytic logarithm of $G_i/(x^{a_i}(1-x)^{b_i})$ therefore varies by at most $O(n^3)$ on the disk. The harmonic gradient estimate on the half disk bounds its derivative by $O(n^3/w)$. Since $\log(x'/x)=O(|y|)$ uniformly for small $y$, both normalized functions have modulus at most two for $|y|\le wn^{-10}$. Cauchy's formula proves \eqref{cauchyC}.

\subsection{What a vanishing Wronskian would imply}
Concatenate \eqref{lists} by increasing order of the intervals containing the $\tau_i$, keeping each list together and using any order within an interval. Consider the first $k$ functions of the resulting list. Suppose their Wronskian vanishes at a point. The change from the original variable to $y$ has nonzero derivative there. Thus a nonzero real linear functional $\Lambda$ on Taylor coefficients of orders $0,\ldots,k-1$ annihilates these $k$ columns. The polynomial
\[
                        p(X)=\Lambda(e^{Xy})
\]
is nonzero and has degree at most $k-1$. Differentiating with respect to $X$ gives
\[
                 \Lambda(y^j e^{Xy})=p^{(j)}(X).
\]
For each list represented by its first $l'_i$ functions, replace the consecutive powers of $u'$ by the corresponding powers of $y$ using invertible triangular column operations. Equations~\eqref{coefidentity} and \eqref{cauchyC} now show that
\begin{equation}\label{forbidden}
             C_i(\partial)\Psi_{\tau_i}\ \text{has a zero of order at least }l'_i
                  \ \text{at }s_i(x),\qquad \Psi_v=\mathcal T_v p .
\end{equation}
Indeed the successive columns give the derivatives of the displayed polynomial from order zero to order $l'_i-1$. Only the first $k$ Taylor coefficients of $C_i$ matter.

\subsection{Counting the sign changes}
Consider one represented interval of the numbers $\tau_i=-a_i$, and write
\[
              v_-=\min_i \tau_i-h,\qquad v_+=\max_i\tau_i+h
\]
over the represented lists in it. Put $A=n^{20}/w$. For each $i$ in this interval there are two steps
\[
 \Psi_{v_-}\ \xrightarrow{\ C_i(\partial)\mathcal T_{\tau_i-v_-}\ }\
        C_i(\partial)\Psi_{\tau_i}
      \ \xrightarrow{\ (1/C_i)(\partial)\mathcal T_{v_+-\tau_i}\ }\
        \Psi_{v_+}.
\]
Both increments are in $[h,2h]$. Since $h\ge n^{13000}/w^2>M^{2000}A^2$, Lemma~\ref{variation} applies with averaging distances at most $R=2M^{100}\sqrt h$.

Order the points $s_i(x)$ on the real line. Between each consecutive pair choose a cut at distance greater than $10R$ from the real parts of all complex roots of $\Psi_{v_-}$. There are fewer than $M$ such roots, while the gap between the pair exceeds $n^{1000}\sqrt h>20MR$. Hence such cuts exist. They define intervals $J_i$ containing the respective points, with infinite outer ends. The initial polynomial has a strict constant sign within $10R$ of each cut. By the positive averages, the intermediate polynomials and the final one have the same sign within $3R$ of the cuts. Enlarging the intervals by $R$ therefore adds no sign changes in either application of \eqref{variationineq}.

Except in the last represented interval of the $\tau_i$, all lists have their full even lengths. For them,
\[
 \begin{aligned}
 Z_{J_i}(\Psi_{v_+})
   &\le \scount_{J_i}(C_i(\partial)\Psi_{\tau_i})\\
   &\le Z_{J_i}(C_i(\partial)\Psi_{\tau_i})-l_i\\
   &\le \scount_{J_i}(\Psi_{v_-})-l_i .
 \end{aligned}
\]
The middle inequality uses \eqref{forbidden}. A zero of order at least the even integer $l_i$ contributes at least $l_i$ more to the multiplicity count than to the sign-change count. Summing over $i$ shows that at least $\sum_i l_i$ sign changes are lost.

Between consecutive intervals of the $\tau_i$ the increment from the preceding $v_+$ to the next $v_-$ is greater than $h$. Apply \eqref{variationineq} on the whole line with $C=1$ to see that the count cannot increase. In the last interval stop after the first step, so even an incomplete list needs at least $l'_i$ initial sign changes in $J_i$. Altogether the very first polynomial would need $k$ sign changes. Its degree is at most $k-1$, a contradiction.

All the initial Wronskians are thus nonzero. Repeated division by the first function and differentiation, as in Section~\ref{basic}, bounds the zeros of a nonzero combination by the list length minus one. This proves Proposition~\ref{addprop}.

\section{Proof of the sign-change inequality}\label{density}
We prove Lemma~\ref{variation}. Only finitely many moments of the averaging density matter because the inputs are polynomials. This freedom allows the density to have bounded support. We will also need a positivity property of its translates. This is the classical connection between minors and sign changes studied in total positivity theory \cite{Karlin}. We give the construction and the deduction of the precise multiplicity bound here.

For this proof alone write $m$ for the auxiliary integer $M$ of Lemma~\ref{variation}, $h$ for its increment $v$ and $\sigma=\sqrt{1+r}$. The number of terms in the original problem plays no role in this section. For a function $K$ the required positivity through order $m$ means
\[
 \det\bigl(K(v_j-u_i)\bigr)_{1\le i,j\le l}>0
 \quad (l\le m,\ u_1<\cdots<u_l,\ v_1<\cdots<v_l).
\]
A compactly supported function can have zero minors, so we ask it to be a limit of functions with these strict inequalities.

\begin{lemma}[Matching finitely many moments]\label{lem:moment}
Let $m$ be a sufficiently large integer, $d<m$, $A\ge1$, $h\ge m^{2000}A^2$, and $C(z)=1+\sum_{j=1}^d c_j z^j$ a real polynomial with $|c_j|\le A^j$. On real polynomials of degree at most $d$ one has
\begin{equation}\label{match}
C(\partial)\mathcal T_h f(x)
              =\int_{-R}^R f(x+\sigma\sqrt h\,y) K(y)\,dy,\qquad
                             R=m^{100}.
\end{equation}
Here $K$ is a nonnegative probability density supported on $[-R,R]$, of class $C^{m}$, strictly positive on $(-R,R)$. The function $K(v-u)$ is a limit, uniformly on compact sets, of functions with strictly positive minors through order $m$ in the sense just defined.
\end{lemma}

\begin{proof}
We first match the moments by a polynomial times a Gaussian. We then impose compact support and repair the moments. Finally a recurrence for determinants proves the assertion on minors. The constants below are uniform for $0<r\le1$.

\subsection*{Matching the moments with a polynomial times a Gaussian}
Put $\varphi(y)=(2\pi)^{-1/2} e^{-y^2/2}$. Apply both sides of \eqref{match} formally to $e^{zx/(\sigma\sqrt h)}$. Equality through order $d$ in $z$ is equivalent to equality on the desired polynomials. After canceling the common exponential and dividing by the Gaussian generating function $\exp(z^2/2)$ we must match the Taylor coefficients through order $d$ of
\[
     C(z/(\sigma\sqrt h))\exp\{h\Phi_r(z/(\sigma\sqrt h))-z^2/2\}.
\]
On $|z|\le m^{110}$ this is analytic with modulus at most two. Indeed the tail of the exponent is $O(|z|^3/\sqrt h)$ and $A|z|/\sqrt h\le m^{-890}$. Its coefficients $a_j$ satisfy $a_0=1$, $|a_j|\le m^{-100j}$ for $1\le j\le d$.

Use the monic Hermite polynomials $\mathcal H_j=(-1)^j\varphi^{(j)}/\varphi$. Writing $B=m^{40}$, take
\[
             W(y)=1+\sum_{j=1}^d a_j\mathcal H_j(y)
                           +B^{-2m}\mathcal H_{2m}(y).
\]
Integration by parts gives
$\int e^{zy}\mathcal H_j(y)\varphi(y)\,dy=z^j e^{z^2/2}$.
Thus $\varphi W$ matches the desired normalized moments exactly through order $d$. The last summand changes none of these moments. Its role is to keep $W$ positive far out on both tails. Uniformly for real $x$ and $|z-x|\le 10 m^{10}$,
\begin{equation}\label{hermite}
W(z)=(1+(x/B)^{2m})(1+o(1)).
\end{equation}
For verification, the explicit sum
$\mathcal H_j(z)=\sum_{l=0}^{\lfloor j/2\rfloor}(-1)^l j! z^{j-2l}/(2^l l!(j-2l)!)$
gives $|\mathcal H_j(z)|\le(|z|+2m)^j$ for $j\le2m$. If $|x|\le B/2$ these bounds suffice. Otherwise the top Hermite term is $x^{2m}(1+o(1))$ before its normalization, by summing the relative errors using $m^2/|z|^2$ and $m|z-x|/|x|$. The lower terms give $o(1)$ after division by $1+(x/B)^{2m}$, also when $|x|>B$. This proves \eqref{hermite}.

\subsection*{Making the density compactly supported}
Put $J=m^3$ and for integers $N\ge J$ set
\[
       \Omega_N(y)=y^2/2+m^{80}\sum_{j=J}^N (y/R)^{2j}/j .
\]
The limiting $\varphi_*(y)=(2\pi)^{-1/2}\lim_N\exp(-\Omega_N(y))$ vanishes outside $[-R,R]$. At the endpoints it vanishes to order $m^{80}$ by the logarithm series. The convergence is uniform on compact sets by monotonicity and continuity of the limit. The change of each of the moments through $d$ on replacing $\varphi W$ by $\varphi_* W$ is at most $\exp(-m^3)$. On $|y|\le m^{10}$ the omitted exponent is $O(m^{80}(m^{-90})^{2J})$. On the complement use the Gaussian tail and the bound $|W(y)|\le 2(1+(y/B)^{2m})$ for real $y$ from \eqref{hermite}.

Add a real polynomial $E$ of degree at most $d$ to $W$ so that $\varphi_*(W+E)$ matches the original moments. Its coefficients are at most $\exp(-m^3/2)$ in absolute value. Indeed the moment Gram matrix on $1,y,\ldots,y^d$ has least eigenvalue at least $\exp(-O(m\log(em)))$. To see this, the density $\varphi_*$ is bounded below by a positive absolute constant on $[-1,1]$. Choose $d+1$ disjoint subintervals of length $1/(3m)$ separated by at least $1/(3m)$ there. For any polynomial of degree at most $d$, choose in each a point where its value in modulus is at most $\sqrt{3m}$ times its $L^2[-1,1]$ norm. Lagrange interpolation bounds the coefficient norm as claimed. The correction preserves \eqref{hermite}, by the same split at $B$ and $\deg E<2m$. The change in the moments is canceled by the linear system with this Gram matrix, and the zeroth moment is one. This constructs $K=\varphi_*(W+E)$ and proves \eqref{match}.

\subsection*{An estimate for the second derivative of the exponent}
We show that $k_N=\exp(-\Omega_N)(W+E)$ has the required positivity property for its translates. Fix a real $x$ and set $\lambda=\Omega_N''(x)\ge1$. On
$|z-x|\le 4m^{10}/\sqrt\lambda$ one has
\begin{equation}\label{curvatureaux}
\Omega_N''(z)/\lambda=1+o(1)
\end{equation}
uniformly in $N$ and $x$. We give details since $N$ is unbounded. Put $u=|x|/R$ and $v=4m^{10}/(R\sqrt\lambda)$. Apart from 1 the curvature is
$2m^{80}R^{-2}\sum_{j=J}^N(2j-1)u^{2j-2}$.
For $u\le1/2$ the change is negligible by the geometric series. For $u\ge1/2$ let
\[
  M=\begin{cases}
       N,&u\ge1,\\
       \min(N,\max(4J,1/(1-u))),&u<1 .
    \end{cases}
\]
If $M\le 4J$ then $Mv=o(1)$ by $R=m^{100}$. Otherwise the terms from $\lceil M/2\rceil$ to $\lfloor M\rfloor$ show $\lambda\ge c m^{80}M^2/R^2$, so $Mv=O(m^{-30})$. The terms with $j\le M$ change by at most a relative $O(Mv)$ in absolute error. If there is a tail, $u<1$ and $v=o(1-u)$. When $1/(1-u)\ge4J$, its change before the curvature prefactor is at most $C v\sum_{j\ge1} j^2 (u+v)^{2j-3}=O(vM^3)$, negligible by the same lower bound, which also holds at equality. When $1/(1-u)<4J$, the change is $O(v(4J)^3)$, negligible even relative to one after the prefactor. This proves \eqref{curvatureaux}.

\subsection*{Positivity of the determinants}
Let $H_0=1$ and $H_l=\det(k_N^{(i+j)})_{0\le i,j<l}$. The adjacent-minor identity gives
\[
            H_l H_l''-(H_l')^2=H_{l+1}H_{l-1}.
\]
Indeed differentiating in rows gives just the last row advanced by one, and then differentiating in columns advances just the last column. On the preceding disk \eqref{hermite} gives a bounded analytic logarithm of $(W+E)/(1+(x/B)^{2m})$. Cauchy's estimate and \eqref{curvatureaux} give $-(\log k_N)''/\lambda=1+o(1)$ on the disk of radius $3m^{10}/\sqrt\lambda$.

For detail, normalize
\[
         H_l=k_N^l(-\lambda)^{l(l-1)/2}
                         \left(\prod_{i=0}^{l-1}i!\right)e^{u_l}.
\]
Start $u_0=u_1=0$. Given $|u_l|\le l^2$ on the current disk, shrink by $m^8/\sqrt\lambda$, so $|u_l''|\le C l^2 \lambda/m^{16}$. Then
\[
          e^{u_{l+1}-2u_l+u_{l-1}}
                    =-\frac{l(\log k_N)''+u_l''}{l\lambda}.
\]
The right side is within $o(1)$ of one. Use its small logarithm for the second difference of $u_l$. Summing the second differences of modulus at most one gives $|u_{l+1}|\le(l+1)^2$ on the smaller disk, and defines the nonvanishing next determinant there. This works to order $m$, with real $u_l$ at $x$. Consequently $(-1)^{l(l-1)/2}H_l(x)>0$ for every real $x$.

Fix $u$. As functions of $v$, the first $l$ derivatives in $u$ of $k_N(v-u)$, starting with order zero, have strictly positive Wronskians for every initial sublist. Indeed their size $j$ Wronskian is $(-1)^{j(j-1)/2}H_j(v-u)$. Their ordered evaluation determinants are positive. Indeed nonvanishing follows by repeated division and Rolle, and the sign follows by coalescing the ordered evaluation points. These evaluation determinants in turn are the Wronskians of the initial sublists in the first argument of the translates at any increasing list of second arguments. The same reasoning gives positivity of the evaluation determinants in both variables. Passing to the limit, including the positive normalizing constant, proves the lemma.
\end{proof}

\subsection*{From minors to sign changes, including multiplicities}
\begin{proof}[Proof of Lemma~\ref{variation}]
Lemma~\ref{lem:moment} gives a positive average with the stated radius $R_v$. Write $J^+=J+[-R_v,R_v]$. First bound strict changes of sign in the output by those in the input. Then use a small perturbation of the input to count zeros of even order as well.

Fix a finite list of ordered output points in $J$. It suffices to integrate on a compact subinterval of $J^+$ containing the supports at those points. Split the input at its $q$ changes of sign into $q+1$ consecutive pieces of constant sign, ignoring isolated zeros. Here $q\le d<m$. Integrate the absolute values on these pieces against one of the strictly positive-minor approximations in Lemma~\ref{lem:moment}. Every ordered square minor of the resulting matrix of integrals up to size $q+1$ is positive. Indeed expand the determinant by multilinearity under the integrals. The variables range over ordered disjoint intervals, so the integrand has the sign prescribed by the translation determinants, strictly on a set of positive measure. Positive rescaling of the variables preserves their order.

For $q+2$ output points, the vector of signed maximal minors of this $(q+2)$-by-$(q+1)$ matrix annihilates its columns. Its entries are nonzero and alternate in sign. No vector in the column span can have $q+2$ strictly alternating nonzero entries, since its dot product with this vector would be nonzero. This includes the vector obtained by restoring the signs of the pieces. Uniform convergence on compact sets shows that strict alternation is still excluded for the limiting kernel. This reasoning also applies to an input obtained by multiplying the polynomial by a continuous positive function.

To count multiplicities, take any finite set of output zeros, with orders $l_1,\ldots,l_j$. Their sum is at most $d$, since the polynomial operator is triangular with diagonal one. We claim that a perturbation of the input from $p$ to $p(1+\eta)$, with real continuous $\eta$ arbitrarily small on a compact interval covering the required supports, can prescribe arbitrary sufficiently small changes to the output derivatives of orders $0,\ldots,l_i-1$ at all the chosen points.

Indeed, the functions used to take these derivatives under the integral are translates of the density and their successive derivatives. They are linearly independent. Taking the Fourier transform of a dependence gives the transform of the density times a sum of polynomials times exponentials with distinct frequencies. The transform of the probability density is nonzero near zero. The exponential polynomial therefore vanishes identically by analytic continuation. Independence follows, for example, by continuing to the imaginary axis and comparing the largest exponential successively. Multiplication by the nonzero polynomial $p$ preserves independence almost everywhere. The functions are continuous and supported on the compact integration interval. Hence the corresponding linear functionals on continuous $\eta$ are independent, so the map to the finite list of prescribed derivatives is onto. Taking preimages of the coordinate basis gives a bounded linear right inverse.

At a zero $X_0$ of order $l$ with leading Taylor coefficient $c$, prescribe the lower derivatives to agree with those of
\[
                         c\prod_{j=1}^l (X-X_0-j\epsilon).
\]
At a right endpoint use negative displacements instead. All changes are $O(\epsilon)$. The right inverse gives $\|\eta\|_\infty=O(\epsilon)$ and the output perturbation and its derivatives through order $l$ tend uniformly to zero, since the density is of class $C^m$. In the coordinate $X=X_0+\epsilon t$, dividing the new output by $\epsilon^l$ gives a function tending on bounded sets to the displayed simple-root polynomial in the rescaled coordinate. Taylor's formula gives the same conclusion one-sided at endpoints, since the density and its derivatives vanish outside the allowed integration range. Thus the perturbed output has at least $l$ sign changes close to this zero. We may do this simultaneously in disjoint neighborhoods of all chosen zeros. The input signs are unchanged. The strict-change bound just proved yields \eqref{variationineq}.
\end{proof}

\section{Growth after removing terms}\label{growth}
The next two sections establish estimates used on both types of intervals. The main point is that the exponents of a term already removed can be arbitrarily large. In \eqref{system} those exponents appear only in the polynomials $P$. The degree of each polynomial is bounded in terms of the length of its list. We will estimate its effect one root at a time.

If the functions in a sum are almost equal, individual coefficients can be arbitrarily large compared with the sum. We will compare whole sublists by their values on small disks. All estimates will apply after removal of an arbitrary common list $E$.

The two types of intervals call for different scales. The parameter $N$ is a bound, up to an absolute factor, on the total size of the lists in a given comparison. The number $Y$ determines the radius $Y^{-100}$ on which we measure a sum. The quantity $L_N$ bounds errors in logarithms of norms. The quantity $G_N$ specifies a minimum distance from a cut between two groups. We use the following values.
\begin{center}
\small
\begin{tabular}{@{}lllll@{}}
\toprule
Use & $Y$ & $N$ & $L_N$ & $G_N$\\
\midrule
Long, wide gaps & $Y_l$ & $K\le N\le n$ & $N^2 n^\gamma\ell^{5/8}$ & $n^4/2$\\
Long, grid & $Y_l$ & $K\le N\le n$ & $N n^{3/2}\ell^{3/4}$ & $G$\\
Short & $Y_s$ & $S\le N\le2n$ & $N\max(N,Q)n^{2\gamma}\ell^{5/4}$ & $D_N n^{-2\gamma}\ell^{3/4}$\\
\bottomrule
\end{tabular}
\end{center}
Here $Y_s=\exp(10^{12} n^{2\gamma}\ell^{5/4})$ and $Q=\lceil n^{1-\gamma}\ell^{3/8}\rceil$. In all three rows $N^2\log Y=O(L_N)$. In the last two $N^{7/3}\ell=O(L_N)$ as well. In the first row we will keep the length factor of the transfer estimate. In the short case we use a grid of step $D_N=L_N/H_*$ with clearance $G_N$. Here $H_*=\lceil 10^7 n^{\gamma}\ell^{5/8}\rceil$. For long intervals we first split at gaps exceeding $n^4$. In the resulting lists the grid step $L$ from Section~\ref{global} and the local error bound $L_N$ serve different purposes.

\subsection{Comparing derivatives at a point}
Use $z=\log(x/T)$ and write
\[
 \mathcal J_k H(z)=(H(z),H'(z),\ldots,H^{(k-1)}(z)),\qquad
 m_H(t)=\sup_{|z-t|\le\rho}|H(z)|,\qquad \rho=Y^{-100}.
\]
Thus $\mathcal J_k$ records $k$ successive derivatives including the value of the function, while $m_H$ records a maximum on a small disk. We use that maximum because the value at the center may vanish. Functions of $x$ are composed with $Te^z$ in these formulas. Unless otherwise specified, vector norms in finite dimensions can be taken to be maximum norms.

For specified polynomials and $0<\eta\le1$, a point has \emph{clearance} $\eta$, or is \emph{regular at distance} $\eta$, if
$|x-\zeta|\ge\eta |x|$ for every root $\zeta$ of those polynomials. At such a point each $\partial_z\log P$ is $O(N^2/\eta)$ on a disk in the $z$ plane of radius $c\eta$ when $P$ has degree $O(N^2)$. In a disk of radius $\rho/2$ one can choose a point regular at distance $Y^{-105}$ for any prescribed set of at most $n^C$ roots, where $C$ is fixed. Indeed the forbidden disks have total diameter $O(n^C Y^{-105})=o(\rho)$ for each fixed $C$. The same holds on a circle of radius between $2\rho$ and $3\rho$ about the center, by excluding the small intervals of radii that meet a forbidden disk. We may use any two fixed positive multiples of $\rho$ in this argument.

Suppose after a common shift of exponents we have $|a_i|+|xb_i|\le M_0$ for $i\in I$, $|I|=s$. For $H$ in their span, the first $s$ components $U_0,\ldots,U_{s-1}$ of \eqref{system} and the vector $\mathcal J_s(S_E H)$ determine one another. At a point regular for all polynomials of that system, the two linear maps have norm at most
\begin{equation}\label{conversion}
                  (C n(1+M_0)/\eta)^{CN}.
\end{equation}
One can also recover derivatives up to order $2N$ (or any fixed multiple of $N$) with this bound. To see this, differentiate \eqref{system} repeatedly. The order $l$ derivatives of its coefficients are bounded by $l!(C/\eta)^l C(M_0+N^2/\eta+1)$ by Cauchy's formula. In one direction solve the equations successively for $U_j$. In the other direction compute successive derivatives of all $U_j$, using $U_s=0$. The product rule after division by the derivative factorial amounts to a sum of at most $O(N)$ terms at each step. This gives \eqref{conversion}, including the factorials on restoring the derivatives. The same argument with the common multiplier $P_E$ omitted applies to $\dt_E H$.

\subsection{The inverse of a triangular matrix}\label{tri}
We give an explicit formula that limits the loss when the path of integration runs near a pole. Write $I=(\alpha_1,\ldots,\alpha_s)$ and
\[
              P_j=P_{E,I_j},\quad 0\le j\le s,\qquad P_0=P_E.
\]
Let $B(z)$ be the matrix taking the coefficient vector on $I$ to the vector of $U_0,\ldots,U_{s-1}$ in \eqref{system}. Use row numbers $1,\dots,s$. We call the first $j$ indices of an ordered list its \emph{prefix} of length $j$, and call $P_j$ its prefix polynomial with $E$ understood. The matrix is upper triangular, with
\begin{equation}\label{triangular}
 B_{ki}=P_0 f_{\alpha_i}\frac{P_{E,I_{k-1},\alpha_i}}{P_{k-1}},\qquad
 (B^{-1})_{ij}=(-1)^{i+j}
                  \frac{P_{E,I_j\setminus \alpha_i}}{P_0 f_{\alpha_i}P_j},
                \qquad k\le i\le j .
\end{equation}
In this formula $\alpha_i$ denotes the term at position $i$. The first identity is the definition. For the second, take the leading square of size $j$. Its determinant is
$P_0^{j-1}P_j\prod_{l=1}^j f_{\alpha_l}$
by the diagonal entries. For the cofactor omit row $j$ and column $i$. The rows left, after division by $P_0$, apply the monic operators of orders $0,\ldots,j-2$ in $D$ to $\dt_E f$. Those operators come from the successive first-order factors in \eqref{system}. Their lower-order coefficients disappear in the determinant. Hence \eqref{monic} gives the same formula for this minor with column $i$ omitted from the list. This proves \eqref{triangular}, including $j=1$ with empty minor.

Two consequences will be used repeatedly.
\begin{enumerate}
\item The solution matrix (also called the transfer matrix) taking the vector at $u$ to that at $v$ is $B(v)B(u)^{-1}$. Its entry in position $(k,j)$ becomes holomorphic on multiplication by
\begin{equation}\label{clearing}
                P_{k-1}(Te^v)P_0(Te^u)P_j(Te^u).
\end{equation}
The same formula for clearing denominators holds for the solution matrix of any consecutive block of rows, with the coefficient of the next unknown in its last equation set to zero. We call such a coefficient linking consecutive equations a \emph{link}. Indeed products and inverses of upper triangular matrices restrict to their consecutive diagonal blocks. All denominators here have total degree $O(N^2)$, uniformly in the number of rows.
\item For any constant diagonal matrix $\Lambda$, the entries of
$B\Lambda B^{-1}$ are rational functions of $x$. Their numerators and denominators have degree $O(N^2)$, with denominators as in \eqref{clearing} at $u=v$. The factors $f_{\alpha_i}$ cancel. Such a matrix acts on the $U$ vector by multiplying each original coefficient by the corresponding entry of $\Lambda$.
\end{enumerate}

\subsection{Averaging over parallel segments}\label{blocks}
To bound growth along a segment, we first average over nearby parallel segments. A pole very close to the given segment can make a direct estimate poor. Its inverse distance, however, has a finite integral over a disk. Formula~\eqref{clearing} then lets us return to the original segment by the mean-value inequality for the logarithm of the modulus of an analytic function. In this subsection the estimates apply for any $1\le N\le 2n+1$ bounding the total list size up to a constant. Write $D_*=N^2$. For row $j$ of \eqref{system}, let $\Lambda_j$ contain the logarithms $\log(\zeta/T)$ of all nonzero roots of $P_0,P_j,P_{j-1}$, repeated with multiplicities and translated by $2\pi i\Z$. In any strip of bounded imaginary height each row has $O(D_*)$ such points. A linear factor contributes $x/(x-\zeta)$ to its logarithmic derivative. This is bounded outside unit disks about its logarithmic poles and bounded by $C/|z-\lambda|$ near such a pole $\lambda$. A root at zero just contributes one.

Consider a segment $[u,u+h]$ of length at most $d$, with $d$ below a fixed small absolute constant. Assume that the segment and its translates by $|\omega|\le 2d$ are in $|x|<.8$. Let $\nu_j$ count the occurrences in $\Lambda_j$ within $4d$ of the segment, or be any larger number. For a consecutive set $A$ of rows, write $T_A(v,u)$ for its homogeneous solution matrix from $u$ to $v$. Use the operator norm for the maximum vector norm. Let $H(h)$ bound
\begin{equation}\label{diagonal}
       \re\left[\left(a_i-\frac{b_i x}{1-x}\right)h\right]
\end{equation}
for all its rows and all points on the translated segments. In particular $H(h)$ may be negative.

\begin{lemma}\label{singleblock}
Suppose the two endpoints are at distance at least $d e^{-\lambda}$ from the specified logarithmic poles, with $\lambda\ge\ell$. Then
\begin{equation}\label{single}
 \log\|T_A(u+h,u)\|\le H(h)+
     C D_* \lambda+
     C\frac{|h|}{d}\left(D_*+\left(\sum_{j\in A}\nu_j^2\right)^{1/2}\right).
\end{equation}
\end{lemma}

\begin{proof}
First translate both endpoints by the same $\omega$, uniform in the disk $|\omega|\le d$. Almost surely the translated segment avoids all poles. The log of the maximum norm of a solution increases by at most the integral of the largest real diagonal increment plus the absolute off-diagonal increment. This follows by differentiating a component attaining the maximum, using the upper right derivative at ties. The off-diagonal coefficient is bounded. The part of the diagonal from the powers contributes at most $H(h)$.

At any fixed fraction of the segment, the translated point is uniform on a disk of radius $d$. Poles outside the indicated neighborhoods contribute $O(D_*/d)$ per unit length. For each translated point choose a row maximizing the sum of its nearby inverse distances, using the least index at ties. Let $E_j$ be the region of the translating disk on which row $j$ is chosen. For any point $\xi$,
\[
                  \int_{E_j}\frac{d{\rm area}(z)}{|z-\xi|}
                                     \le C |E_j|^{1/2}.
\]
Here $|E_j|$ denotes area. Split the integral at radius $|E_j|^{1/2}$, using the full disk inside and the area bound outside. Summing over the poles of row $j$, then over the rows, bounds the average of the maximum by
\[
       \frac C{d^2}\sum_{j\in A}\nu_j |E_j|^{1/2}
            \le \frac C d\left(\sum_{j\in A}\nu_j^2\right)^{1/2}.
\]
Integrating over the parameter of the segment proves the desired mean bound without the term $C D_*\lambda$.

For each entry multiply by \eqref{clearing} and apply the disk submean inequality to the log modulus of the resulting holomorphic function of $\omega$. For a linear factor the maximum log modulus on the disk exceeds its value at the center by at most $C+\lambda$. Indeed the change of $x$ has magnitude $O(d |x|)$ at either end, and at the center $|x-\zeta|\ge c d e^{-\lambda}|x|$. The three polynomials thus contribute $O(D_*\lambda)$ upon division at the center. Passing from entries to the norm contributes only $O(\ell)$ in the logarithm. This proves \eqref{single}.
\end{proof}

\subsection{Combining consecutive blocks}
Suppose every point of the segment has the clearance $de^{-\lambda}$, and use a common bound $H(h)$ for the rows. For a portion of relative length $\alpha$ we may use $\alpha H(h)$ and the original $d$ and $\nu_j$. Write
\[
                         m=\frac1{D_*}\sum_{j\in A}\nu_j ,
\]
taking the actual counts here. Greedily split $A$ into consecutive blocks with sum of counts at most $C_0D_*\ell^{1/3}(1+m)^{2/3}$ in each. Choose $C_0$ at least twice the constant bounding any one row count in units of $D_*$. Then each block except possibly the last uses at least half the allowance, so there are $O(1+(m/\ell)^{1/3})$ blocks. In each,
\[
           \left(\sum\nu_j^2\right)^{1/2}
                   \le(\max\nu_j\sum\nu_j)^{1/2}\le C D_*\ell^{1/6}(1+m)^{1/3}.
\]

Apply variation of constants at the links between blocks. An entry of the solution is an ordered integral over the times at which it passes from one block to the preceding one. Each visited block is used on one subsegment, and the relative lengths add to one. To see this directly, the last block solves its homogeneous equation. In the preceding block integrate the product of its homogeneous solution from the insertion time to the end, the link, and the last block's solution up to the insertion time. Repeat up the system. A product with $j$ links has link factors and integration volume bounded together by $(C|h|)^j/j!$. There is just one chain for a specified starting and ending block. The extra term in the logarithm from summing over endpoints is $O(\ell)$.

Consequently the middle error in \eqref{single} occurs once per block. In the last error the lengths of all portions sum to $|h|$. We get
\begin{equation}\label{adapt}
      \log\|T_A(u+h,u)\|\le H(h)+C N^2\lambda\big(1+(m/\ell)^{1/3}\big).
\end{equation}
Here the error proportional to the lengths totals at most $C D_*\ell^{1/6}(1+m)^{1/3}$ and $\ell\le\lambda$. For a segment of length at most one we can subdivide into a bounded number of pieces of fixed maximum length, assuming a fixed margin for translation. For real projections in $[r,r+1]$, $r\in\Z$, we can take $m=m_r$ by counting the logarithmic poles with real parts in $[r-2,r+3]$ in a fixed strip of bounded height containing all the translates, then dividing by $D_*$. In particular
\begin{equation}\label{mass}
           \sum_{r\in\Z}m_r=O(|A|),\qquad m_r=O(N).
\end{equation}
These bounds include the copies of the same polynomial in different rows. Without tracking the counts one can always use the error $O(N^{7/3}\lambda)$ in \eqref{adapt}.

\subsection{Moving the center of a small disk}
Here we need a bound even when the endpoints have much smaller clearance than powers of $n$. One further average suffices. In the setting of \eqref{single}, suppose just the two endpoints have clearance $d e^{-\lambda_0}$ with $\lambda_0\ge\ell$. We claim
\begin{equation}\label{twice}
      \log\|T_A(u+h,u)\|\le H(h)+C(N^2\lambda_0+N^{7/3}).
\end{equation}
We prove the bound entry by entry, fixing the initial and final rows before taking any means. Translate the entire segment by $\omega$ uniform on $|\omega|\le d$. Divide the rows into consecutive blocks of at most $\lceil N^{2/3}\rceil$ rows. There are $O(N^{1/3})$ blocks. For the fixed entry the ordered integral uses just one entry on each visited block. The indices at every intermediate link are fixed, since the link connects consecutive rows. Only the entry and exit times vary.

For a visited block on a portion of relative length $\theta$, use the proof of Lemma~\ref{singleblock} with a further translation of radius $d$. We retain the actual loss from dividing by \eqref{clearing} at the center of this second averaging disk. For each of the three specified polynomials the loss is at most the sum over its roots of
\[
             C+\log^+\frac{C d}{\dist(\lambda,[u,u+h]+\omega)},
\]
where for a nonzero root we take its nearest logarithmic copy $\lambda$. A root at zero contributes $O(1)$. This bound holds uniformly over the choice of the portion. It follows from the linear factor comparison in Lemma~\ref{singleblock}, using the distance to the entire first translate to bound the loss at either endpoint. The expected loss per root over $\omega$ is $O(1)$, since the probability that the translated segment comes within $d e^{-t}$ of a copy is $O(e^{-t})$ for $t\ge0$, by the area of a tube. Only a bounded number of copies are relevant. The polynomials in this estimate are fixed for the chosen entry, so each block has expected loss $O(N^2)$ even after taking the supremum of this loss over all times.

The remaining log bound for that entry is $\theta H(h)+C\theta N^2(1+N^{1/3})$ by the area estimate above. In the ordered integral the $\theta$'s sum to one. Bound the links and integration volume as before. Thus the average log modulus of the full translated entry is at most $H(h)+O(N^{7/3})$. Clear its three endpoint polynomials once more and apply submean to return to the original endpoints. This last step contributes $O(N^2\lambda_0)$ by the given clearance. Taking the matrix norm after this estimate adds only $O(\ell)$, proving \eqref{twice}.

We assume $M_0\le Y^{10}$ on the neighborhoods in question. Write $h=S_E H$ with $H$ in the span of the retained list $I$. For centers $t,t'$ with $|t'-t|\le d$, $\rho\le d\le1$, we have
\begin{equation}\label{moving}
             \log m_h(t')-\log m_h(t)\le C(L_N+d M_1),
\end{equation}
where $M_1$ bounds $|a_i-b_i x/(1-x)|$ for the retained terms on the required neighborhoods. In the long case with wide gaps assume also $d\le n^{-2}$ and $|xb_i|\le 2$ on a fixed small neighborhood of the path. We can take $M_1=C M_0$ in $|x|<.8$. Outside the wide-gap case, for small $d$ all points used are within $10d$ of $t$. We assume a fixed margin in the analytic domain as usual.

\begin{proof}
Choose $u$ within $\rho/2$ of $t$ regular at distance $Y^{-105}$ and take a circle about $t'$ of radius between $1.1\rho$ and $1.4\rho$ with this same regularity, by the exclusion of radii in Section~\ref{growth}. Connect $u$ to any point $v$ of the circle. Then $|v-u|\le 3d$. For wide gaps use \eqref{single} with a small fixed averaging radius. The power contribution is $O(d(M_1+1))$ by the extra assumption, and the other contributions are $O(N^2\log Y+dN^{5/2})=O(L_N)$. In the other two cases proceed as follows. For small $d$ use \eqref{twice} at scale $3d$ with $\lambda_0=C\log Y$, since regularity in $x$ gives comparable log clearance. For larger $d$ use a bounded number of steps along the segment, each with the required margin. The intermediate points can be moved within $\rho$ to make them regular for the same polynomials. Thus the total logarithmic bound is
\[
                     O(N^2\log Y+N^{7/3}+d M_1)
                                         =O(L_N+d M_1).
\]
Cauchy's formula bounds $\mathcal J_s h(u)$ by $Y^{O(N)}m_h(t)$, and \eqref{conversion} converts this to the initial $U$ vector at the same expense. Take its first component at the target and use the maximum principle. This proves \eqref{moving}. For $d=\rho$ and $t'=t$ the same argument and Cauchy's formula give, at any such regular $u$,
\begin{equation}\label{local}
 \left|\log m_h(t)-\log\|\mathcal J_s h(u)\|\right|\le C L_N .
\end{equation}
\end{proof}

\subsection{Growth over many unit intervals}\label{direction}
Here we use either choice of $Y$ and allow any size parameter $1\le N\le2n$ bounding the total length up to a constant. Suppose $|a_i|+|xb_i|\le Y^{10}$ for the retained terms on the needed neighborhoods. Write $h=S_E H$ as in \eqref{moving}. We take $H$ to be a nonzero combination on the retained list $I$.

For $u,v$ with horizontal distance $b$ and vertical distance at most $10b$, with $b\le n^{10}$, suppose $|a_i|\le A$ and $|xb_i|\le B$ for all retained terms. On segments with a fixed margin within $|x|<.8$ we have
\begin{equation}\label{pathmany}
 \log m_h(v)-\log m_h(u)
       \le (A+CB)b+C\big(N^2\log Y +N^2\ell(1+b)+N^{7/3}\ell^{2/3}(1+b)^{2/3}\big).
\end{equation}
If $b>n^{10}$ the same assertion holds when the vertical distance is at most one.

\begin{proof}
Join a regular starting point within $\rho/2$ to a point on a regular target circle as in \eqref{moving}. For $b\le10\rho$ the assertion follows from the proof of \eqref{moving}, using its explicit bound $O(N^2\log Y+N^{7/3})$ and $\rho Y^{10}=o(1)$, so assume $b>10\rho$. The horizontal distance is now $b'=b+O(\rho)$, and the slope of the segment is bounded by an absolute constant. Translate both endpoints by a uniform complex number in a disk of small fixed radius. Take $\lambda\ge\ell$ minimal for clearance $e^{-\lambda}$ of the whole translated path from logarithmic poles. For $b\le n^{10}$ the segment lies in a strip of height $O(1+b)$, so at most $O(n^{13})$ poles are relevant. The area in the translating disk excluded by one pole is $O(e^{-\lambda})$ since only the part of the line passing through a bounded disk matters. For longer paths the vertical distance is bounded and there are just $O(n^3)$ relevant poles. Thus
\begin{equation}\label{translated}
             \Pr(\lambda>t)\le C n^{13}e^{-t},\qquad t\ge\ell .
\end{equation}

Split the translated path at the integer values of the horizontal coordinate. In each unit strip subdivide a bounded number of times as needed for \eqref{adapt}. For strip $j$ use $m_j$ equal to a constant times the number of occurrences of nonzero polynomial roots in the rows with log radii in $[j-2,j+3]$, divided by $N^2$. Here and below the log radius is $\log(|\zeta|/T)$. At a given horizontal coordinate we only need copies in a bounded range of heights about the path. Thus \eqref{mass} holds even on the sloping paths, by counting each occurrence only a bounded number of times. In particular H\"older's inequality gives
\[
             \sum_{j\ \mathrm{visited}}m_j^{1/3}
                            \le C(1+b)^{2/3}N^{1/3}.
\]
The powers contribute at most $(A+CB)b'$. Sum \eqref{adapt}, use $\mathbb E\lambda=O(\ell)$ from \eqref{translated}, and apply the submean inequality with \eqref{clearing} to return to the original endpoints, with a loss of $O(N^2\log Y)$. The derivative conversions and maximum principle are as in \eqref{moving}, and $A,B$ may be capped at $Y^{10}$. This proves \eqref{pathmany}.
\end{proof}

\subsection{Growth after whole turns around zero}\label{wholeturns}
When the scaled second exponents are small, we can improve the dependence on horizontal length in \eqref{pathmany}. The key observation is that the matrix giving the change in the solution after an integer number of turns around zero is rational in the starting point. The number of turns has no effect on its degree.

Use a combined list of length $O(M)$ including $E$, $S\le M\le 2n$. Throughout this subsection and the next assume $|x|\le .7$ and $|xb_i|\le 2$ for all retained indices, with no restriction on $E$. The same proofs work with a small fixed enlargement of these bounds within $|x|<.8$. We call a radius regular with parameter $\lambda\ge\ell$ if the distance in logarithmic radius from each nonzero root of the prefix polynomials is at least $e^{-\lambda}$. The prefix polynomials include $P_0$.

Write $T_{\rm all}(v,u)$ for the full solution matrix from $u$ to $v$ in the log coordinate. We claim that for a point $v$ at a regular radius and $y\in\R$,
\begin{equation}\label{manyturn}
 \log\|T_{\rm all}(v+iy,v)\|\le
     C\big(M^{5/2}+M^2\lambda+M\log(2+|y|)\big).
\end{equation}
The same estimate holds in reverse and on any consecutive diagonal block.

\begin{proof}
First suppose $y=2\pi j$ with $j\in\Z$. By \eqref{triangular} the solution matrix at $x=Te^v$ equals
\[
        B(v)\operatorname{diag}(e^{2\pi i j a_i})B(v)^{-1}.
\]
Indeed the logarithm of $1-x$ is single-valued in the unit disk. Section~\ref{tri} gives rational entries with numerator and denominator degrees $O(M^2)$.

For $-\sqrt M\le t\le0$ write $r_t=|x|e^t$ and form
\[
          \Omega(t)=\sum_{\zeta}
          \log\frac{r_t+|\zeta|}{|r_t-|\zeta||},
\]
counting roots in all three polynomials $P_0,P_l,P_{l-1}$ for each row $l$, with repetitions. A zero root contributes nothing. The contribution of each nonzero root has a bounded integral on the whole line, by the logarithmic singularity at equality and the exponential decay on both sides. There are $O(M^3)$ occurrences. Choose $t$ with $\Omega(t)\le C M^{5/2}$.

At this radius, on a vertical path the scalar solution on row $l$ is given by the ratio of the two values of
\[
                  f_i P_0 P_l/P_{l-1}.
\]
The first power has constant modulus, and the second changes by a bounded factor since $|b_i|r_t\le2$. Each polynomial root contributes at most its summand in $\Omega$ in the logarithm. In the ordered integrals of Section~\ref{blocks} each row occurs on only one portion of a path, even when the path makes many turns. The links and the integration volume for $p$ steps contribute at most $(C|j|)^p/p!$ with $p=O(M)$. This bounds the logarithm of the norm on the entire circle by $C(M^{5/2}+M\log(2+|j|))$.

To return to the original radius, clear the denominator of each rational entry. A linear factor at a point of the chosen circle divided by its value at $x$ has modulus at most $C e^\lambda$ by regularity. The numerator is polynomial, so increasing the radius by a factor $e^{-t}$ adds at most its degree times $|t|$ to the log of its maximum modulus. This last assertion follows by applying the maximum principle to the reversed polynomial. Dividing by the denominator gives \eqref{manyturn} for whole turns.

For a remaining vertical displacement of length at most $2\pi$, use a bounded number of applications of \eqref{twice} at a small fixed scale. The power contribution is $O(1)$ since the displacement is purely imaginary and $a_i$ is real. The radius is regular throughout. This adds $O(M^2\lambda+M^{7/3}\ell)$, which is $O(M^2\lambda+M^{5/2})$ since $M\ge S$. Taking $v+iy$ as the starting point and changing $y$ to $-y$ bounds the inverse matrix as well. Consecutive diagonal blocks are restrictions of the same transfer.
\end{proof}

\subsection{A half-plane estimate for a block}\label{halfplane}
In this subsection use $S\le M\le 2n$ as a bound up to a constant for the prefix through the block in question, including $E$. Let $\re u\le\re v$, $b=\re(v-u)$, and suppose both endpoints have clearance $e^{-\lambda}$ from the logarithmic poles of this prefix, with $\lambda\ge\ell$. For a consecutive block $A$ we have
\begin{equation}\label{halfgrowth}
\begin{aligned}
  \log\|T_A(v,u)\|&\le -d b+\mathcal R
                    &&\text{if }a_i\le-d\quad(i\in A),\\
  \log\|T_A(u,v)\|&\le -d b+\mathcal R
                    &&\text{if }a_i\ge d\quad(i\in A),\\
  \mathcal R&=C\big(M^{5/2}+M^2(b+\lambda)+M\log(2+|v-u|)\big).
\end{aligned}
\end{equation}
The bounds on $|x|$ and $|xb_i|$ are needed at $v$ and then hold throughout the half-plane to its left. The number $d$ can also be negative. In applying \eqref{manyturn} to a block we stop the list at the end of the block. This does not change the transfer on that block by Section~\ref{tri}.

\begin{proof}
First assume both radii are regular with parameter $\lambda$. Fix $v$ and vary the other endpoint $z$ in $\re z\le\re v$. In the first inequality take the entry in row $k$, column $j$ of $T_A(v,z)$ and multiply by $P_0(Te^z)P_j(Te^z)$. In the second use the entry of $T_A(z,v)$ and multiply by $P_{k-1}(Te^z)$. These are precisely the necessary factors at the moving endpoint in \eqref{clearing}. Divide each polynomial multiplier $P$ by the constant
\[
                |\operatorname{lc}P|\prod_{\zeta:P(\zeta)=0}
                                      (|Te^v|+|\zeta|).
\]
Its normalized modulus is at most one on the half-plane. At $z=u$ it is at least $\exp(-C M^2(b+\lambda))$, by comparing individual factors and using $|Te^u|=e^{-b}|Te^v|$.

Multiply the resulting entry by $e^{d(v-z)}$. We now have a bounded analytic function on the half-plane for these fixed data. To see boundedness, expand the matrix product in \eqref{triangular}. Only indices in the block occur. For the first estimate the dependence on the first powers is $e^{(a_i+d)(v-z)}$, of modulus at most one. In the second it is $e^{(d-a_i)(v-z)}$ with the same property. All remaining factors at $z$ are polynomials and powers of $1-Te^z$ bounded for the given data. The bound at this step need not be uniform.

On the boundary the uniform estimate \eqref{manyturn} applies. Divide also by $(1+v-z)^p$ for an integer $p=O(M)$ chosen large enough to absorb its polynomial growth in $|\im(v-z)|$. The extra term on the boundary in the logarithm is $O(M)$, since $2+|y|\le3|1+iy|$. The quotient tends to zero on growing semicircles, so the maximum principle and restoration of the factors at $u$ give \eqref{halfgrowth}.

For general endpoints, translate $u,v$ together by a uniform complex number in a disk of small fixed radius. For the least common radial regularity parameter $\lambda'\ge\ell$ at the translated points, $\Pr(\lambda'>t)\le C n^3 e^{-t}$ for $t\ge\ell$. This follows by excluding intervals in the real part of the translation, so $\mathbb E\lambda'=O(\ell)$. The displacement is unchanged. Use the preceding bound and return by submean with all the factors in \eqref{clearing}, exactly as in Lemma~\ref{singleblock}. The additional term in the logarithm is $O(M^2\lambda)$. This proves the two estimates.
\end{proof}

\subsection{Decay from a cut on the first axis}\label{decaycut}
Use the long parameters of Section~\ref{growth} with $K\le N\le n$. Write $h=S_E H$ for a nonzero sum after removal. Assume $|E|=O(K)$, the total length is $O(N)$, and $|a_i|\le Y_l^{10}$, $|xb_i|\le1$ on the retained list. Consider the segment and the allowed vertical displacements of \eqref{pathmany}, using the same fixed margin for translations. For rightward movement through horizontal length $b$, assume one of the following.
\begin{enumerate}
\item In the wide-gap case all retained $a_i\le -n^4/2$. Put $g=n^4/2$.
\item In the grid case all retained $a_i\le-G$, and
\[
                  \#\{i:|a_i|\le d\}\le C n d/L\qquad (d\ge G).
\]
Put $g=G$.
\end{enumerate}
In each case, for the corresponding value of $L_N$,
\begin{equation}\label{oneway}
          \log m_h(v)-\log m_h(u)\le -g b/4+C L_N .
\end{equation}
For $a_i\ge g$ use the corresponding direction to the left with the same count hypothesis in the grid case.

\begin{proof}
For $b\le10\rho$ use the proof of \eqref{moving}, with $g\rho=o(1)$. Otherwise take a regular starting point near the first center and a regular target circle about the second as in \eqref{moving}, using clearance $Y_l^{-105}$. This changes the horizontal length to $b'=b+O(\rho)$.

For wide gaps split the path into $O(1+b')$ short segments and move intermediate points by at most $\rho$ to obtain clearance $Y_l^{-105}$. For $b'\ge c_0$, where $c_0>0$ is a small absolute constant, use nearly equal pieces with horizontal lengths comparable to $c_0$. For $b'<c_0$ use one piece. The ratio of length to horizontal length stays bounded. Use \eqref{single} on each with a small fixed averaging radius. The powers contribute at most $-g b'+O(b')$ in total, since the scaled second exponents stay bounded. The remaining terms contribute
\[
             C N^2(1+b')\log Y_l+C N^{5/2} b'.
\]
All terms proportional to $b'$ are absorbed by $g b'/2$, since $g=n^4/2$. The remainder is $O(L_N)$, including the conversions, giving \eqref{oneway}.

For grid gaps order the rows by increasing $|a_i|$ and use consecutive blocks
\[
            d\le |a_i|<2d,\qquad d=G,2G,4G,\ldots .
\]
At the first $d\ge NL/n$ include all remaining rows in the final block. Each prefix through a block has size including $E$ at most a constant times
\[
              M_d=\min(N,K+n d/L).
\]
In particular
\[
 \max_d M_d^2/d\le C(K^2/G+n^2/L)=o(1),\qquad
 \sum_d M_d^{5/2}\le C(N^{5/2}+K^{5/2}\ell)=O(N n^{3/2}).
\]
The sum uses geometric growth of $nd/L$ up to the last block, and $K^{3/2}\ell=O(n^{3/2})$. Also $\sum_d M_d^2\ell=O(N n^{3/2})$, since $M_d\ge K$ and $\ell\le\sqrt K$.

Translate the segment as in \eqref{translated}, with clearance $e^{-\lambda}$ for the whole translated segment and $\mathbb E\lambda=O(\ell)$. Apply variation of constants at links between the blocks as in Section~\ref{blocks}. Each block is used on one subsegment of horizontal length $b_d$ with actual length $O(b_d)$. By \eqref{halfgrowth} the logarithm of its norm is at most
\[
       -d b_d+C M_d^2 b_d+C(M_d^{5/2}+M_d^2\lambda).
\]
Here we absorbed the length logarithm by $\log(2+C b_d)=O(1+b_d)$. The first two terms sum over the visited blocks to at most $-g b'/2$. The links and ordered integration volumes together give a factor bounded by $\exp(C b')$ apart from polynomial factors. Take the mean of the logarithmic bound and return to the original endpoints using \eqref{clearing}. The resulting logarithmic bound is $O(N n^{3/2}+N^2\log Y_l)=O(L_N)$. The conversions at the ends and the maximum principle give \eqref{oneway}. For leftward movement use the second estimate of \eqref{halfgrowth} or reverse the signs of the increments in the wide-gap proof.
\end{proof}

\section{Recovering part of a sum}\label{projection}
To control cancellation we cut a list along one of the two exponent axes. At an auxiliary radius the terms on opposite sides decay in opposite directions. We will prove that the matrix selecting the terms on one side has bounded norm there, then transfer that matrix to the desired radius by polynomial interpolation.

We begin with a larger gap that works for arbitrary placements of the terms. Repeated application to shorter lists will give the smaller gaps we need.

\subsection{Recovering a group across a wide gap}
For $S\le M\le 2n$ put
\[
  R=R_M=10^{18}
  \begin{cases}
      n^\gamma\ell^{5/8}&\text{on long intervals, wide gaps},\\
      n^{3/2}\ell^{3/4}/M &\text{on long intervals, grid},\\
      n^{2\gamma}\ell^{5/4}\max(1,Q/M)&\text{on short intervals},
      \end{cases}
\]
\[
  F_M=\begin{cases}
       n^4/4&\text{on long intervals, wide gaps},\\
       M^2\ell^{1/4}&\text{on the grid and on short intervals}.
       \end{cases}
\]
We use $M\ge K$ on long intervals. We have $10^4\log Y<R$ for both choices of $Y$, and $M^2R=O(L_N)$ whenever $M=O(N)$ in the setting of Section~\ref{growth}. In the last two cases $R\ge c n^{1/2}\ell^{3/4}$.
\begin{lemma}\label{widecut}
Let $E,I,J$ be disjoint lists of total size $O(M)$. Suppose that after a common shift
$|a_i|+T|b_i|\le Y^{500}$ for $i\in I\cup J$, where $0<T\le .7$. The exponents in $E$ are unrestricted. In one coordinate, either $u_i=a_i$ or $u_i=Tb_i$, suppose $I,J$ lie on opposite sides of a cut $u=c$, with
\begin{equation}\label{widecond}
                         |u_i-c|\ge F_M\qquad (i\in I\cup J).
\end{equation}
At a point with $T e^{-H_*-1}\le |x|\le 3T$, $|x|<.8$, regular at distance $Y^{-105}$ for the prefix polynomials of the combined list after $E$ in the order used below, the matrix selecting either part in the $U$ coordinates of \eqref{system} has norm at most $\exp(C M^2R)$.
\end{lemma}

\begin{proof}
We can assume both lists are nonempty. Center the separating coordinate at $c$. This increases the size bound by at most a constant factor. Common shifts leave the selection matrix unchanged, since they multiply every component of each $U$ vector by the same nonzero function.

\stephead{Coordinates in which to compare the lists.} First consider the following two situations. Use $t+i\phi$ as the log variable and $-3R\le t\le -R$, $|\phi|\le .1$.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Coordinate of the cut & Auxiliary variable\\
\midrule
$a_i$ & $x=T e^{t+i\phi}$\\
$Tb_i$, with $T>e^{-4R}$ & $1-x=e^{t+i\phi}$\\
\bottomrule
\end{tabular}
\end{center}
In the second case use reflection. It exchanges the roles of $a_i,b_i$ and replaces $D$ by $-D$. Each $P$ of list size $j$ changes by $(-1)^{\binom j2}$ after substitution, and a monic operator of order $j$ changes by $(-1)^j$. Thus the two $U$ vectors differ by fixed signs. All matrix norm bounds are unchanged.

In either variable the absolute sizes of the exponents after scaling the second by the modulus of the small variable are at most $\exp(CR)$. The second term in the slope in \eqref{diagonal} is $o(1)$, even on translates by a small fixed amount. The first exponent is the signed distance from the cut, or that distance divided by $T$ in the reflected case. Name the negative side $I$ and the positive side $J$. We seek decay to the right on $I$ and to the left on $J$.

\stephead{Choosing a radius.} Order the combined list as $I$ followed by $J$, in arbitrary order within each. Use \eqref{system} for this combined list after $E$, and also for $J$ alone after $E$ in the same order. We need propagation on the two diagonal blocks of the combined system and the separate $J$ system. Put $t_0=-R$.

Exclude angles within $n^{-12}$ modulo $2\pi$ of the arguments of the nonzero roots in both systems in the small variable. At most $O(n^3)$ such exclusions leave a set of angles of length bounded below by an absolute constant. The whole horizontal segment for each such angle has logarithmic clearance at least $n^{-12}$.

\stephead{Decay up to the chosen point.} Fix one retained angle. We claim that on $[t_0-u,t_0]$, uniformly for $0\le u\le R$, on $I$ in the forward direction and $J$ in the backward direction, including the separate $J$ system, the homogeneous solution matrix has norm at most
\begin{equation}\label{decay}
                          \exp\{-c_1 F_M u+o(M^2 R)\}.
\end{equation}
For wide gaps, split into $O(1+u)$ pieces and use \eqref{single} with a small fixed averaging radius. The log bound is $-F_Mu/2+O(M^2\ell(1+u)+M^{5/2}u)$. This gives \eqref{decay} since $F_M=n^4/4$ and $\ell=o(R)$. For the long grid case and for short intervals use \eqref{halfgrowth} directly, with $d=F_M$ and $\lambda=O(\ell)$. The scaled second exponents in the auxiliary variable have modulus at most one, and the actual first-exponent separation in the reflected case is at least $F_M/T$. This works on all three sets of rows. In the required direction the logarithm of the norm is at most
\[
       -F_M u+C\big(M^{5/2}+M^2(u+\ell)+M\log(2+u)\big)
                 \le -F_M u/2+o(M^2 R),
\]
since $R\ge c n^{1/2}\ell^{3/4}$. This proves \eqref{decay} also for this case.

\stephead{The remaining case of a cut in the second coordinate.} Suppose $T\le e^{-4R}$. Use $x=T e^{t+i\phi}$, $2R\le t\le3R$, $t_0=3R$, with the same angle exclusion. Use the same two systems, ordering $I$ before $J$. Name the larger side in $Tb_i$ now $I$, and the smaller $J$. The absolute values of $a_i$ are at most $Y^{500}$, and on the strip and its small translates $\re(x/(1-x))\ge c T e^{2R}$. Thus the real part of the slope is at most $-c F_M e^{2R}$ on $I$ and at least $c F_M e^{2R}$ on $J$. The exponent sizes used in \eqref{conversion} are at most $\exp(CR)$. On a subinterval of length $u$ all polynomial logarithmic derivatives on the path are bounded by $O(M^2 n^{12})$ by the angle exclusion. This is negligible compared with $F_Me^{2R}$. The maximum norm inequality used in Lemma~\ref{singleblock}, without translation, gives \eqref{decay}. 

\stephead{Recovering the two parts.} Let $X(t)$ be the combined $U$ vector of a sum, $Y_J(t)$ the vector in the same system of its $J$ part alone, and $Z_J(t)$ the vector of this part in the separate $J$ system. The bottom $|J|$ entries of $X$ and $Y_J$ are equal, because these rows vanish on the terms of $I$. Write the common vector as $V$. By \eqref{decay},
\[
       \|V(t_0-u)\|\le \exp\{-c_1 F_M u+o(M^2R)\}\|X(t_0)\| .
\]
At either endpoint of the full interval of length $R$, passage between $Y_J$ and $Z_J$ contributes at most $\exp(C M R)$ in either direction. Indeed both first components are the same function $S_E F_J$. Convert to its derivatives by \eqref{conversion}, using higher derivatives from the separate system as necessary. All the required relative clearances are at least $c n^{-12}$. Consequently
\[
       \|Y_J(t_0-R)\|\le
           \exp\{-c_1 F_M R+o(M^2 R)\}\|Y_J(t_0)\| .
\]

Propagate the top $|I|$ entries of $Y_J$ forward from $t_0-R$ to $t_0$. The homogeneous term uses \eqref{decay} on $I$. The only forcing is the first entry of $V$ multiplied by a bounded link. For a forcing time $t_0-u$ use \eqref{decay} from there to $t_0$ and the preceding bound for $V$. Including the bottom entries at the end gives
\[
 \|Y_J(t_0)\|\le e^{-2c_1 F_MR+o(M^2R)}\|Y_J(t_0)\|
                         +e^{o(M^2 R)}\|X(t_0)\| .
\]
The two bounds under the integral give the factor $\exp(-2c_1F_M u+o(M^2R))$. The length is at most $R$, and $F_M/M^2\to\infty$. Absorb the first term. Since every starting vector $X(t_0)$ occurs by triangular invertibility, this proves the desired projection estimate at this radius for all retained angles. Subtract this part from the full vector to recover the other part.

\stephead{Returning to the required point.} Each entry of the projection is a rational function in $x$ by Section~\ref{tri}. We know its bound on a set of angles of length bounded below on a circle of radius $r$ about $0$ or $1$. In the first case $e^{-3R}T\le r\le e^{3R}T$. In the reflected case $r\ge e^{-2R}$ and $T> e^{-4R}$. The possible signs from reflection do not affect these bounds.

For a nonzero entry let $D'$ be the degree of its numerator. Choose $D'+1$ angles from the set at pairwise distances at least $c/(D'+1)$ by successive exclusions. In Lagrange interpolation of the numerator each linear factor in a basis polynomial has modulus at most $C(D'+1)e^{C R}$ at the target, using the radius and the distance to the circle center. Each denominator factor at a sample, divided by the corresponding factor at the target, is at most $C Y^{105} e^{H_*+C R}$ in modulus by target regularity. In detail the denominator factor at the target has modulus at least $cY^{-105}(|x|+|\zeta|)$, whereas its modulus at a sample is at most $r+|\zeta|$ or $1+r+|\zeta|$. Use $|x|\ge T e^{-H_*-1}$, and in the reflected case also $T>e^{-4R}$. This is where we can keep the cut fixed even when $|x|/T$ has become very small. The numerator and denominator degrees are $O(M^2)$. Hence returning to the target adds at most
\[
                          C M^2(R+H_*+\ell+\log Y)=O(M^2R)
\]
to the logarithm of the bound. This proves the lemma.
\end{proof}

\subsection{How to undo a removal}\label{distance}
We will use the estimate twice. The larger list will occur only in comparisons across a large gap. Work at a fixed point as in Lemma~\ref{widecut}. Choose it regular for every prefix polynomial used in the comparisons, including separate lists. There will be at most $O(\log\ell)$ successive reductions in a comparison and only polynomially many roots to avoid. In this subsection all exponents outside $E$ satisfy the bound of that lemma. The total list size is $O(N)$. Each extra list added to $E$ can be in any order. The monic operator is independent of this order.

For a list $A$ write $\mathcal S_A$ for the complex span of its terms. For $H\in\mathcal S_A$ use the norm
\[
                |H|_{E,A}=\|\mathcal J_{|A|}(\dt_E H)\|
\]
at the fixed point. This is a norm by \eqref{monic}. Use zero for the norm on the zero space. If $A\subset A'$ and $H\in\mathcal S_A$, then
\begin{equation}\label{extension}
        |H|_{E,A}\le |H|_{E,A'}\le e^{C N\log Y}|H|_{E,A}.
\end{equation}
The second inequality is \eqref{conversion} for the monic operators, keeping extra derivatives. Throughout we abbreviate concatenation by a plus sign between list names.

For disjoint $A,B$ and $H\in\mathcal S_A$ we have
\begin{equation}\label{distanceeq}
 e^{-C N\log Y}|H|_{E+B,A}
 \ \le\ \inf_{G\in\mathcal S_B}|H+G|_{E,A+B}\
 \le\ e^{C N\log Y}|H|_{E+B,A}.
\end{equation}
Indeed one can apply the $|B|$ successive first-order factors for $B$ to the derivatives of $\dt_E(H+G)$. The result gives the first $|A|$ derivatives of $\dt_{E+B}H$ because the operator vanishes on the added combination. The product rule as in \eqref{conversion} proves the left inequality.

For the other direction choose $G$ so the first $|B|$ derivatives of $\dt_E(H+G)$ vanish. This is possible by \eqref{monic} for $B$. Write $V_j=\dt_{E+B_j}(H+G)$ with $B_j$ the first $j$ terms of $B$. Each $V_j$ for $j<|B|$ has zero initial value. Using $D V_j=c_{j+1}V_j+V_{j+1}$ from the first-order factors, compute the derivatives in increasing order, starting with the given derivatives of $V_{|B|}$. At row $j$ we obtain derivatives through order $|A|+|B|-j-1$. The coefficients $c_{j+1}$ are logarithmic derivatives of the next images and have the same derivative bounds as in \eqref{conversion}. The resulting factor is at most $e^{C N\log Y}$ and proves the upper bound.

Say that a cut separating $A,B$ after $E$ satisfies the estimate below if for $H\in\mathcal S_A$, $G\in\mathcal S_B$,
\begin{equation}\label{select}
                |H|_{E,A}\le e^{C L_N}|H+G|_{E,A+B},
\end{equation}
and likewise with $A,B$ exchanged. By Lemma~\ref{widecut} this holds if \eqref{widecond} holds with $S\le M=O(N)$ bounding the size of $E+A+B$ up to a constant. Indeed pass from monic derivatives to the $U$ vector using \eqref{conversion} and the multiplier $P_E$ divided by its value at the point. On derivative vectors, multiplication or division by this normalized polynomial has norm at most $e^{C N\log Y}$ by regularity and the product rule. The constant value cancels after selecting one part and passing back to derivatives. We have $M^2R+N\log Y=O(L_N)$. Empty sides of a cut cause no difficulty.

Taking the infimum over $G$ in \eqref{select} and using \eqref{distanceeq} shows that a cut satisfying \eqref{select} also satisfies
\begin{equation}\label{undo}
                      |H|_{E,A}\le e^{C L_N}|H|_{E+B,A}.
\end{equation}
This will let us undo some of the removals while retaining others.

\subsection{A smaller gap when few terms are close to the cut}
Use $K\le N\le n$ with the grid parameters in the long case and $S\le N\le2n$ in the short case. In the table $Q_0$ bounds the size of the removed list up to a constant, $A_0$ is the grid step, $g$ is the clearance and $X$ is used to bound the number of nearby terms.
\begin{center}
\small
\begin{tabular}{@{}lcccc@{}}
\toprule
Case & $X$ & $Q_0$ & $A_0$ & $g$\\
\midrule
Long & $n$ & $K$ & $L$ & $G$\\
Short & $N$ & $S$ & $D_N$ & $G_N$\\
\bottomrule
\end{tabular}
\end{center}

\begin{lemma}\label{gap}
Use any row of the table. Let $|E|=O(Q_0)$, $|I|+|J|=O(N)$, with exponent bounds on $I\cup J$ and regularity as above. Suppose $I,J$ lie on opposite sides of a cut $u=c$ on the $a_i$ or $Tb_i$ axis. Assume for fixed constants $c_0,C_0>0$ that
\begin{equation}\label{gapcond}
 \begin{split}
      |u_i-c|&\ge c_0 g\qquad(i\in I\cup J),\\
      \#\{i\in I\cup J:|u_i-c|\le d\}
           &\le C_0 X d/A_0\qquad(d\ge c_0 g).
 \end{split}
\end{equation}
Then \eqref{select} holds for $I,J$ after $E$.
\end{lemma}
\begin{proof}
The proof separates terms far from the cut first. We then repeat the argument on the shorter list of terms close to it. At any step let $M$ bound the current size up to a fixed constant, starting at $M=N$. Let $I_0,J_0$ consist of the terms on their respective sides at distance at most $2F_M$ from the cut, and let $I_1,J_1$ be the remaining terms. Call these the near and far lists. Any two lists on opposite sides, at least one of them far, satisfy \eqref{widecond} with this $M$ by taking the midpoint of their separating gap. This is still true after any of the other lists have been removed.

When comparing the two near lists we keep $E$ unchanged. We first explain which size we can use there. If $2F_M<c_0g$ the near lists are empty. Otherwise we can use the density bound at $2F_M$.
\begin{enumerate}
\item In the long case $F_M=M^2\ell^{1/4}$, $L=n^2\ell^{7/4}$ and $G=n^{7/4}\ell^{7/4}$. If $M\le n^{7/8}$ then $F_M=o(G)$ and the direct estimate applies. Otherwise the combined near size is at most $C n F_M/L=O(M^2/(n\ell^{3/2}))$. Thus one can pass to
\[
                       M'=\max\{n^{7/8}, M^2/(n\ell)\},
\]
since $K=o(n^{7/8})$. The ratios $M/n$ are squared at each reduction and divided by $\ell$ until the lower limit is reached. There are $O(\log\ell)$ reductions and the sizes sum to $O(N)$.
\item In the short case the near lists have combined size at most $C N F_M/D_N$. We have
\[
        F_N/D_N=O(\ell^{-1}),\qquad
        F_M/F_N\le (M/N)^2\quad(M\le N),\qquad
        F_S=o(G_S),\qquad G_S\le G_N.
\]
For the first bound use $D_N\ge c N^2 n^{\gamma}\ell^{5/8}$. For the bound at $S$, use $L_S=S Q n^{1/2}\ell^{5/4}$ to get
$F_S=O(n\ell^{7/4})$ and $G_S=D_S n^{-1/2}\ell^{3/4}\ge c n\ell^{5/2}$. Thus we may pass to
\[
                       M'=\max\{S,M(M/N)/\sqrt{\ell}\}.
\]
At $M=S$ the direct comparison applies. Here also the sizes sum to $O(N)$ and there are $O(\log\ell)$ steps.
\end{enumerate}
In all cases the last comparison follows from Lemma~\ref{widecut}. The far terms must still be absent from $E$ in the comparison of the near lists.

Write the full combination as $H_0+H_1+G_0+G_1$ on $I_0,I_1,J_0,J_1$ respectively. We may assume this combination is nonzero by independence. Normalize its norm after $E$ to one. Consider one step of the iteration. The bounds of size $\exp(C L_N)$ allow a change of the absolute constant at each step.
\begin{enumerate}
\item Remove both near lists by the left side of \eqref{distanceeq}. The norm of $H_1+G_1$ after $E+I_0+J_0$ is at most $\exp(C L_N)$. Apply \eqref{select} to the far lists to obtain the same bound for each separately.
\item Apply \eqref{undo} to $I_1,J_0$ after $E+I_0$, and to $J_1,I_0$ after $E+J_0$. We obtain
\[
          |H_1|_{E+I_0,I_1},\quad |G_1|_{E+J_0,J_1}
                                                        \le e^{C L_N}.
\]
The upper bound in \eqref{distanceeq} now gives $H'\in\mathcal S_{I_0}$, $G'\in\mathcal S_{J_0}$ such that $H_1+H'$ and $G_1+G'$ have norms at most $\exp(C L_N)$ after $E$ on their own sides.
\item Extend these last two derivative vectors by \eqref{extension} and subtract them from the original sum. The result $(H_0-H')+(G_0-G')$ has norm at most $\exp(C L_N)$ after $E$. Restrict to the near lists and apply the estimate for them at the smaller size. Each difference separately satisfies this bound. Extend once more and add back $H_1+H'$ or $G_1+G'$ to get \eqref{select}.
\end{enumerate}

In the iterated case the comparison at the smaller size occurs only once, in the last step. In detail, use $M$ in the derivative extension, removal and conversion bounds at the present level, with the full exponent bound $Y$. The direct comparisons and elementary operations contribute at most $C L_M$ to the logarithmic bound. If the near comparison contributes $b$, the bound at the present level is at most $b+C L_M$, including extension, addition and the preceding steps. Thus summing the sizes gives $O(L_N)$ as claimed.
\end{proof}
\subsection{From derivatives to values on a disk}
Under Lemma~\ref{widecut} with $M=N$ or under Lemma~\ref{gap}, for $|a_i|+T|b_i|\le Y^{10}$ on $I\cup J$, write $H_I=H_{E,I}$ and $H_J=H_{E,J}$. At a common center with $T e^{-H_*-1/2}\le |x|\le 2T$ and $|x|\le .7$,
\begin{equation}\label{split}
      m_{H_I+H_J}\ge e^{-CL_N}\max(m_{H_I},m_{H_J}).
\end{equation}
Choose a point within $\rho/2$ regular for all the systems used, at relative distance $Y^{-105}$. At this point apply the preceding arguments to $F_I$ and $F_J$. Use \eqref{select} with the monic derivatives. Restore the common multiplier $P_E$ by normalizing it at this point as above. Use \eqref{local} for that part and for the sum. This gives \eqref{split}. The reverse upper bound with factor two follows from the triangle inequality.

\subsection{What happens if further terms are removed?}\label{extra}
We give a version that allows many extra terms to be removed \emph{after} a grid has been fixed. Use the short parameters and assume $|E|=O(S)$ and $|I|+|A|=O(N)$. Let $I$ consist of the terms of one or more retained cells of a square grid on $a_i,Tb_i$ of step $D_N$. Write $I_j$ for the individual nonempty cells of $I$ in this subsection. The terms of $I$ satisfy $|a_i|+T|b_i|\le Y^{10}$. The extra removals $A$ are outside the retained cells. For each side of a retained cell assume the two conditions of \eqref{gapcond} on $I\cup A$, with respect to the line of that side, using $X=N$, $A_0=D_N$ and $g=G_N$. One may first exclude from these tests terms of $A$ that can be separated from all the others by at most four successive cuts with clearance $D_N$ on both sides, using either axis.
Use a fixed common shift and define
\[
 d_i(T)=\max(1,|a_i|+T|b_i|),\qquad
 M_B(T)=|\operatorname{lc}P_B|\prod_{\zeta:P_B(\zeta)=0}(T+|\zeta|).
\]
Here $\operatorname{lc}$ means leading coefficient and roots are repeated according to multiplicity. The empty product is one. Put
\[
                    \nu(T)=\frac{M_{E,A}(T)}{M_E(T)}
                                         \prod_{i\in A}d_i(T).
\]
At the centers of \eqref{split} we have
\begin{equation}\label{further}
 \left|\log m_{H_{E\cup A,I}}-\max_j\log m_{H_{E,I_j}}-\log \nu(T)\right|
                         \le C L_N .
\end{equation}
The number $\nu(T)$ is fixed at scale $T$ throughout. In choosing the common regular point, also avoid the roots of all affine differences in \eqref{pair}. Only polynomially many roots are required, including the systems for each of the cells and their successive cuts.
To verify \eqref{further}, first work with the monic operators. Normalize the new first-order factors by dividing each by its $d_i(T)$. The entries of the induced map on derivative vectors of length $|I|$ are $Y^{O(N)}$. Indeed extend the input vector up to a fixed multiple of $N$ by \eqref{conversion} using only the list $I$ after $E$. Then apply the new factors. Their affine coefficients divided by $d_i(T)$ are bounded on the small disk even if some removed exponents are arbitrarily large. Their polynomial logarithmic terms satisfy the same regular-point bounds as before. It remains to bound the inverse. Add all terms of $A$ with $d_i\le Y^{500}$ first, followed by all larger ones.

\stephead{The terms with bounded exponents.} Write $A'$ for these terms. Work with the monic derivative vectors before restoring the multipliers. For any combination $G$ on $A'$, a chosen cell can be recovered from $F_I+G$ after $E$ with a loss of $\exp(C L_N)$. First split off the excluded points by the stipulated preliminary cuts. For these use Lemma~\ref{widecut}, since $F_N=o(D_N)$. Keep the remaining list in the same coordinates. Then separate the chosen cell by at most four cuts at its grid lines, using Lemma~\ref{gap}. At every cut the common list remains $E$. The bounds hold for all sublists, and no preliminary cut is needed if there are no excluded points.

Taking the infimum over $G$ and applying \eqref{distanceeq} gives
\[
             \max_j |F_{I_j}|_{E,I_j}
                 \le e^{C L_N}|F_I|_{E+A',I}.
\]
Normalizing the new factors contributes at most $Y^{500|A'|}$. For the reverse bound use the upper entry estimate, extension \eqref{extension}, and summation over the cells. From this point write $E$ temporarily for the augmented common list $E+A'$.

\stephead{Arbitrarily large exponents.} Write $A''$ for the final subset, with $d_i>Y^{500}$. Here the determinant of the normalized map in $D$ derivatives is, in absolute value,
\[
 \abs{\frac{P_{E,A'',I}P_E}{P_{E,A''}P_{E,I}}}
                       \prod_{i\in A''}d_i(T)^{-|I|}.
\]
This follows by taking the ratio of the Wronskians in \eqref{monic}. Changing to $\partial_z$ derivatives gives the same determinant since the dimensions are equal. Telescope the polynomial quotient in both lists. For $i\in A''$, $j\in I$ let $B$ comprise $E$ and the predecessors of $i,j$ in their respective lists. The factor for this pair, up to sign, is
\begin{equation}\label{pair}
 \frac{P_{B,i,j}P_B}{P_{B,i}P_{B,j}}=
 (a_j-a_i)(1-x)-(b_j-b_i)x+
                       D\log(P_{B,j}/P_{B,i}).
\end{equation}
Indeed apply \eqref{monic} to the two images under $\dt_B$ and divide by their product. All internal polynomial factors cancel upon multiplication.

At the regular point the affine difference has modulus at least $c e^{-H_*}Y^{-105} d_i$. Its maximum coefficient size in the coordinate $x/T$ is comparable to $d_i$, since the other member belongs to $I$ and $T\le .7$. For a linear polynomial with coefficient norm one, evaluation at $y=x/T$ gives modulus $\ge cY^{-105}\min(1,|y|)$ by the clearance of the affine root, using the larger term directly if one term exceeds twice the other. Here $|y|\ge e^{-H_*-1}$. The logarithmic error is $O(N^2Y^{105})$, which is negligible. Hence the normalized determinant is at least $Y^{-O(N^2)}$ in absolute value. The upper entry bounds and cofactors give the inverse bound $\exp(C N^2\log Y)$, as required.

Return to the original notation for $E$. Restore the multipliers using
$|\log |P_B(x)|-\log M_B(T)|\le CN^2\log Y$
at the regular point for $B=E$ and $B=(E,A)$. This follows factor by factor from regularity and $H_*=o(\log Y)$. The derivative comparison \eqref{local} finishes the proof. The factor $\nu(T)$ is common to all the retained sublists compared in the same shifted coordinates.

\section{When the second exponents are close}\label{long}
We return to the ordinary intervals of Section~\ref{global}. A large gap in the first exponents lets us split a list in two. Away from a short region where the two sums are comparable, we can count zeros using the larger sum alone. Repeating this argument leaves lists in which the first exponents are close as well.

Use $Y=Y_l$ through Section~\ref{tail}. We first prove Proposition~\ref{longprop} assuming the following special case, in which the first exponents also occupy a bounded range. Its proof occupies Sections~\ref{bounded}--\ref{tail}.

\begin{lemma}\label{narrow}
Let $0<T_0\le .6$, $s=|I|\ge K$, $q=|E|=O(K)$ and $s+q\le n$. Suppose
\[
       \diam\{a_i:i\in I\}\le L,\qquad
              T_0\diam\{b_i:i\in I\}\le n^{-25}.
\]
If $Y^{-1}\le w\le n^{-10}$, the number of zeros of $H_{E,I}$ on
\[
       \re z\le0,\qquad |\im z|\le10w,\qquad z=\log(x/T_0)
\]
is $O(s n^{2-2\gamma}\ell^{11/4})$. The bound is independent of the number of fractional parts among the first exponents.
\end{lemma}

\begin{proof}[Proof of Proposition~\ref{longprop} assuming Lemma~\ref{narrow}]
Take $T_0=e^{.1} T_r$. Then $T_0<.6$ and the real interval ends at $\re z=-.1$, leaving room for enlargements. Subtract a common second exponent in the retained range. We have $|xb_i|\le1$ on all required neighborhoods. For the first exponents we use two successive partitions. The first uses the very large gaps to obtain a smaller bound on each disk. The second needs a stronger estimate, but will only require logarithmically many disks at each split.

\stephead{Two partitions of the first exponents.} First cut the sorted list at gaps greater than $n^4$. Each resulting sublist has width at most $n^5$. We will compare the sublists with the wide-gap parameters of Section~\ref{growth} on the original real interval and with width parameter $w$. Then, within each such sublist of more than $K$ terms, cut at the grid of Proposition~\ref{longprop}. Compare its occupied grid intervals with the long grid parameters and with width parameter
\[
                              \widehat w=\max(5w,n^{-20}).
\]
This will cover the rectangle of size $50w$ required at the end of the first comparison. In particular $\widehat w n^5=o(1)$, since the original $w$ is at most $n^{-10}/(1+nU)$. Within one partition write $w'$ for its width parameter, and $g$ for $n^4/2$ or $G$, respectively.

Make an ordered list of the parts, each with weight its number of terms. Split at a weighted median. More precisely, separate the parts strictly below the median from the rest, then the median from those above it, omitting empty splits. Repeat on both sides. Stop when the number of terms is at most $K$ or only one part remains. In at most two splits the number of terms halves or a part stands alone. Thus the depth is $O(\ell)$.

At an internal node let $N>K$ be its number of terms and put $B_N=C_1 L_N$ with the current parameters, for a sufficiently large absolute $C_1$. Subtract the common first exponent given by the midpoint of the separating gap in the first partition, or a grid line between the two sides in the second. Let $l(t),r(t)$ denote the logarithms of the small-disk norms of the two sums after $S_E$ in these coordinates. They are continuous. By \eqref{oneway}, for $v\ge u$,
\begin{equation}\label{lr}
  l(v)\le l(u)-g(v-u)/4+C L_N,\qquad
  r(u)\le r(v)-g(v-u)/4+C L_N.
\end{equation}
In the first partition $F_N=n^4/4$ in Lemma~\ref{widecut}. In the second, the density bound \eqref{ldensity} gives the hypothesis of \eqref{oneway} and that of Lemma~\ref{gap}. In each case use the current real center as $T$ in \eqref{split} to get
\[
       \log m_{\mathrm{sum}}(t)=\max(l(t),r(t))+O(L_N).
\]
The comparison uses $T_0\diam\{b_i\}\le n^{-25}$ after shifting. Changing the common first exponent between two splits changes differences of logarithms of the norms by $O(1)$, since $\rho nU\ll1$.

\stephead{Assigning real points.} At a split stop at each point where $|l-r|\le2B_N$. At all other points continue with the larger side. For a zero in the rectangle of size $10w'$ about the original interval, use the point of the original real interval nearest to the zero. Thus each zero is assigned to a single node, with multiplicity preserved. The set assigned to a node may be disconnected. A node here is simply one of the lists produced in the successive splits. Its children are the two lists obtained at the next split.

We first count zeros of the sum at the selected node near the points assigned to it. We then compare with the original sum. For an internal node use the entire closed set where $|l-r|\le2B_N$ on the original interval, including points that in fact stopped earlier. Call this the comparison set. We can ignore a node with empty comparison set.

\stephead{Counting near the comparison set.} Let $a,b$ be its first and last points.
At the two endpoints $|l-r|\le 2B_N$. Applying \eqref{lr} between them and then to intermediate points gives
\begin{equation}\label{hull}
 b-a\le C B_N/g,\qquad
 |l(t)-M|+|r(t)-M|\le C B_N\quad(a\le t\le b)
\end{equation}
for $M=l(a)$. Indeed $r(a)\le r(b)+O(L_N)$ and $l(b)\le l(a)+O(L_N)$, so all four endpoint values differ by at most the stated error.

We count on the rectangle of size $50w'$ about $[a,b]$. Use disks with real centers there and radii a sufficiently small constant times the distance to the nearer end, with minimum radius $1000w'$. Take a bounded number at each doubled distance from an end. There are $O(\ell+\log(1/w'))$ disks since \eqref{hull} bounds the length by a polynomial in $n$. A single-point interval uses one disk.

For disks above the minimum scale, bound the left sum at any point of an eightfold enlargement by starting at a real point in $[a,b]$ five disk diameters to the left of its center. For the right sum start by the same distance to its right. These points are available by choosing the constant small. The vertical change is bounded by ten times the horizontal distance. Equation~\eqref{oneway} gives a log upper bound $M+O(B_N)$ for the sum. At the minimum scale use \eqref{moving} directly since $wnU\ll1$ in the first partition and $\widehat w n^5\ll1$ in the second. At each center a lower sample within $\rho$ follows from \eqref{split} and \eqref{hull}. Section~\ref{disk} gives the count for this node as
\begin{equation}\label{pernode}
         O\big(B_N(\ell+\log(1/w'))\big)
                  =O(N n^{2-2\gamma}\ell^{7/4}).
\end{equation}
Indeed in the first partition $\log(1/w)\le\log Y$ and
$L_N\log Y=O(N^2 n^{2\gamma}\ell^{5/4})=O(N n^{2-2\gamma}\ell^{5/4})$ since $4\gamma=1$. In the second one $\log(1/\widehat w)=O(\ell)$ and $L_N=N n^{3/2}\ell^{3/4}$.

\stephead{Returning to the original sum.} Fix any node that received zeros. Let $h$ be its sum. For every assigned zero $\zeta$ let $t$ be its associated real point. Work in coordinates shifted by any one first exponent of the list at the start of this partition and by the fixed second exponent already subtracted. On the disk of radius $1000w'$ about $t$, \eqref{moving} gives an upper bound $m_h(t)\exp(C L_{N'})$ for $h$, with $N'=\max(K,\text{size of node})$. There is an analogous bound for every omitted sum, using the size of its parent. At any split where the procedure continued with the larger side, the small-disk norm of the parent is within a factor two of the larger one, by the triangle inequality in both directions. Hence at $t$ each omitted sum has small-disk norm at most
\[
                  \exp(-2B_P+O(\ell))m_h(t)
\]
where $P$ is the size of the parent at that split. This also uses the $O(1)$ change of log ratios between normalizations at each of $O(\ell)$ levels. Thus on the disk all omitted sums together have modulus at most $m_h(t)\exp(-C_1 L_{N'})$ for $C_1$ sufficiently large, since $L_P\ge L_{N'}$.

Choose a circle about each assigned zero $\zeta$ of radius between $2w'$ and $4w'$ such that
\[
                      |h|\ge m_h(t)\exp(-C L_{N'})
\]
on the whole circle. Here $C$ is independent of $C_1$. Indeed use the factorization of Section~\ref{disk} at $t$ with radius parameter $100w'$. The nonvanishing part after normalization has log modulus bounded below by $-O(L_{N'})$. A Blaschke factor for a zero $\xi$ is bounded below on the circle of radius $u$ by $|u-|\zeta-\xi||/(C w')$. The average of $\log^+(Cw'/|u-|\zeta-\xi||)$ over $2w'\le u\le4w'$ is bounded by an absolute constant. Sum over the $O(L_{N'})$ factors and choose a radius with at most this total loss. Take $C_1>C$ and increase it for the previous bounds as needed.

The sum at the start of this partition after $S_E$ therefore differs from $h$ by less than $|h|$ on every such circle. Take the \emph{union} of all the disks for this node. Its boundary lies on these circles. The radii may be chosen generically so that the boundary is piecewise smooth. Rouch\'e's theorem, allowing holes, counts the assigned zeros at most once against the zeros of $h$ in this union. All the disks lie in the neighborhoods of size $50w'$ just estimated. For a leaf use the whole rectangle of size $50w'$ about the original interval. All choices here involve only a finite set of zeros, since we work on a compact rectangle.

\stephead{Summation.} At each depth the internal lists are disjoint. In either partition summing \eqref{pernode} over $O(\ell)$ depths gives $O(s n^{2-2\gamma}\ell^{11/4})$. For each leaf of size $k\le K$ use \eqref{straight}, giving $O(k(1+q^2+K^2))$. The larger leaves of the first partition are the starting lists for the second, with $10\widehat w\ge50w$. A larger leaf of the second occupies one grid interval, so Lemma~\ref{narrow} with width parameter $5\widehat w$ gives $O(k n^{2-2\gamma}\ell^{11/4})$. The enlarged rectangles fit since $5\widehat w\le n^{-10}$ for large $n$ and the right endpoint has a fixed log margin. The terminal lists are disjoint. This proves \eqref{longbound}.
\end{proof}

\section{Counting zeros before the Taylor approximation}\label{bounded}
We begin the proof of Lemma~\ref{narrow}. Write $h=H_{E,I}$. Subtract the smallest retained second exponent. Translate the first exponents so that
\[
        a_i=j_i+\theta_i,\qquad
        0\le j_i\le L+2,\quad j_i\in\Z,\qquad 0\le\theta_i\le1-1/n .
\]
Indeed the fractional parts lie on a circle with an empty arc of length at least $1/n$. Rotate so the complementary arc begins at zero, then shift by an integer. All translations are made simultaneously on $E$ and $I$.

Use the constants
\[
             D_0=n^{1+2\gamma},\qquad W=\lceil n^{2-2\gamma}\ell^{11/4}\rceil,\qquad
             K_0=\lceil n^{27/10}\rceil .
\]
Here $D_0$ is a length in $\log x$, $W$ is a number of consecutive Taylor degrees, and $K_0$ is the last Taylor degree we will need. First we count over a logarithmic interval of length $6D_0$. At log distance $y\ge D_0$ to the left of a chosen radius, the factors $e^{-ky}$ at integer degrees $W$ apart have ratio at least $\exp(WD_0)$ in decreasing order of size. We take $D_0$ large enough that $WD_0\ge n^3\ell^{11/4}$ exceeds the error in the logarithm when the Taylor coefficients are separated.

\subsection{Growth over many turns around zero}\label{turn}
Use $z=\log(x/T_0)$, and temporarily allow all coefficient vectors. For real $v\le .1$ put $T_v=T_0 e^v$ and define
\[
       \omega(v)=\sum_{\zeta}\log\frac{T_v+|\zeta|}{|T_v-|\zeta||},
\]
using the roots in the three polynomials of each row of \eqref{system}, with all repetitions. There are $O(s^3)$ occurrences since $q=O(s)$. For a root at zero the summand is zero. Each nonzero root gives a translate of the integrable function $\log((1+e^t)/|1-e^t|)$, which has a logarithmic singularity and exponentially decreasing tails. In particular
\begin{equation}\label{totalomega}
                          \int_{-\infty}^{.1}\omega(v)\,dv=O(s^3).
\end{equation}

Let $m(v)=\log m_h(v)$. To start \eqref{system} at a real point $v$ use Cauchy's formula on the disk of radius $\rho$ and \eqref{conversion} with $s$ in place of $N$. For almost every $v$ this bounds the initial vector by
$\exp(m(v)+O(s\log Y+s\,e(v)))$, where
\[
     e(v)=\sum_{\zeta\ne0}
        \log^+\frac{n^{-12}}{|v-\log(|\zeta|/T_0)|},
                   \qquad \log^+ u=\max(0,\log u).
\]
Indeed the log inverse clearance is at most $C\ell+e(v)$ by comparison of the radii. We have $\int e(v)\,dv=O(s^3 n^{-12})$ by direct integration.

To propagate vertically the homogeneous solution factor of row $j$ from one height to the next is the ratio of the values of
\[
                      f_i P_E P_{E,I_j}/P_{E,I_{j-1}}
\]
at those two heights. The modulus of $x^{a_i}$ stays fixed. The factor $(1-x)^{b_i}$ changes by a bounded ratio since $T_v|b_i|\le 2n^{-25}$ and the branch of $\log(1-x)$ is analytic throughout $|x|<1$. For each polynomial factor the modulus ratio in either direction is at most $(T_v+|\zeta|)/|T_v-|\zeta||$.

Successive substitution in the triangular equations gives ordered integrals as in Section~\ref{blocks}. Each row is visited at most once, regardless of the number of turns. Thus all polynomial factors in one product contribute at most $\omega(v)$ in the logarithm. The $j$ links and the integration volume together contribute at most $(Cn)^j/j!$, and $j\le s$. Combining these bounds gives
\begin{equation}\label{vertcost}
       \log |h(v+iy)|\le m(v)+E(v),\qquad
       E(v)= C\big(s\log Y+\omega(v)+s\,e(v)\big),\quad |y|\le20n .
\end{equation}
In particular the integral of $E$ over any interval of length $O(D_0)$ is $O(s^3+sD_0\log Y)$.

\subsection{Integrating Jensen's formula on large disks}\label{integralcount}
We claim that over $-6D_0\le\re z\le0$ and $|\im z|\le10w$ the number of zeros is
\begin{equation}\label{initial}
        O\left(r L\ell+\frac{s^3+sD_0\log Y}{r}\right)
                     =O(s n^{2-2\gamma}\ell^{11/4}),
                \qquad r=s n^{-1+2\gamma}.
\end{equation}
Thus $n^{\gamma}\le r\le n^{2\gamma}$. The denominator $r$ appears because the vertical estimate counts each row once even on a disk of this radius.

For $t,t'\le.1$ with $|t-t'|\le 10r$, use \eqref{halfgrowth} in both directions with $M=s$ and $d=-(L+2)$. We obtain
\begin{equation}\label{boundR}
                     |m(t')-m(t)|\le C rL.
\end{equation}
Indeed take a regular starting point and target circle at clearance $Y^{-105}$ as in \eqref{moving}. The estimate for the log growth is
\[
           C\big(rL+s^{5/2}+s^2(r+\log Y)\big)=O(rL).
\]
Here $s^2\le L$ and $s^{5/2}+s^2\log Y=O(s n^{3/2})\le C rL$. The derivative conversions fit the same bound. This proof also gives the upper bound $m(t)+O(rL)$ for the log modulus at complex points within distance $10r$ of $t$ that have real part at most $.1$, since \eqref{halfgrowth} includes imaginary displacements.
Multiply the function by a constant so that $m(0)=0$. Subdivision into steps of length $r$ shows that $|m(t)|=O(LD_0)$ throughout the real range used below.

On $[-10r,0]$ use disks centered at real points $t$ with radius a small fixed constant times $1+|t|$, choosing a bounded number at each doubled scale. They cover the strip of height $20w$ in this range. Choose the constant small enough that on each eightfold enlargement the real part stays at most $.1$ and the distance to the center is at most $10r$. The complex version of \eqref{boundR} gives a log upper bound $m(t)+O(rL)$. The lower sample is supplied by $m(t)$. Section~\ref{disk} gives $O(rL\ell)$ zeros in this part.

For $t\in J=[-6D_0-r,-9r]$ use Jensen's formula centered at a point within $\rho$ attaining $m(t)$. Average the circle means with a smooth probability density of radii supported in $(r,2r)$, obtained by scaling one fixed density. Every zero within $r/4$ of $t$ contributes at least a fixed positive constant in Jensen's formula. All these disks lie within $\re z<0$, $|\im z|<20n$. Thus the number of such zeros is at most a constant times
\begin{equation}\label{jensensmear}
 \int \kappa_r(v-t)m(v)\,dv-m(t)
   +\frac Cr\int_{|v-t|\le3r} E(v)\,dv
   + O\big((\rho/r)L(1+D_0)\big).
\end{equation}
Here $\kappa_r$ is the horizontal marginal of the rotationally symmetric probability density centered at zero. It is even, smooth, supported in $[-2r,2r]$ and bounded by $C/r$. The shift of the center by at most $\rho$ changes the marginal by $O(\rho/r)$ in $L^1$ by scaling, which gives the last error for the term involving $m$. For the term involving $E$ we used just the support and the pointwise bound for the shifted marginal.

Integrate \eqref{jensensmear} in $t$ over $J$. For any displacement $u$ in the support of $\kappa_r$ pair the translations by $u$ and $-u$. The integral of $m(t+u)+m(t-u)-2m(t)$ reduces to differences of integrals over adjacent intervals of length $|u|$ at the two ends of $J$. Its absolute value is $O(r^2 L)$ by the bound on differences of $m$. The term involving $E$ contributes $O(s^3+sD_0\log Y)$ by Fubini, and the last error is $o(1)$. Each zero of interest is included for a set of centers of length at least $c r$, since $10w\ll r$. Division by this length proves the first bound in \eqref{initial}. Finally
\[
       rL=s n^{2-2\gamma}\ell^{7/4},\qquad s^3/r=s^2 n^{1-2\gamma}\le s n^{2-2\gamma},
       \qquad D_0\log Y/r=O(n^{1+2\gamma}\ell^{5/8}).
\]
This proves the claim.

\subsection{Separating Taylor coefficients when exponents nearly coincide}\label{circle}
For any radius $0<T\le T_0$, recenter the coordinate at $T$ and put $v=x/T=e^z$. In the following estimates the coefficients $c_i$ may vary freely. Write
\begin{equation}\label{moments}
 \begin{aligned}
 h(z)&=\sum_{k\ge0}e^{kz}\sum_{i\in I} c_{ik}e^{\theta_i z},\\
 c_{ik}&=[v^k]\ c_i T^{a_i}v^{j_i}(1-Tv)^{b_i}P_{E,i}(Tv),\\
 V_k c&=\left(\sum_{i\in I} c_{ik}\theta_i^l\right)_{0\le l<n}.
 \end{aligned}
\end{equation}
Here $c=(c_i)_{i\in I}$. Denote by $\mathcal V_T$ the matrix obtained by stacking the $n$ rows of $V_k$ for $k=0,1,\ldots$. Column $i$ is zero before degree $j_i$. The columns are square summable since the Taylor series converge on a disk of radius greater than one. They are independent. Indeed if all the moments vanish, the Vandermonde matrix on the distinct fractional parts gives a zero sum for each fractional part at each degree. Then $h=0$, which forces $c=0$ by \eqref{monic}.

We need an upper bound for the moments without dividing by a difference between two fractional parts. We recall two elementary interpolation estimates \cite{deBoor}. For $p\le n$ distinct points in $[0,1]$ the Newton coefficient of order $j$ interpolating a function $g$ is bounded by $\max|g^{(j)}|/j!$ for real $g$, by repeated Rolle. The real and imaginary parts give the corresponding bound with factor two for complex $g$. For complex points $\xi_0,\ldots,\xi_j$, the same coefficient is
\[
                  \frac1{2\pi i}\int_\Gamma
                       \frac{g(\xi)\,d\xi}{\prod_{a=0}^j(\xi-\xi_a)}
\]
on a contour enclosing the points in a domain of analyticity. This follows from residues or the Lagrange formula. In both cases, if the points have modulus at most one, passing from Newton to ordinary coefficients contributes at most $n2^n$, by expanding the products of linear factors.

We claim
\[
          \|\mathcal V_T c\|_2
           \le \exp(Cn\log n)\max_{0\le y\le2\pi(n+1)}|h(iy)|.
\]
For $0\le y\le2\pi$, evaluate at $iy+2\pi i l$, $0\le l<n$. The resulting sums have weights $e^{i\theta_i y}\sum_k c_{ik}e^{iky}$ and nodes $\xi_i=e^{2\pi i\theta_i}$ raised to the $l$th power. For $0\le j<n$ interpolate the function
\[
           \theta^j e^{-iy\theta},\qquad \theta=\log \xi/(2\pi i)
\]
at the distinct nodes. Use a logarithm cut through the middle of the missing arc. A contour with radii $1/2,2$ and two radial sides inside this arc stays at distance $\ge c_0/n$ from all nodes. The contour estimate bounds the polynomial coefficients by $(Cn)^{Cn}$. Combining the samples with these coefficients gives exactly $\sum_{k,i}e^{iky} c_{ik}\theta_i^j$. Parseval over $0\le y\le2\pi$ proves the claim.

\subsection{From circular values to local measurements}
For every $0<T\le T_0$ and every coefficient vector, recentering at $x=Te^z$, we have
\begin{equation}\label{allcircles}
                \|\mathcal V_T c\|_2\le \exp(C n^3\ell)\,m_h(0).
\end{equation}
Indeed choose $T'=T e^u$ with $.01\le u\le .02$ avoiding every log root radius in \eqref{vertcost} by at least $n^{-12}$. The total excluded length is $O(n^{-9})$. Then $e=0$ there and $\omega=O(n^3\ell)$ by bounding each occurrence. The proof of the interpolation estimate of Section~\ref{circle} also applies at $T'$ since $T'<.7$. Equations~\eqref{vertcost} and \eqref{moving} give
\[
           \|\mathcal V_{T'} c\|_2
                 \le \exp(C n^3\ell)\,m_h(0)
\]
where the norm on the right is still centered at $T$. To return to $T$ at each degree $k$ multiply by $e^{-uk}$ and interpolate the functions $\theta^l e^{-u\theta}$, $0\le l<n$, on the fractional parts. The ordinary coefficients are bounded by $\exp(Cn\log n)$ by Section~\ref{circle}. This proves \eqref{allcircles} by summing squares.

We will also need a radius where a derivative vector can replace the local norm. Choose $T_1=T_0 e^{-u}$ with $.01\le u\le .02$ by the same exclusion. In the proof of \eqref{vertcost} start directly with \eqref{conversion}, with inverse clearance $O(n^{12})$ and exponent sizes polynomial in $n$. Counting the turns and interpolating gives
\begin{equation}\label{angular}
          \|\mathcal V_{T_1} c\|_2
                \le \exp(C n^3\ell)\,\|\mathcal J_s h(0)\|,
                     \qquad x=T_1 e^z.
\end{equation}
The choice of $T_1$ depends only on the lists and exponents.

\section{How many Taylor coefficients are needed?}\label{volume}
A direct truncation of \eqref{moments} could leave $n$ distinct powers at each of $K_0$ degrees. To understand why many of these powers are unnecessary, we compare two radii. It bounds how far, in aggregate, independent columns can move past the first degree at which they are allowed to appear.

Take $T_1$ from \eqref{angular}. Choose $a\in[D_0,2D_0]$ so that $T_2=T_1e^{-a}$ has relative distance at least $n^{-12}$ from all root radii of $P_E,P_{E,I}$. Put
\[
                 \delta=n^{-10},\qquad T=T_1e^{-a+\delta}.
\]
The slight separation between $T_2$ and $T$ will make evaluation of derivatives a bounded operation on the square-summable rows. From now on $z=\log(x/T)$, $V=\mathcal V_T$, and $J=\sum_i j_i$.

\subsection{How far can the first independent coefficients move?}
Let $\Pi$ be the orthogonal projection onto the column space of $V$ in the space of square-summable sequences. Let $p_k$ be the sum of the $n$ diagonal entries of $\Pi$ corresponding to degree $k$. Equivalently, choose an orthonormal basis of the column space and add the squared norms of its vectors restricted to those $n$ rows. Thus $\sum_k p_k=s$. Define
\[
         d(t)=\sum_{k\ge t}p_k-\#\{i:j_i\ge t\},
                                     \qquad t=0,1,2,\ldots .
\]
Here $d(t)$ measures how much of the column space remains at high degrees beyond the part forced by the starting degrees $j_i$. It is nonnegative. The columns with $j_i\ge t$ span that many independent vectors supported entirely in degrees at least $t$, so we can start the orthonormal basis with a basis for this subspace. The key bound is
\begin{equation}\label{excess}
       \sum_{t\ge1} d(t)=\sum_{k\ge0}kp_k-J
                                 \le C(s n^{2-2\gamma}\ell+sq^2).
\end{equation}

\begin{proof}
For a matrix $A$ of $s$ independent columns define $\Vol(A)=\det(A^*A)^{1/2}$. A linear map of norm at most $B$ multiplies this volume by at most $B^s$, by restriction to the column span and Hadamard's inequality. Let $\mathcal J(t)$ be the square matrix whose column $i$ consists of the first $s$ derivatives of $f_iP_{E,i}$ with respect to $\log x$, starting at order zero, at $x=t$.

Write $V_1=\mathcal V_{T_1}$, and form $V'$ by multiplying its rows of degree $k$ by $e^{-(a-\delta)k}$. Applying \eqref{angular} to every coefficient vector and using $s\le n$ gives
\begin{equation}\label{largevolume}
       \log\Vol(V_1)\le \log|\det\mathcal J(T_1)|
                                    +O(s n^3\ell).
\end{equation}
In the other direction,
\begin{equation}\label{smallvolume}
       \log|\det\mathcal J(T_2)|\le\log\Vol(V')+O(n^2\log n).
\end{equation}
To verify this, the derivative of order $l<s$ at $T_2$ multiplies a coefficient at $T_1$ by $(k+\theta_i)^l e^{-a(k+\theta_i)}$. On the already weighted rows of $V'$ it remains to interpolate
\[
                 e^{-\delta k} e^{-a\theta}(k+\theta)^l
\]
at the fractional parts. Its interpolation coefficients are bounded by
$e^{-\delta k}(Cn(1+a))^{Cn}(1+k)^n$ by the real-variable estimate of Section~\ref{circle}. The sum of the squares over $k$ is at most $\exp(O(n\log n))$, since $\delta^{-1}=n^{10}$ and $a\le2n^{1+2\gamma}$. For instance maximize $(1+k)^n e^{-\delta k/2}$ and sum the remaining geometric series. Thus the map on the rows has norm $\exp(O(n\log n))$, proving \eqref{smallvolume}.

Elimination in \eqref{monic} gives the exact determinant
\[
 |\det\mathcal J(t)|=|1-t|^{-\binom s2}
      \left|\prod_{i\in I} f_i(t)\right|\,|P_E(t)|^{s-1}|P_{E,I}(t)|.
\]
In fact multiplication of all $s$ functions by $P_E$ contributes $P_E^s$, and changing derivatives contributes $(1-t)^{-\binom s2}$. At the two selected radii any linear factor has log modulus ratio at most $a+O(\log n)$, since $(T_1+|\zeta|)/(T_2+|\zeta|)\le e^a$ and $T_2$ avoids root radii. The first powers give $a\sum_i a_i\le a(J+s)$ and the scaled second exponents are tiny. Hence
\begin{equation}\label{detbound}
 \log\frac{|\det\mathcal J(T_1)|}{|\det\mathcal J(T_2)|}
        \le a\big(J+s+C(sq^2+n^2)\big)+O(n^3\log n).
\end{equation}
In particular the common polynomial $P_E$ must be counted $s-1$ times.

It remains to obtain the mean degree from these volumes. The column spaces of $V'$ and $V$ agree exactly, since column $i$ is multiplied by $e^{-(a-\delta)\theta_i}$ in passing from $V'$ to $V$. Give each choice of $s$ rows of $V'$ probability equal to its squared determinant divided by $\Vol(V')^2$. The probabilities sum to one by Cauchy--Binet. This is the elementary projection formula for squared minors, as in \cite{Lyons}. For clarity, the probability of selecting a row is the corresponding diagonal entry of $\Pi$. To prove it, scale the row by $\sqrt{1+t}$. The derivative at zero of the sum of squared minors is the sum over choices containing the row. Dividing by the original sum and differentiating the Gram determinant instead gives $v(V'^*V')^{-1}v^*$ for that row $v$, as asserted. Finite truncations converge by square summability, or one can take the derivative of this affine function of $t$ directly.

Thus if $X$ is the sum of degrees of the chosen rows, $\mathbb E X=\sum_k kp_k$. Undoing the row scaling gives
\[
            \frac{\Vol(V_1)^2}{\Vol(V')^2}
                   =\mathbb E e^{2(a-\delta)X}
                   \ge e^{2(a-\delta)\mathbb E X}.
\]
Taking probabilities at the smaller radius is what gives an upper bound for the mean. Combining \eqref{largevolume}--\eqref{detbound}, subtracting $J$ and using $\delta J=o(1)$ proves \eqref{excess}, since
$s n^3\ell/D_0=s n^{2-2\gamma}\ell$ and $n^2=O(s n^{2-2\gamma})$.
\end{proof}

\subsection{Groups of consecutive degrees}
For $b\ge0$ let $B_b=[bW,(b+1)W)$ denote a block of integer degrees and put $t_b=\max(0,(b-1)W)$, $e_b=(b+1)W$. Denote the rows in this block by $V_{B_b}$ and the rows strictly before $t_b$ by $V_{<t_b}$. The missing block just before $B_b$ ensures that the degrees in the two matrices differ by at least $W$.

Let $r_b$ be the number of positive eigenvalues, with multiplicity, of the real symmetric matrix of the quadratic form
\[
                    \|V_{B_b} c\|_2^2-\|V_{<t_b} c\|_2^2.
\]
On a subspace of codimension $r_b$, the first norm is at most the second, by taking the nonpositive eigenvectors. We claim
\begin{equation}\label{rankbound}
                        \sum_{b\ge0} W r_b
                               \le C(sW+s n^{2-2\gamma}\ell+s q^2)=O(s n^{2-2\gamma}\ell^{11/4}).
\end{equation}

On the positive eigenspace take the vectors $Vc$ and project them orthogonally off the span of the columns with $j_i\ge e_b$. The projection leaves the two sets of rows in the displayed form unchanged because the subtracted vectors vanish there. The resulting vectors still span an $r_b$-dimensional space. For each unit vector in that space, the squared norm in $B_b$ exceeds the entire squared norm before $t_b$. Thus at least half the squared norm lies at degrees $\ge t_b$. Adjoining an orthonormal basis for the columns projected off proves
\[
          r_b/2\le d(t_b)+\#\{i:t_b\le j_i<e_b\}.
\]
For $t_b>0$ and $t_b-W<t\le t_b$ we also have
\[
             d(t_b)\le d(t)+\#\{i:t_b-W\le j_i<t_b\}.
\]
Sum this over the $W$ possible values of $t$, then sum over $b$. The $t$ intervals are disjoint, $d(0)=0$, and each $j_i$ occurs only a bounded number of times in the extra counts. Equation~\eqref{excess} gives \eqref{rankbound}, since $s\ge K$, $sW\ge s n^{2-2\gamma}\ell$ and $q^2=O(K^2)=O(n^{2-2\gamma}\ell^{11/4})$.

\subsection{An approximate differential equation for each degree}
Return to the given vector $c$ and set
\[
 h(z)=\sum_{k\ge0}e^{kz} f_k^*(z),\quad
 f_k^*(z)=\sum_i c_{ik}e^{\theta_i z},\quad
 M_k=\|V_k c\|_2,\qquad E_b=\|V_{<t_b} c\|_2.
\]
The asterisk distinguishes a Taylor coefficient function from an original summand. We show that for each block there is a real polynomial $P$ of degree at most $r_b$ with Euclidean coefficient norm one such that, for every $k\in B_b$,
\begin{equation}\label{residual}
     \|\mathcal J_n(P(\partial_z)f_k^*)(0)\|_2
                             \le \exp(Cn\log n) E_b .
\end{equation}
Let $\Theta$ be the diagonal matrix with entries $\theta_i$. The map taking $P$ to the projection of $P(\Theta)c$ onto the positive eigenspace above has domain dimension $r_b+1$ and range dimension at most $r_b$. Choose a nonzero real polynomial in its kernel and normalize it. Then
\[
 \|\mathcal J_n(P(\partial_z)f_k^*)(0)\|_2
        =\|V_k P(\Theta)c\|_2
        \le\|V_{<t_b}P(\Theta)c\|_2 .
\]
For each earlier degree interpolate $\theta^l P(\theta)$, $0\le l<n$, on the distinct fractional parts by a polynomial of degree less than $n$. Section~\ref{circle} bounds its coefficients by $\exp(Cn\log n)$, uniformly over the fractional parts. Apply this same matrix bound at every earlier degree and sum the squares. This proves \eqref{residual}. The point of the construction is that the order of this equation is at most $r_b$, and \eqref{rankbound} bounds the sum of the orders over all the degrees.

\section{Counting the remaining zeros near zero}\label{tail}
We finish Lemma~\ref{narrow}. The preceding section supplies an equation of low order for each group of coefficients, up to an error bounded by earlier coefficients. For large $y$, the factor $e^{-ky}$ at a later degree is much smaller than the corresponding factor at an earlier degree. That separation will make the error small compared with the whole sum. In the coordinates of Section~\ref{volume}, put $y=-\re z$ and use $y\ge D_0/2$. Write $m(y)=m_h(-y)$ for the positive local norm, without a logarithm, and normalize $m(0)=1$.

We shall use two exponential polynomials. On a finite logarithmic interval the exponents may be slightly nonreal. On an infinite interval even a very small nonzero imaginary part could produce infinitely many zeros. There we replace all the characteristic roots by real numbers and estimate the additional error.

\subsection{Comparing one Taylor degree with the full sum}
For $k\le K_0$ we have
\begin{equation}\label{normlow}
e^{-ky} M_k\le
 m(y)\exp\{C n^3\ell+C y+C n\log(2+y)\}.
\end{equation}
Indeed \eqref{allcircles} at radius $Te^{-y}$ bounds the moment vector there by $m(y)\exp(Cn^3\ell)$. Its coefficients are those at $T$ multiplied by $e^{-y(k+\theta_i)}$. Interpolate $\theta^l e^{y\theta}$ on the distinct fractional parts using Section~\ref{circle}. This contributes at most $\exp(Cy+Cn\log(2+y)+Cn\log n)$, and gives the earlier moments with the factor $e^{-ky}$ still attached. This proves \eqref{normlow}.

For $|\im z|\le1$, the terms of degree greater than $K_0$ satisfy
\begin{equation}\label{truncation}
\abs{\sum_{k>K_0} e^{kz}f_k^*(z)}
                     \le m(y)\exp(-K_0 y/2).
\end{equation}
In fact \eqref{allcircles} at $T$ and the normalization give $\|\mathcal V_T c\|\le\exp(Cn^3\ell)$. Also $m(y)\ge\exp(-C n^{5/2}\ell(1+y))$ by \eqref{moving} backwards. Evaluation of $f_k^*$ by interpolation of $e^{\theta z}$ contributes at most $\exp(Cn\log(n(2+y)))$ times $M_k$ for $\re z\le0$, $|\im z|\le1$. Since $K_0/(n^{5/2}\ell)\to\infty$ and $K_0y\ge K_0 D_0/2\gg n^3\ell^{11/4}$, summing the geometric tail proves \eqref{truncation}.

\subsection{Two approximations to a single coefficient}
We record the details that keep the approximation real on an unbounded interval. Use $P$ from \eqref{residual}. For $0<\epsilon\le1/2$ retain only its roots at distance at most $\epsilon$ from $[0,1]$, with multiplicity, and let $Q$ be the monic polynomial on these roots. Then
\begin{equation}\label{withQ}
\norm{\big((Q(\partial_z) f_k^*)^{(l)}(0)\big)_{l<n}}_2
                    \le \exp(Cn\log n)\epsilon^{-C_1 n} E_b
\end{equation}
for an absolute $C_1\ge1$. To see this, factor $P$ into a constant times the factors $(X-\lambda)/\max(1,|\lambda|)$. The constant has magnitude at least $2^{-n}$ because the product has coefficient sum at most $2^n$. On the $\epsilon/2$ neighborhood of the interval the quotient $Q/P$, with the retained factors canceled, is bounded by $(C/\epsilon)^n$. Interpolate $X^l Q(X)/P(X)$ on the fractional parts using a contour at distance $\epsilon/3$ from the interval. Each divided difference contributes at most a further $(C/\epsilon)^n$ besides absolute exponential factors. Pair its coefficient vector with the moment vector of $P(\partial_z)f_k^*$ in \eqref{residual}. The result is exactly the $l$th derivative of $Q(\partial_z)f_k^*$ at zero. This proves \eqref{withQ}, including coincident fractional parts.

Here is how to turn this estimate into a function with a controlled number of zeros. Given a monic real polynomial $Q$ of degree $d\le r_b$ with all roots of modulus at most two, let $g_k$ solve $Q(\partial_z)g_k=0$ with the first $d$ derivatives at zero equal to those of $f_k^*$. For each root $\lambda$ of multiplicity $j$, the functions $e^{\lambda z},ze^{\lambda z},\ldots,z^{j-1} e^{\lambda z}$ solve this equation. They form a basis as the roots vary, by independence of distinct exponential polynomials and the order of the equation. One may verify independence by applying the factors for all but one root. Thus $g_k$ uses at most $d$ terms when polynomial multiplicities are counted. Take $g_k=0$ if $d=0$. If the left side of \eqref{withQ} is bounded by $A_k$, then
\begin{equation}\label{forced}
|f_k^*(z)-g_k(z)|\le A_k\exp\{C n\log(n(2+y))+C y\},
                         \quad |\im z|\le1,\quad \re z=-y\le0.
\end{equation}
Indeed the expression $Q(\partial_z) f_k^*$ at points on the segment from zero is controlled by its moments by interpolation as in \eqref{truncation}. Invert the first-order factors of $Q$ along the segment using zero initial values. The product of exponential bounds is at most $e^{2|z|}$ since the successive subsegment lengths sum to at most $|z|$. The volume of the ordered region is $|z|^d/d!$. This gives \eqref{forced}.

\stephead{Finite part.} For $D_0/2\le y\le 2n^5$ take $\epsilon=n^{-20}$ in \eqref{withQ}. The resulting $g_k$ has exponents with imaginary parts of absolute value at most $n^{-20}$. For each $k\in B_b$ the earlier terms satisfy
\begin{equation}\label{earlier}
e^{-ky}E_b\le m(y)\exp\{-Wy+C n^3\ell+C y+C n\log(2+y)\}
\end{equation}
by \eqref{normlow}, since every degree used in $E_b$ lies at least $W$ below $k$ and there are only polynomially many such degrees. This holds also for $E_b=0$. Thus $e^{kz}(f_k^*-g_k)$ has modulus at most $m(y)e^{-Wy/2}$ for large $n$, by \eqref{withQ}--\eqref{earlier}. Here $WD_0\ge n^3\ell^{11/4}$ and $n^3\ell=o(WD_0)$.

\stephead{Infinite part.} For $y\ge n^5/2$ build a new, fixed $g_k$ for each $k$, using only real roots. If $E_b=0$ then $P(\partial_z) f_k^*=0$ by \eqref{residual} and independence on the distinct fractional parts. Take $g_k=f_k^*$, which uses at most $r_b$ distinct real exponents. If $M_k=0$ take zero. Otherwise let $A=\log(M_k/E_b)$, assuming both quantities positive. If $A\le n^4$ take zero and apply \eqref{forced} with the constant polynomial one and $A_k=M_k\le e^{n^4}E_b$, followed by \eqref{earlier}. If $A>n^4$ use $\epsilon=\exp(-A/(2C_1 n))$ in \eqref{withQ}. Project every retained root to a nearest point of $[0,1]$ and let $\widetilde Q$ be the monic polynomial of those real roots. This changes the coefficient norm by at most $C^n\epsilon$ by telescoping. Higher moments through order $2n$ are bounded by $\exp(Cn\log n)M_k$ by interpolation. The contribution from \eqref{withQ} is at most $M_k\exp(Cn\log n-A/2)$, because $E_b=M_k e^{-A}$. The change of roots contributes at most $M_k\exp(Cn\log n-A/(2C_1 n))$. Consequently
\begin{equation}\label{realQ}
\norm{\big((\widetilde Q(\partial_z)f_k^*)^{(l)}(0)\big)_{l<n}}_2
                    \le M_k \exp(Cn\log n-c A/n).
\end{equation}
Use this real polynomial to form $g_k$ in \eqref{forced}. If $A\le Wy/2$ use $M_k\le e^{Wy/2}E_b$ and \eqref{earlier}. If $A>Wy/2$ use \eqref{normlow} directly with \eqref{realQ}. In both cases the error after multiplication by $e^{kz}$ is at most $m(y)\exp(-c'Wy/n)$, since $y\ge n^5/2$ and $W/n$ tends to infinity faster than $\log n$. The choice between these last two estimates depends on $y$. The function $g_k$ itself is fixed on the whole unbounded interval.

\subsection{Transferring the zero count to the approximation}
For each of the two ranges of $y$ put
\[
                     g(z)=\sum_{0\le k\le K_0} e^{kz} g_k(z).
\]
It is an exponential polynomial of total order at most
$O(s n^{2-2\gamma}\ell^{11/4})$ by \eqref{rankbound}, where a polynomial multiplier of degree $d-1$ counts as $d$. On $D_0\le y\le n^5$ and on $n^5\le y<\infty$, respectively, including small extensions, the bounds and \eqref{truncation} give
$|h(z)-g(z)|\le m(y)\exp(-n^3\ell^2)$ for $|\im z|\le1$. Indeed $Wy\ge WD_0/2$ in the finite part, and $Wy/n\ge Wn^4/2$ in the infinite part. Both dominate $n^3\ell^2$ even after summation over the degrees.

On any disk in the $z$ plane centered at $-y$ with radius a large constant times $w$, the upper bound is $m(y)\exp(O(n^{5/2}\ell))$ by \eqref{moving} at that scale. Choose a surrounding rectangle of padding between $20w$ and $40w$ over the desired segment, at distance $\ge w n^{-10}$ from all zeros of $h$. This is possible by \eqref{straight} on a slightly larger rectangle because $w(L+2)\ll1$. On its boundary the disk estimate of Section~\ref{disk} gives the lower bound $m(y)\exp(-O(n^{5/2}\ell^2))$ centered at the current real projection. Since $n^{5/2}\ell^2=o(n^3\ell^2)$, Rouch\'e's theorem applies. On the infinite part first truncate at an arbitrary finite left end. The same comparison shows that $g$ is nonzero.

For completeness the zero count of $g$ on the chosen rectangle is $O(1)$ times its order. Take a generic real projection on each side. The projection is a real exponential polynomial of at most twice the order, counting conjugates. On a horizontal side the exponents have absolute imaginary part at most $n^{-20}$ on an interval of length at most $2n^5$, or are real on the unbounded part. On a vertical side the absolute imaginary parts of the exponents in the side parameter are bounded by $K_0+2$ over length $O(w)$. In every case their product with the length is less than one. A real characteristic root gives a first-order factor and a conjugate pair $\alpha\pm i\beta$ gives $(\partial-\alpha)^2+\beta^2$. The latter has a strictly positive solution on the segment, an exponential times a centered cosine. More explicitly, for the centered cosine $p(t)=\cos(\beta(t-t_0))>0$,
\[
 ((d/dt-\alpha)^2+\beta^2)H(t)
  =\frac{e^{\alpha t}}{p(t)}\frac{d}{dt}
       \left(p(t)^2\frac{d}{dt}\frac{e^{-\alpha t}H(t)}{p(t)}\right).
\]
Successive applications of Rolle's theorem, ending at the last nonzero first- or second-order solution, bound the number of projection zeros by the order minus one. The net argument change is bounded by $\pi$ times one plus the number of crossings of a generic line through zero. Apply the argument principle, moving the sides slightly if needed.

The two counts and \eqref{initial} cover the desired strip because $\log(T_0/T)\le4D_0$. Together they give $O(s n^{2-2\gamma}\ell^{11/4})$ zeros, proving Lemma~\ref{narrow}.

\section{Dividing an interval according to the largest terms}\label{part}
On an exceptional interval, many gaps between second exponents become relevant at nearly the same time. We cannot treat those exponents as close throughout the interval. Instead we compare the sizes of the sums on small squares in the plane of exponents. Each square gives one curve of the form below. Section~\ref{curves} will justify that comparison. First we prove the elementary fact about maxima that limits the number of subdivisions.

We turn to Proposition~\ref{shortprop}. We need a partition of a real interval such that in each of several families of curves we can use a single maximizing curve on each piece. We also need to know which other curves stay close to it. Discarding a small number of curves on each piece shortens the partition.

Write $t=\log(x/T)$, with $0<T\le1/2$. Divide $[-H_*,0]$ into $H_*$ unit intervals called stages. The lemma also applies on a single interval of positive length at most one. In that use we set $H_*=1$ in the partition count.

Each family has a fixed set of curves throughout. Each curve has positive integer weight and is given by a formula
\[
                    g_i(t)=\alpha_i+\lambda_i t+\beta_i\log(1-Te^t).
\]
The same formula is used throughout. Let $s_f\le n$ count the total weight in a family $f$. Fix a positive number $B$ for each family.

Within one stage, on an interval $I$ we seek a curve $g$ from each nonempty family such that every curve left in the family satisfies
\begin{equation}\label{thresholds}
      g_i\le g-2B\ \text{throughout }I,\qquad\text{or}\qquad
      g-4B\le g_i\le g\ \text{throughout }I .
\end{equation}
In particular $g$ must be a maximizer throughout $I$. The two alternatives overlap. This allows a curve to move across the level $g-3B$ without forcing a new cut.

\begin{lemma}\label{shared}
Given $1\le Q\le n$, one can partition the stages into
\[
 O\left(H_*+\frac{\ell}{Q}\sum_f s_f\right)
\]
closed intervals with disjoint interiors. On each piece we may discard curves of total weight at most $Q$ across the families to achieve \eqref{thresholds}, retaining at least one curve of each nonempty family.
\end{lemma}

\begin{proof}
\stephead{How many pieces suffice if all curves are kept?} For one family of $r$ curves, order the indices by increasing $\beta_i$, breaking ties by a fixed rule. For $j>1$ let
\[
 M_j=\max_{i\le j}g_i,\qquad
 \Delta_j=g_j-M_{j-1}=\min_{i<j}(g_j-g_i),\qquad M_1=g_1 .
\]
Every difference on the right is concave, since its second derivative is
$-(\beta_j-\beta_i)Te^t/(1-Te^t)^2$. A pointwise minimum of concave functions is concave. In particular we can cut at the ends of the intervals $\{\Delta_j\ge0\}$, using at most two cuts per $j$. On each resulting piece a single index attains $M_r$ throughout. This follows by successively keeping the preceding maximizer or switching to $j$ on the interior, then using continuity at the ends.

For any real $v$ write $c(v)=\min(4B,\max(0,v))$. Each of $c(\Delta_j)$ and $c(-\Delta_j)$ has total variation at most $8B$ by concavity. For $1\le i\le r$,
\[
       c(M_r-g_i)=c\left(c(-\Delta_i)+\sum_{j>i}c(\Delta_j)\right),
\]
where the first term on the right is zero for $i=1$. Indeed each increment of the running maximum is $\max(0,\Delta_j)$, and capping nonnegative summands at $4B$ leaves their capped sum unchanged.

The total accumulated variation of the $2(r-1)$ capped functions is continuous, nondecreasing and bounded by $16rB$. Cut also when this sum passes each multiple of $B$. The number of cuts is $O(r)$ in total. On any resulting piece each capped deficit varies by at most $B$. If the uncapped deficit is ever below $2B$, it is therefore below $4B$ throughout. Otherwise it is at least $2B$ throughout. This proves \eqref{thresholds}. All these cuts work before inserting stage boundaries.

\stephead{How often must many curves be set aside?} For a family $f$ of weight $s=s_f$, let $c_f(I)$ be the least weight that must be discarded to achieve \eqref{thresholds} on $I$, keeping a maximizer of the remaining family. Set it to zero for an empty family. In any collection of intervals with disjoint interiors, each within one stage, we claim
\begin{equation}\label{weak}
          \#\{I:c_f(I)>u\}\le C s/u,\qquad 1\le u<s .
\end{equation}
Sample $k=\lceil32s/u\rceil$ times uniformly and independently from $s$ copies of the curves, with multiplicities given by their weights. Each draw selects a curve. After deleting repeats we have a subfamily of at most $k$ curves.

Fix an interval with $c_f(I)>u$. Order the copies by decreasing height at an interior point avoiding all ties of nonidentical formulas. If the sample works on $I$, the first sampled copy in this order can serve as $g$, since identical formulas have identical tests.

For any candidate of rank $j+1$ among the copies, more than $u$ copies fail both alternatives with this candidate as $g$. Otherwise deleting all failures would prove $c_f(I)\le u$. If the candidate works as the first sampled copy, none of these failures or of the preceding $j$ copies was drawn. Specifying a draw of the candidate and bounding the probability for the others gives the following upper bound on the probability of a successful sample on $I$,
\[
 \frac{k}{s}\sum_{j=0}^{s-1}e^{-(k-1)\max(j,u)/s}
   \le
   \left(\frac{k}{s}+\frac{2k}{k-1}\right)e^{-(k-1)u/(2s)}<\frac12 .
\]
Here $2\max(j,u)\ge j+u$, the resulting series is geometric and $k/s\le33$. Thus with probability at least $1/2$ the partition for the sample has a cut in the interior of $I$. Its $O(k)$ cuts suffice for all stages together. Taking expectations proves \eqref{weak}. For $0\le u<1$ the partition on the entire family gives the bound $O(s)$.

\stephead{Combining the families.} Integrate the preceding counts from $0$ to $Q$, using zero above $s_f$. For any such collection of intervals,
\[
                     \sum_I\min(c_f(I),Q)
                          \le C s_f\ell.
\]
Start with the cuts for all the full families and the stage boundaries. The resulting intervals require no deletions. Within each stage join consecutive intervals greedily as long as $\sum_f c_f(I)\le Q$. Pair the resulting intervals consecutively within that stage, leaving at most one unpaired. Every paired union requires deletions of weight greater than $Q$. Its sum over families is therefore at least $Q$ even if we replace each $c_f(I)$ by $\min(c_f(I),Q)$. Apply the last display to these disjoint-interior unions and sum over families. This proves the lemma.

\end{proof}

\section{Using one differentiation on several intervals}\label{complexremove}
One difficulty with applying Rolle's theorem separately on many short intervals is that a degree bound for a given Wronskian may then be used many times. We develop a way to share this bound. We work with argument variation on horizontal segments, which also controls complex zeros close to the real interval.

\subsection{The change in angle after one more removal}
Use $x=Te^z$ as before. Let $Z\ge n^{20000}$ be a scale and put
\[
               d=n^{-30}/Z,\qquad w=n^{-1000}/Z .
\]
In this section $Z$ without a subscript denotes a scale. We keep the subscript for a zero count. Write $J$ for a real interval in $z$ of length at most two. Work throughout with $|x|\le .7$. We divide by a common reference, shifting all exponents. Suppose that on $J$ enlarged on each side by $d/10$, the terms of a nonempty sum $F_I$ satisfy
\begin{equation}\label{slow}
              |a_i-b_i x/(1-x)|\le n^{80}Z,\qquad
              |xb_i|\le n^{10}Z^2 .
\end{equation}
The first bound holds up to an absolute factor also within imaginary distance $n^{-100}/Z$ by the second. We will count zeros of $S_E F_I$ on the rectangle of size $10w$ about $J$, with $E$ arbitrary. Any index of $I$ also in $E$ can be omitted from $I$.

Take any further index $i$ to be added to $E$ and suppose on either horizontal segment at a chosen height $\pm v$, $20w\le v\le40w$, it satisfies at least one of
\begin{equation}\label{dichotomy}
 \left|a_i-\frac{b_i x}{1-x}\right|\ge n^{3000}Z\quad\text{throughout},
        \qquad |x b_i|\le n^{10}Z^2\quad\text{throughout}.
\end{equation}
On the second alternative the real-axis bound for $|xb_i|$ is identical. We will verify this condition even for terms coming from other groups with arbitrarily large exponents.

\begin{lemma}\label{phase}
Write $h=S_E F_I$, $h_+=S_{E,i}F_I$ and assume both are nonzero. On either horizontal segment, with real projection in $J$ enlarged by $d/20$, we have
\begin{equation}\label{oneaddition}
    \Var\arg h\le \Var\arg h_+ +C+
                  C\big(\Var\arg P_E+\Var\arg P_{E,i}\big).
\end{equation}
The heights can be chosen in common for up to $n^{10}$ such comparisons at the same scale. In addition, vertical sides of height $2v$ at real distances between $d/100$ and $d/50$ outside the ends of $J$ can be chosen with $\Var\arg h=O(1)$.
\end{lemma}

\begin{proof}
First we give the elementary bounds on the functions used here. On either horizontal side at height at most $n^{-100}/Z$, each shifted power in \eqref{slow} has bounded argument variation. Indeed $-b_i x/(1-x)$ changes monotonically on the real line, so the integral of $|b_i|x$ in the real log coordinate is at most $2n^{80} Z$ by the slope bound. The derivative of the imaginary part of $b_i\log(1-x)$ on the side is bounded by a constant times this integrand times the height. Vertical segments at that scale have bounded argument variation by \eqref{slow}. These bounds also hold on straight segments inside disks of radius $2n^{-110}/Z$ with real centers in the indicated extension.

Thus \eqref{straight} gives $O(n^3)$ zeros of $h,h_+$ in the extended thin rectangle and $O(n^3)$ argument variation on the short straight segments. We can work throughout on the extension by $d/15$ inside the given $d/10$. Choose $v$ so that both horizontal lines miss the imaginary parts of all these zeros, and those of the roots in log coordinates of $P_E,P_{E,i}$, by $w n^{-40}$. The excluded length is $O(n^{13}w n^{-40})$ even for the indicated number of comparisons. Choose the vertical sides missing the real parts of the zeros of $h$ by $n^{-90}/Z$, again possible by excluding intervals. On disks of radius $n^{-115}/Z$ about these sides the argument bound and the harmonic gradient estimate give $|h'/h|\le C n^{118}Z$. This proves the vertical assertion. At any point of the horizontal segments the same argument at radius $w n^{-40}/2$ gives
\begin{equation}\label{hong}
               |h'/h|+\big|(\log P_{E,i})'\big|\le n^{50}/w .
\end{equation}
We use the argument of a nonvanishing analytic function on a disk via an analytic logarithm, so the estimate bounds both components of the logarithmic derivative.

Put
\[
 s=a_i-b_i x/(1-x),\qquad R=P_{E,i},\qquad
 y=h'-(s+R'/R)h=\frac{P_E}{(1-x)R}h_+ .
\]
The identity follows by \eqref{system}. In particular $y$ is nonvanishing on the segment.

\stephead{A bound on the number of changes of direction.} On the horizontal segment the arguments of $h$, $y$ and
$\widetilde y=y+i(\im s)h$ have at most $n^{20}$ intervals of monotonicity away from zeros, on any subinterval where the function in question is nonzero. Here and below a constant argument is allowed. We justify this uniform polynomial bound since a small pointwise error in argument need not by itself give small total variation.

For any of the three functions $\gamma$, test the sign of
$\im(\gamma'\overline\gamma)$. As a function of the real coordinate $t$, conjugation replaces $Te^{iv}$ by $Te^{-iv}$ and conjugates constants, with the two signs exchanged on the lower line. After clearing a common rational denominator, this expression is an analytic sum of $O(n^2)$ products of at most two shifted powers, one on each line, times polynomials in $e^t$ of degrees $O(n^2)$. Indeed $\im s$ is a rational function of $e^t$ on the line, and the only other denominators besides $1-Te^{t\pm iv}$ come from $R$ and its conjugate with bounded powers. One may multiply by the squared modulus of a common denominator to preserve signs.

If the sum is not identically zero, its number of real zeros is bounded by the same straight-segment argument used in \eqref{straight}. Here are the details for this slight enlargement of the class of functions. Take an independent sublist of the summands just described. In their Wronskians, factor out each product of powers from its column. In row $j$ starting at zero, multiplication by
$((1-Te^{t+iv})(1-Te^{t-iv}))^j$ leaves polynomial entries of degree $O(n^2+j)$, by logarithmic differentiation. Thus all cleared determinants have degree $O(n^4)$, including the polynomial factors from the summands. The successive first-order divisions use ratios of these Wronskians. They contribute $O(n^4)$ each in argument variation since every power has bounded variation on the segments under consideration. The same holds on rectangles about the segment of arbitrarily small positive height, using the estimates from \eqref{slow} with room to spare. The argument principle gives $O(n^6)$ zeros. If the sign test vanishes identically the argument is constant on every nonvanishing subinterval. This proves the claimed bound.

If the first alternative in \eqref{dichotomy} holds, \eqref{hong} gives
$y/(-s h)=1+O(n^{-1900})$. The variation of $\arg s$ is bounded by an absolute constant since $s$ is a ratio of affine functions of $x$. On each monotonicity interval for $\arg h$, use the endpoint difference of the arguments in this approximation. Summing gives
$\Var\arg h\le\Var\arg y+O(1)$, as required.

\stephead{The second alternative.} Write $s=\alpha+i\beta$ along the segment. We have
$|\beta|\le C v |xb_i|\le n^{-989} Z$.
Let $D$ be the union of two sets of real coordinates.
\begin{itemize}
\item Points where the real-axis value of $|s|$ is at most $2 n^{200} Z$.
\item Points within $n^{-110}/Z$ of the real parts of the listed zeros of $h$ or $R$.
\end{itemize}
The set $D$ has $O(n^3+1)$ components and
$\int_D|\beta|\,dt=O(1)$. Indeed on the first set use monotonicity of the real-axis slope, whose derivative in absolute value is $|b_i|x/(1-x)^2$ there. On the second set use its total length. Off $D$ the gradient estimate at radius $n^{-115}/Z$ and \eqref{dichotomy} give $|y/h|\ge n^{200}Z$ for large $n$. In particular
\[
                  \widetilde y/y=1+O(n^{-1100})
                              \qquad\text{off }D.
\]

Choose a continuous, piecewise smooth nonzero multiplier $p$ along the segment with
\[
                   p'/p=-R'/R-\alpha-i\beta\,\mathbf 1_D .
\]
Its argument variation is at most $\Var\arg R+O(1)$. The derivative of $ph$ is $py$ on $D$ and $p\widetilde y$ elsewhere. The straight-segment Rolle inequality also holds for such a piecewise smooth curve, counting a jump of tangent direction by its absolute angle at a corner. Indeed in the proof by real projections, a projected extremum at a corner can occur only for directions between the two tangents. Their measure modulo $\pi$ is bounded by this angle. Here all these angles total $O(1)$ by the preceding approximation. On each component off $D$ use the endpoint differences on monotonicity intervals of $\arg\widetilde y$ to bound its variation by that of $\arg y$ plus $O(n^{20} n^{-1100})$. Thus
\[
               \Var\arg h\le \Var\arg y+2\Var\arg R+O(1).
\]
Substitution of the formula for $y$ proves \eqref{oneaddition}.
\end{proof}
\subsection{Summing argument variation across disjoint intervals}\label{sharearg}
We give two precise rules for using \eqref{oneaddition}. All intervals under consideration lie in one real logarithmic interval $J_0$ of length at most one. Each has its own scale $Z$ and its own extension by $d/10$ as above. Suppose these extensions lie in $J_0$ and have overlap bounded by an absolute constant. Use at most $n^3$ intervals. On each take the two horizontal segments from Lemma~\ref{phase}.

For any fixed polynomial $P(x)$ the sum of its argument variations over these segments is $O(\deg P)$. More generally a function $h$ on $J_0$ satisfying the disk estimate of Section~\ref{disk} with error $A\ge1$ on a bounded number of disks of radii comparable to $|J_0|$ has total variation $O(A)$, provided their inner disks cover the segments with a fixed margin. In the latter statement the variation is the sum of argument variations along the segments, which are assumed to avoid zeros.

For a factor $z-\zeta$ in the log plane each segment individually contributes at most $\pi$. Only boundedly many extended intervals contain $\re\zeta$. In all others we can replace the derivative of the argument on a segment by its real-axis value with integrated error at most
\[
               C v\int_{|u|\ge d/20}\frac{du}{u^2}=O(w/d)
\]
per segment, using $u=t-\re\zeta$. The sum of these errors is bounded, and the real-axis integral of the absolute derivative contributes at most $\pi$ times the overlap, per side. A factor $Te^z-\zeta'$ has the same bound up to a constant. For a nearby log root factor out its linear term, leaving a function with bounded logarithmic derivative on this bounded rectangle, and for a distant log root the derivative is bounded directly. This proves the polynomial assertion. For the disk assertion apply the Blaschke factorization of Section~\ref{disk} with $O(A)$ zeros. Its nonvanishing part has logarithmic derivative $O(A/|J_0|)$ on the inner disks, and the nonvanishing denominators of the factors contribute $O(1/|J_0|)$ each. The total length of the segments is $O(|J_0|)$. The linear factor argument applies on their subsegments as well, proving the second assertion.

\subsection{Combining the lists of terms to be removed}\label{removaltree}
We now apply the variation bound on several intervals at once. Let $E_*$ be a common list of size $O(S)$, and let $A$ be a fixed list of $a$ terms. Let $H$ be a fixed sum with support disjoint from $A$. All terms are from our independent list. In each of $r$ intervals as in Section~\ref{sharearg}, we start with
\begin{equation}\label{task}
           S_{E_*+E_j}\big(\epsilon_j H+F_{A_j}\big),
             \qquad \epsilon_j\in\{0,1\},\quad A_j\subset A,
             \quad |E_j|=O(S),\quad 1\le j\le r .
\end{equation}
Here $E_j$ can contain terms of $A$ and arbitrary other terms outside $H$. The initial functions are nonzero. We omit repeated indices from any concatenation. Assume all the still present terms in each sum satisfy \eqref{slow} after a common shift for that interval. The shift can change between intervals. All further additions from $A\cup\bigcup_j E_j$ that are not already removed must satisfy \eqref{dichotomy} in that shift, for the indicated range of heights. Write
\[
                       E'=E_*\cup A\cup\bigcup_j E_j .
\]
Suppose the sum of argument variations of $S_{E'}H$ in the respective shifts over the horizontal segments for $\epsilon_j=1$ is at most $B$. This assumption is vacuous with $B=0$ if $H$ is never used. Then the total of the zero counts in rectangles of size $10w$ for \eqref{task} is
\begin{equation}\label{treecost}
                 O\big(B+(rS+a)^3\big).
\end{equation}
We use this assertion only for $r\le n^2$.

\begin{proof}
Form a binary tree on the $r$ intervals with each split as equal as possible in numbers of leaves. At each vertex use the union of the $E_j$ below it together with $E_*$. To go from a child to its parent, add the missing terms in the same order for all intervals below that child. At the top add any remaining terms of $A$ in a common order. The functions $S_E$ are independent of the order of $E$ up to a constant sign. Thus every step on an edge uses the same two polynomials in \eqref{oneaddition} across all the intervals still under consideration on this edge. They are unchanged by the shifts.

Fix the horizontal sides generically as in Lemma~\ref{phase}, also avoiding zeros of the final functions. Take the indicated vertical sides for the initial functions. By the argument principle, the sum of the initial counts is at most an absolute constant times $r$ plus the horizontal variations. Iterate \eqref{oneaddition} to bound these variations. Whenever the next step would give the zero function, stop just before it. The current function is then a single term times $P_{E,i}$ by independence, where $i$ is the term about to be removed. Its power contributes $O(1)$ in the chosen shift by \eqref{slow}, and its polynomial is already one of the two in that step. In all other cases we end with $S_{E'}H$. Hence only the initial and final counts just described and the contributions from the edges need to be included.

At a parent covering $l$ leaves, including the common list there are $O(lS)$ terms. Each of the two incoming edges has $O(lS)$ steps and the polynomial degrees are $O((lS)^2)$. Their variation contributes $O((lS)^3)$ in total by Section~\ref{sharearg}, also for the subsets that stop at any given step. The constant terms per interval and step contribute $O(l^2 S)$, which fits this bound. At depth $j$ the sizes are at most $\lceil r/2^j\rceil$ and their sum at most $r$. The resulting geometric sum contributes $O((rS)^3)$. The final additions at the top contribute $O((rS+a)^3)$ by the same reasoning. This proves \eqref{treecost}.
\end{proof}

\section{Counting zeros close to a short real interval}\label{thin}
The preceding section reduced many counts to the variation of the argument of a single function on several horizontal segments. We bound that variation here. The key is to count only zeros close to the real interval. Zeros farther away have little effect because conjugate zeros contribute opposite angles on the real axis.

Recall that the variable is $z=\log(x/T)$. We give estimates for a single interval in the logarithmic coordinate $J$ in $0<x\le1/2$ of length $Y^{-2}\le d\le1$, with $Y=Y_s$. Write $x_c$ for $x$ at its midpoint. Let $h=S_E F_I$ be nonzero, $|I|+|E|=O(N)$, $S\le N\le 2n$. Suppose that after the common shift in use the retained terms satisfy
\begin{equation}\label{thincoefs}
  \left|a_i-\frac{b_i x}{1-x}\right|\le B/d,\qquad
               |xb_i|\le B/d^2,\qquad N^{7/3}\le B\le n^4
\end{equation}
on $J$ enlarged by $d/20$ at both ends. Thus $|a_i|+x_c|b_i|\le C B/d^2$. No bound is required on the removed exponents.

Use $\alpha=n^{-1/5}$ in the first bound below and $\alpha=n^{-1/4}\ell^{-1/8}$ in the other two. Put $r=c_0 d\alpha$ for a sufficiently small absolute $c_0>0$, and $\rho'=r n^{-20}$. We bound the number of complex zeros of $h$ within distance $n^{-10}d$ of $J$, with multiplicities. All the bounds also apply to the sum of argument variations over the horizontal sides in Section~\ref{sharearg}, assuming the extensions lie in $J$, the heights are at most $n^{-100}d$ in absolute value, and the ratios of heights to the extension margins are at most $n^{-100}$. We give three estimates.

\begin{enumerate}
\item On every such interval we have the bound
\begin{equation}\label{centralcount}
                         O(B\alpha+N^2\ell\alpha^{-2}).
\end{equation}
\item If $x_c\le n^{-100}$ or $d\le n^{-80}$, we have
\begin{equation}\label{finecount}
     O\left(B\alpha+N^2\ell\left(\alpha^{-1}
                          +(N/\ell)^{1/3}d^{2/3}\alpha^{-1/3}\right)\right).
\end{equation}
For $d\le n^{-80}$ the last term inside the parentheses can be omitted.
\item Under the same alternative we have a second bound
\begin{equation}\label{coarsecount}
     O\left(B\alpha+N^2\ell\left(\alpha^{-1}
                              +(p(J)/\ell)^{1/3}\alpha^{-1/3}\right)\right).
\end{equation}
Here $p(J)=0$ if $d\le n^{-80}$. Otherwise we use a list of at most $N$ terms containing $I$, with the additional property specified in Section~\ref{localend}. The quantity $p(J)$ counts, with weights, only roots of certain polynomials whose logarithmic radii are strictly inside $J$. Section~\ref{localend} will show how to sum these quantities even when the lists change.
\end{enumerate}

\stephead{Real samples.} For $t$ in the enlargement of $J$ by $d/40$ write
\[
      M(t)=\log\max_{|z-t|\le\rho'}|h(z)|,\qquad
                  A=B\alpha+N^2\ell/\alpha .
\]
For $|t'-t|\le10r$ and $|y|\le4r$ we have
\begin{equation}\label{tinyr}
 |M(t')-M(t)|\le C A,\qquad
                  \log|h(t+iy)|\le M(t)+C A .
\end{equation}
Indeed start at a point within $\rho'/2$ of $t$ and end on a circle of radius between $1.1\rho'$ and $1.5\rho'$ about the desired center. Clearance $dn^{-50}$ from the relevant poles is possible by excluding radii as in Section~\ref{growth}. The initial conversion including Cauchy's formula contributes $O(N\log Y)=O(N^2\ell)$ in the logarithm since $N\ge S$.

Divide the system on $I$ after $E$ into consecutive blocks of at most $\lceil n\alpha\rceil$ rows. Translate the whole segment by at most a small fixed multiple of $d$, then use Lemma~\ref{singleblock} at the same scale on each portion of the ordered integral. By the tube estimate \eqref{translated}, rescaling by $d$, the expected log inverse clearance on the first translated path relative to $d$ is $O(\ell)$. The power contribution is $O(B\alpha)$ by \eqref{thincoefs} and differentiation. In units of $N^2$, the error independent of length contributes $O(\ell/\alpha)$ from the number of blocks. The error proportional to length contributes $O(\alpha(1+\sqrt{n\alpha}))=O(1/\alpha)$ since $n\alpha^5\le1$ and the portion lengths sum to $O(r)$. Return by submean with \eqref{clearing} with a loss of $O(N^2\ell)$ and use the maximum principle. The same proof in reverse gives \eqref{tinyr}.

\stephead{The vertical estimate for \eqref{centralcount}.}First choose the order by $b_i$. Subdivide the range of $x_c b_i$ into $\lceil1/\alpha\rceil$ equal intervals, using one interval if it is constant. Split further into consecutive blocks of size at most $\lceil n\alpha\rceil$. This uses $O(1/\alpha)$ blocks. For each $t$ as above we claim
\begin{equation}\label{centralv}
 \log|h(t+iy)|\le M(t)+C(B\alpha^2+N^2\ell/\alpha),\qquad |y|\le4r,
\end{equation}
outside an exceptional set of $t$ of length at most $O(d n^{-15})$. We may impose clearance $dn^{-50}$ on the entire vertical line segment by excluding the projections of the forbidden disks. All uses below require fewer than $n^{12}$ roots per interval, including auxiliary polynomial tests.

Start at the real point $t$ and end at $t+iy$. First translate by a uniform complex number of modulus at most $r$. On a block with representative power $f_*$, write the transfer over a portion $[u,v]$ of relative length $\theta$ as
\[
                \frac{f_*(v)}{f_*(u)}\widetilde T(v,u).
\]
The second transfer has both exponents of $f_*$ subtracted throughout, by \eqref{system}. Each block in the ordered integral is normalized separately. The links are unchanged. The scalar ratio contributes $O(\theta B\alpha^2)$ in log modulus, since the imaginary part of the log slope at height $O(r)$ is $O(r B/d^2)$. For the shifted powers, even on translates by a sufficiently small constant times $d$ this imaginary part is $O(\alpha B/d)$ by the range within a block. We used $\im(x/(1-x))=\im(x)/|1-x|^2$ and the reality of $a_i$. Thus the power contribution in \eqref{single} at this larger averaging scale also contributes $O(\theta B\alpha^2)$.

The rest of the proof is the one for \eqref{tinyr}. The ratio of the two averaging radii is $O(1/\alpha)$, so the expected log inverse clearance is still $O(\ell)$. Conversion at the start uses Cauchy's formula, and at the end we take the first component. This gives \eqref{centralv}.
\subsection{Separating the second exponents on a short interval}\label{localgrid}
For the sharper estimates we will recover the different parts of a sum directly, so we can bound the vertical growth of the sum by the largest of the separate errors, plus $\log n$. Use one of the following choices, with the first row taking precedence.
\[
\begin{array}{c|cc}
 &\omega & h_0\\ \hline
 d\le n^{-80} & n^{-10}/(x_c d^2) & n^{20}d\\
 d>n^{-80},\quad x_c\le n^{-100} & n^{-10}/x_c & 1
\end{array}
\]
We use $\omega$ as a width on the $b$ axis. The number $h_0$ sets the length of an auxiliary vertical segment. We give the bound for selecting a part in terms of the logarithm of the operator norm.

\begin{lemma}\label{auxcut}
Suppose two lists are on opposite sides of a cut in $b$, with clearance at least $n^{-2}\omega$ on each side. Their total size with a common base list is $O(N)$. After a common shift suppose $|a_i|+x_c|b_i|\le Y^{10}$ on the two lists, with no bound on the base list. At a real point of $J$ regular at distance $d n^{-50}$ for the required systems, both selections in \eqref{select} have norm at most $\exp(CN^2\ell)$.

In the second row of the table the same bound holds for a cut in $a$ with clearance $n^{250}$ on both sides if $x_c|b_i|\le1$ on the two lists after shifting.
\end{lemma}

\begin{proof}
For the cut in $b$, center the second exponents at the cut. In the first case take vertical segments of heights from $h_0/20$ to $h_0/10$ whose real parts are within $h_0/10$ of the log midpoint of $J$. In the second case use heights from $1/20$ to $1/10$, with real parts in a range of length $.1$ chosen so that
\[
                        n^{40}x_c\le |x|\le 2 n^{40}x_c.
\]
All points lie in $|x|<.7$ for large $n$. The real increment of the log of a power per unit upward motion is
\[
                 \frac{b_i\,\im x}{|1-x|^2}.
\]
In the first case its magnitude is at least $c n^{-2}\omega x_c h_0\ge c n^{28}/h_0$. In the second it is at least $c n^{-2}\omega n^{40}x_c\ge c n^{28}$. Its sign is the sign of the centered second exponent.

Order the lower side first, the upper second, as in Lemma~\ref{widecut}. For the combined system and the separate upper system exclude real parts within $h_0 n^{-12}$ of any log radius of a prefix root. This leaves an allowed set of length at least $c h_0$. On the segments the polynomial logarithmic derivatives are bounded by $O(N^2 n^{12}/h_0)$, and the links are bounded. The maximum norm inequality in Lemma~\ref{singleblock}, without any translation, bounds the logarithm of the norm by $-c n^{28}u/h_0$ over a portion of length $u$ in the directions of decay. The first side decays going up and the second going down, including in its separate system.

Conversions at the two ends contribute $O(N\log Y)$ by \eqref{conversion}. Indeed $h_0 n^{-12}\ge Y^{-3}$ and the sizes used there are at most $Y^{11}$ up to a constant. The recovery calculation of Lemma~\ref{widecut} applies with these two directions. Propagating down and then up the entire segment gives a coefficient at most $\exp(-c n^{28}+O(N\log Y))$ on the unknown upper component at the top. Each forcing time contributes a bounded link times two contracting factors. Absorption gives a bounded projection at the top for all retained real parts.

For a cut in $a$ as in the last assertion, center at that cut and use a horizontal segment of length $.05$ ending over the midpoint of $J$, with imaginary part between $.05$ and $.1$. Exclude angles within $n^{-12}$ of root arguments. Now $|b_i x/(1-x)|$ is bounded and the first exponent gives decay of at least $c n^{250}$ per unit length, on opposite sides in opposite directions. The same proof gives the projection at the right end.

For each rational entry interpolate its numerator from these ends as in Lemma~\ref{widecut}. In the first row all distances in $x$ from samples to the target are $O(h_0 x_c)$, and the samples for a numerator of degree $D'$ can be chosen separated by at least $c h_0 x_c/(1+D')$. A denominator root is at distance at least $c d n^{-50} x_c$ from the target. Hence the ratio of its sample distance to its target distance is polynomial in $n$, even when $d$ is exponentially small. In the second row use $O(n^{40}x_c)$ as the upper distance bound, $c x_c/(1+D')$ for separation and $d>n^{-80}$. The same bounds cover the horizontal segments. Thus the degree bounds in Section~\ref{tri} give log loss $O(N^2\ell)$. Returning to monic derivatives contributes $O(N\log Y)=O(N^2\ell)$. This proves the lemma.
\end{proof}

Choose a grid of width $\omega$ on the second exponents, translated to give clearance $n^{-2}\omega$ for all terms of $I$. This is possible by excluding shifts of total length at most $2|I|n^{-2}\omega$. For each nonempty part $A_0$ cut out of $I$ write $h_{A_0}=S_E F_{A_0}$. By two selections at the grid lines and restoration of the common multiplier $P_E$ at the same regular point $t$, we have
\begin{equation}\label{celljet}
      \log\|\mathcal J_{|A_0|} h_{A_0}(t)\|
                           \le M(t)+C N^2\ell.
\end{equation}
Indeed Cauchy's formula on the sample disk and both conversions of derivatives contribute $O(N\log Y)$, and the common scalar $P_E(Te^t)$ cancels. This holds for every part at the same $t$ in $J$ outside the stated exceptional set. The end regions in the zero count will use the first, unrestricted real sample estimate.

\stephead{Very short intervals.} If $d\le n^{-80}$, divide each part by a representative power in that part. Its log modulus changes by $O(B\alpha^2)$ vertically. Equivalently remove this scalar ratio in the transfer, as in \eqref{centralv}. For the shifted block take \eqref{single} at the scale $n^2d$ directly between $t$ and $t+iy$. The differences in scaled second exponents are at most $n^{-10}/d^2$, so the power contribution is $O(r n^2 d n^{-10}/d^2)=O(1)$. The term from clearance is $O(N^2\ell)$, and the length term is $O(n^{-2}N^{5/2})$. Equation~\eqref{celljet}, conversion, and the triangle inequality over the at most $n$ parts give
\begin{equation}\label{tinycase}
             \log|h(t+iy)|\le M(t)+C(B\alpha^2+N^2\ell).
\end{equation}

\stephead{A transfer with small differences of second exponents.} For $d>n^{-80}$, $x_c\le n^{-100}$, the range of $x_cb_i$ in a part is at most $n^{-10}$. We state the needed bound also for any list of size $O(N)$ with range $O(n^{-10})$, using a representative with the size bound in \eqref{thincoefs}. For a vertical segment $[t,t+iy]$, $|y|\le 4r$, use a second averaging radius $D_1$ between $10r$ and a small absolute constant with the required analytic margin. Let $m$ be the number of row pole occurrences within $5D_1$ of the segment divided by $N^2$, or a larger number. We claim
\begin{equation}\label{smallb}
       \log\|T_{\rm all}(t+iy,t)\|\le
         C B\alpha^2+C N^2\ell\left(1+(m/\ell)^{1/3}(r/D_1)^{2/3}\right).
\end{equation}
Remove the scalar ratio as before, now on the whole segment before any translation. This contributes $O(B\alpha^2)$ and leaves power contribution $O(1)$ even on the larger translates. Translate first by a uniform complex number of modulus at most $r$. The expected log inverse clearance on this path relative to $D_1$ is $O(\ell)$ by the tube estimate since $D_1/r$ is polynomial in $n$. Within the ordered integral use Lemma~\ref{singleblock} at scale $D_1$ on consecutive blocks formed greedily with at most $C_2 N^2 b$ occurrences per block, where
\[
                  b=\max\{1,(m\ell D_1/r)^{2/3}\}.
\]
Choose $C_2$ at least twice the individual row constant. There are $O(1+m/b)$ blocks, and $\sum_{\rm block}\nu_j^2\le C N^4 b$. Since the lengths add to $|y|$, the expected logarithmic bound in units of $N^2\ell$ apart from the powers is
\[
          O\big(1+m/b+(r/(\ell D_1))(1+\sqrt b)\big)
                =O\big(1+(m/\ell)^{1/3}(r/D_1)^{2/3}\big).
\]
Return by submean with \eqref{clearing} with a loss of $O(N^2\ell)$ to prove \eqref{smallb}.

Apply this with $D_1$ a small fixed constant and $m=C N$ on each part after $E$. Equations~\eqref{celljet} and \eqref{conversion} give
\begin{equation}\label{finev}
   \log|h(t+iy)|\le M(t)+C B\alpha^2+
                         C N^2\ell(1+(N/\ell)^{1/3}r^{2/3}).
\end{equation}
\subsection{Using the same polynomials on different intervals}\label{localend}
It remains to prove the sharper vertical estimate for \eqref{coarsecount} when $d>n^{-80}$ and $x_c\le n^{-100}$. Here we suppose $I$ is in a parent list $\mathcal P$ of at most $N$ terms from the original independent list. The additional hypothesis is that for each $i\in I$, the parent contains \emph{all} original indices $j$ satisfying
\begin{equation}\label{parentpadding}
      |a_j-a_i|\le n^{310},\qquad x_c|b_j-b_i|\le n^{-9}.
\end{equation}
This includes any removed indices satisfying the inequalities. We will use whole sublists of $\mathcal P$ for the differential equations, even if only some of their terms are needed for the given sum.

\stephead{An order for the larger lists.} Work with the original unshifted exponents. On either axis use three nested grids with intervals of lengths $2^k$, $k\in\Z$. For grid $j\in\{0,1,2\}$ its endpoints at level $k$ are
\[
                 2^k\big(\Z+(-1)^k j/3\big).
\]
The endpoints at level $k+1$ are also endpoints at level $k$ in the same grid. Use half-open intervals including the left endpoint. Any closed interval of length $w>0$ is contained in a grid interval of length at most $6w$, by taking the first level with $2^k>3w$. Indeed the endpoints from different grids at this level are spaced by $2^k/3$.

On the first axis use only the level just specified for $w=2n^{300}$, so each term belongs to three first-axis intervals. In each, use all three grids on the second axis at all levels. Give each nonempty list cut out in this way an order. At a division into two nonempty children start with the larger child, resolving ties consistently, and concatenate the two orders. Equal second exponents stay together in a fixed order. Ignore levels with no change. There are only finitely many distinct subsets. Over all these lists there are $O(n\ell)$ distinct nonempty ordered prefixes. Indeed the prefixes ending in the first child are inherited. Only the terms in the smaller child can end new prefixes, and a term can be in a smaller child at most $\log_2 n$ times on the way up the tree. Initial lists of tied points contribute $O(n)$ prefixes. There are a bounded number of choices of grids.

For each part $A_0$ of Section~\ref{localgrid}, choose a representative $(a_0,b_0)$ in it. Use the two grid intervals just described that contain the ranges
\[
              |a-a_0|\le n^{300},\qquad |b-b_0|\le4\omega
\]
respectively. Denote the resulting ordered list by $\mathcal L$. Every term of the part is included, since after the shift in \eqref{thincoefs} we have $|a_i|+x_c|b_i|\le C n^{164}$ on $I$. Every term of $\mathcal L$ is in $\mathcal P$ by \eqref{parentpadding}, and its second exponents have scaled range $O(n^{-10})$.

In the common coordinate $\log x$ define $p(J)$ as follows. Use all distinct nonempty ordered prefixes $V$ of the lists $\mathcal L$ just chosen for this comparison, counting a prefix only once. For each take the number of nonzero roots of its polynomial $P_V$ with log radius strictly inside $J$, with multiplicities, divided by $|V|^2$. Add these quantities. The polynomials have no base removal. They are fixed by the prefixes alone and unaffected by common shifts. In particular, on any one $\mathcal L$, the number of occurrences from Section~\ref{blocks} projecting into the interior of $J$, divided by $N^2$, is at most $C p(J)$ in a strip of bounded imaginary height.

We will use the consequence
\begin{equation}\label{sharedprefix}
                            \sum p(J)\le C n\ell
\end{equation}
over comparisons for which each original index occurs in the associated parent lists at any one log point only a bounded number of times. Indeed a nonempty prefix contains an index, so that each log radius for this prefix can be counted only a bounded number of times. Its polynomial degree is at most the square of its length. This also allows several disjoint parents on the same interval. Below we make a single choice of $\mathcal L$ for each part on an interval and parent, independent of the removed lists in the various applications. The gap grid used to define the parts depends only on $I$, not on $E$.

\stephead{Putting the removed terms into this comparison.} The point of the next argument is to keep the polynomials in \eqref{sharedprefix} fixed when $E$ changes. Work at a real $t$ in the interior of $J$ and a vertical endpoint $t+iy$, both with the usual regularity. Start with $F_{A_0}$ and use the same common shift as in \eqref{thincoefs}. For $i\in E$ put $d_i=\max(1,|a_i|+x_c|b_i|)$. Partition $E$ into three classes.
\begin{enumerate}
\item Put $i$ in $E_\infty$ if $d_i>n^{10000}$.
\item Among the others put those with $|a_i-a_0|\le n^{300}$ and $|b_i-b_0|\le4\omega$ in $E_a$. They all belong to $\mathcal L$.
\item Let $E_b$ be the remaining indices.
\end{enumerate}
All regularities used in this comparison can be imposed outside the stated exception. In particular include the affine tests from \eqref{pair}, all intermediate systems and all the lists $\mathcal L$. There are $O(n)$ parts, each using a bounded number of cuts and at most $O(n^2)$ pairs, with polynomial degrees $O(n^2)$. We need fewer than $n^{12}$ roots for large $n$.

Using the norms in Section~\ref{distance}, we have
\begin{equation}\label{inflarge}
    |F_{A_0}|_{E_a+E_b,A_0}
        \le e^{C N^2\ell}|F_{A_0}|_{E,A_0}
                                     \prod_{i\in E_\infty}d_i^{-1}.
\end{equation}
This is the determinant comparison from Section~\ref{extra} with polynomial clearance. To spell it out, apply the factors for $E_\infty$ last, dividing them by $d_i$. Their map on derivative vectors has entries $n^{O(N)}$ by the calculation there with clearance $d n^{-50}\ge n^{-130}$. Only the terms of $A_0$ and normalized affine coefficients are needed to bound the entries. Its determinant in modulus is the product over $i\in E_\infty,j\in A_0$ of the moduli in \eqref{pair} divided by $d_i$. The affine difference is at least $c n^{-130}d_i$ by regularity for that affine root and comparability with the coefficient size in $x/x_c$. The logarithmic derivative term is $O(n^{132})$. The normalized determinant is thus at least $n^{-O(N^2)}$. Cofactors give \eqref{inflarge}.

Now undo the terms of $E_b$. First undo the ones above the given second range, then the ones below. In each comparison the list to be separated from them is $A_0$, with the other removals as base. The gap is at least $3\omega$. Of the remaining indices of $E_b$, undo those above the given first range, then those below. The gap from $A_0$ now exceeds $2 n^{250}$, and the scaled second exponents are bounded by one after centering at $b_0$. Thus \eqref{undo} and Lemma~\ref{auxcut} give
\[
              |F_{A_0}|_{E_a,A_0}
                   \le e^{C N^2\ell}|F_{A_0}|_{E_a+E_b,A_0}.
\]
All sizes outside the base list in these comparisons are polynomial in $n$.

By \eqref{distanceeq} choose a sum $G_a$ on $E_a$ such that $G=F_{A_0}+G_a$ has derivative norm of length $|A_0|+|E_a|$ at most $e^{C N\ell}|F_{A_0}|_{E_a,A_0}$. This includes empty $E_a$. Extend the derivatives to length $|\mathcal L|$ by \eqref{extension}. Put
\[
                          D_t=|P_E(Te^t)|\prod_{i\in E_\infty} d_i .
\]
By \eqref{celljet}, \eqref{inflarge} and division by $P_E$ normalized at $t$ we have
\begin{equation}\label{vertstart}
     \log\|\mathcal J_{|\mathcal L|}G(t)\|
                            \le M(t)-\log D_t+C N^2\ell .
\end{equation}
At the other endpoint $S_E G=h_{A_0}$ since $E_a\subset E$. Compute $\dt_E G$ from the derivatives of $G$ as in Section~\ref{extra}, extending derivatives with \eqref{conversion} and dividing each factor for $i\in E_\infty$ by $d_i$. The polynomial logarithmic derivatives have the regularity bounds, and normalized affine coefficients are bounded. Since all retained sizes on $\mathcal L$ are polynomially bounded, the logarithmic bound is $O(N\ell)$. The modulus ratio for $P_E$ from $t$ to $t+iy$ contributes $O(N^2\ell)$ by regularity at the start and displacement $O(d)$. Thus
\begin{equation}\label{vertfinish}
       \log|h_{A_0}(t+iy)|\le
          \log\|\mathcal J_{|\mathcal L|}G(t+iy)\|+\log D_t+C N^2\ell .
\end{equation}

\stephead{A radius depending on the distance to the ends.} For $\delta=\dist(t,\partial J)/d\ge\alpha$, take $D_1=c_1\delta d$ with $c_1$ small and $c_0$ much smaller. The poles within $5D_1$ of the vertical segment project strictly into $J$. Between \eqref{vertstart} and \eqref{vertfinish} apply \eqref{smallb} to the full system on $\mathcal L$, with base list empty and $m=C p(J)$. Its logarithmic bound includes the representative power. Return between the derivatives and system vectors by \eqref{conversion}. The factors $D_t$ cancel, and summing over the parts in modulus adds at most $\log n$ to the logarithm. For $|y|\le4r$ we have proved
\begin{equation}\label{coarsev}
      \log|h(t+iy)|\le M(t)+C B\alpha^2+
         C N^2\ell\left(1+(p(J)/\ell)^{1/3}(\alpha/\delta)^{2/3}\right)
\end{equation}
outside the exceptional set. This use of the whole list with zero coefficients on the unused terms is what makes the prefix count possible.

\subsection{From vertical growth to a count of zeros}\label{localproof}
Let $\mathcal E(t)$ denote a nonnegative upper bound on $\log|h(t+iy)|-M(t)$ for $|y|\le4r$. Use respectively \eqref{centralv}, \eqref{finev} or \eqref{coarsev} for the three bounds, with \eqref{tinycase} available in the first row of the table in Section~\ref{localgrid}. On the exceptional set and in the two end regions of length $\alpha d+5r$ use \eqref{tinyr}. Write $\mathcal C$ for the expression on the right of the desired count, omitting the constant. On $J$ enlarged by $5r$,
\[
             \frac1r\int\mathcal E(t)\,dt\le C \mathcal C .
\]
Indeed the exceptional and end regions contribute $O(A)$ after division. The other bounds are multiplied by at most $C/\alpha$, using $\int_0^1 u^{-2/3}\,du=3$ in \eqref{coarsev}. Thus shrinking the averaging radius towards the ends adds only a bounded factor in the integral.

Use Jensen's formula at a point attaining $M(t)$ and average the radii with a smooth probability density obtained by scaling a fixed density supported in $(1,2)$ by $r$. Each zero within $r/4$ of $t$ contributes at least a positive constant. The number of such zeros is bounded by a constant times
\[
 \int\kappa_r(u)M(t+u)\,du-M(t)+
             \frac C r\int_{|s-t|\le 3r}\mathcal E(s)\,ds+O(1).
\]
Here $\kappa_r$ is the even horizontal marginal of the averaged circles centered at zero, of height at most $C/r$. Shifting the sample center by at most $\rho'$ changes this density by $O(\rho'/r)$ in $L^1$. Subtract $M(t)$ before estimating its effect on the first term, using \eqref{tinyr} and $(\rho'/r)A=O(1)$.

Integrate in $t$ over $J$ extended by $r$ on each side. Pair the translations by $u$ and $-u$. The terms involving $M$ reduce to differences of integrals on adjoining intervals of length $|u|$ at the two ends, of absolute value at most $Cr A$ by \eqref{tinyr}. The error involving $\mathcal E$ contributes $O(\int\mathcal E)$ by Fubini. Each zero within $r/10$ of $J$ is counted for a set of centers of length at least a constant times $r$. Dividing by $r$ gives \eqref{centralcount}--\eqref{coarsecount}, including the stated neighborhood since $r/d\gg n^{-10}$.

\stephead{Variation on horizontal segments.} Cover $J$ by $O(1)$ disks of radii comparable to $d$, with centers on $J$ and with room for the disk estimate of Section~\ref{disk}. Its error is $O(B)$. Indeed the same transfer proof with scale a small fixed multiple of $d$ gives log growth $O(B)$ from the sample defining $M(t)$ to any point of the larger disk. Here we apply \eqref{twice} and use $N^{7/3}\le B$. The sample radius is still $\rho'$. The logarithm of the inverse clearance relative to the new scale is still $O(\ell)$.

In each disk remove the $O(B)$ zeros in the Blaschke factorization of Section~\ref{disk}, choosing a circle with no zeros on the boundary. The removed set is conjugation invariant. On the inner disk the logarithmic derivative of the remaining nonvanishing function is $O(B/d)$ and its derivative is $O(B/d^2)$ by Cauchy's estimate, allowing a fixed extra margin. The nonvanishing denominators of the Blaschke factors satisfy the same bounds in total. All these logarithmic derivatives summed together are real on the real line, since $h$ is real there and the disk is symmetric. Therefore their combined imaginary part at height $v$ is $O(|v|B/d^2)$.

Among the remaining linear factors retain those whose roots are within $n^{-10}d$ of $J$. The preceding count bounds their number by $O(\mathcal C)$, and each contributes $O(1)$ by the linear-factor argument of Section~\ref{sharearg}. For the others the sum of logarithmic derivatives is again real on $J$ where used, and each derivative of a logarithmic derivative has modulus $O(n^{20}/d^2)$ between the real line and the segments. Their total contribution is
\[
                    O(n^{-100} n^{20} B)=O(1),
\]
by integrating the imaginary parts and using the bounded overlap. We may split the segments between the finitely many disks since their projections can be covered with a fixed margin. This proves the assertion on variations.\phantomsection\label{localendpage}
\section{Completing the count on exceptional intervals}\label{short}
We prove Proposition~\ref{shortprop}. Work first on one of the specified intervals, called an outer interval in this section. Call it central if $T\ge n^{-100}$. We will add the bounds over all outer intervals at the end. Use $Y=Y_s$, $z=\log(x/T)$, $t=\re z$, $-H_*\le t\le0$ and $T\le1/2$. Put
\[
  \begin{aligned}
    Q&=\lceil n^{1-\gamma}\ell^{3/8}\rceil,&
    J_1&=\lceil n^{2\gamma}\ell^{1/4}\rceil,&
    P&=n^{10^8},\\
    J_2&=\lceil n^{\gamma}\ell^{5/8}\rceil,&
    J_3&=\lceil n^{\gamma}\ell^{-3/8}\rceil.&
  \end{aligned}
\]
Recall that $S=\lceil n^{1-2\gamma}\ell^{3/4}\rceil$. The first removals will use $O(S)$ terms. A further $O(S)$ removals are allowed on individual pieces. The larger number $Q$ will bound how many terms we set aside without immediately differentiating them away.

The first step is to choose groups with large enough gaps to apply Proposition~\ref{addprop}. Each of the groups may change from one stage to the next, but all except $O(Q)$ terms belong to fixed subsets that stay together throughout the stages. We call each of these fixed subsets the \emph{core} of its group. We use the cores to construct a coarse partition, and then account for the exceptional terms on a finer one. Section~\ref{removaltree} will let us return to a fixed sum on the coarse interval.

\subsection{Finding subsets that stay together}\label{stagegaps}
Use the fixed coordinates $a_i,Tb_i$. On the two axes compute the gap weights of Section~\ref{global} before any discards. Choose an integer $j$ with $1\le j\le J_2$, and set
\[
         U_c=P^{J_1+24jJ_3},\qquad W_*=U_c P^{20J_3}.
\]
Here $J_2J_3\sim J_1$. In particular $\log(W_*^2)\le 10^{10} n^{2\gamma}\ell^{5/4}$ for large $n$, less than $(\log Y_s)/10$. The ranges $(U_c^2,W_*^2]$ are disjoint as $j$ varies. Minimize the combined weight of the two axes in this range, so that
\begin{equation}\label{twogap}
         \text{weight in }(U_c^2,W_*^2]\le 2n\log_2 n/J_2=O(Q).
\end{equation}
Cut both axes at gaps greater than $W_*^2$. Call each nonempty intersection of the resulting groups a parent group. Within each coordinate group choose a largest subgroup for the cut at $U_c^2$. The intersection of the two chosen subgroups in a parent is its core, possibly empty. The gap rule of Section~\ref{global} gives at most $O(Q)$ terms outside the cores in total. This designation removes no terms.

In stage $[-j'-1,-j']$ use the coordinates $a_i,T_{j'}b_i$ with $T_{j'}=Te^{-j'}$. For $1\le l\le J_3$ put
\[
          U=U_c P^{10J_3+l},\qquad V=P U^2 .
\]
On the fixed axes the corresponding ranges of gaps are $(U^2,V]$ and $(e^{j'}U^2,e^{j'}V]$. On each axis they are disjoint as $l$ varies and contained in the range in \eqref{twogap}, since $H_*\le J_3\log P$ for large $n$. Scaling the second axis preserves the gap weights. Choose $l$ in this stage to minimize their combined weight, which is $O(Q/J_3)=O(S)$.

Cut both stage axes at gaps greater than $U^2$. Call each nonempty intersection a stage group. On each axis retain a largest $U^2$ subgroup in each group cut at $V$. Set aside all stage groups lost by these two choices for actual removal this stage. There are $O(S)$ lost terms. The surviving coordinate groups have widths at most $n U^2$ and gaps greater than $V$.

Every stage group is contained in a parent, and each nonempty core is in a single stage group of its parent before the stage removals. Indeed on the fixed axes the cut thresholds are between $U_c^2$ and $W_*^2$. Thus a core can be temporarily removed only as a whole. We assign it to the stage group containing it. A stage group with no assigned core consists entirely of terms outside the cores. The same parent can have many such groups, but at most one group with a core.

\subsection{Choosing a grid in the plane of exponents}\label{follow}
Prepare one grid on each parent group and one on each stage group without an assigned core. All of these lists are taken before deletions. For each such list $D$ put $N=\max(S,|D|)$. Use Lemma~\ref{gridlemma} on both fixed axes $a_i,Tb_i$ with step $D_N=L_N/H_*$ and clearance $G_N=D_N n^{-2\gamma}\ell^{3/4}$. A stage group with an assigned core uses its parent's grid. All other stage groups use their own.

Use two lists of marked terms. Let $E_0$ consist of the marks from all parent grids. In stage $j'$ let $E^0_{j'}$ consist of marks from the grids of groups without assigned cores in this stage only. We have
\begin{equation}\label{gridmass}
       |E_0|+|E^0_{j'}|=O(n\cdot n^{-2\gamma}\ell^{3/4})=O(S).
\end{equation}
Indeed the parents are disjoint, as are the groups without assigned cores in any one stage. Delete $E_0$ throughout, and $E^0_{j'}$ only in that stage. The density estimates persist after any further deletions.

For each assigned grid denote its base list of deletions by $E_b$. This is $E_0$ for a parent grid and $E_0\cup E^0_{j'}$ for a grid of a group without an assigned core. Call each occupied square of the grid after these deletions a cell. The assigned grid and $N$ remain fixed even if $E_0$ deletes all terms of a core. Since $D_N<U_c^2$, no parent cell is split by any cut defining stage groups or cores, in either fixed coordinate. In a group using its parent's grid no term is deleted by $E^0_{j'}$, since all these marks are in other stage groups. Thus each surviving group after these deletions is a union of cells of its assigned grid. In particular the cells in the cores are fixed for all stages.

Call a stage group large if it has an assigned core and its parent's $N$ satisfies $N\ge Q$. All other groups are small. In a given stage
\[
        \sum_{\text{large}} N\le n,\qquad
        N=O(Q)\quad\text{for each small group}.
\]
The first bound holds because each large group uses a different parent. For the second use \eqref{twogap} for groups with no core. Also, among the small groups of size greater than $S$ the sum of $N$ is at most $2n$, counting parent lists once and lists with no core once.

\subsection{A curve for each cell}\label{curves}
In this subsection the index $i$ labels a cell. Write $F_i$ for the sum on that cell after deletion of $E_b$, $p_i$ for its number of terms and $f_i=x^{a_i}(1-x)^{b_i}$ for one term of the cell without its coefficient. We use $f_i$ as a reference for all the other terms in the cell. For a group without a core the formula below is used only during its assigned stage. In every case it defines a curve on the entire outer interval.
\begin{equation}\label{curvemodel}
    \mu_i=m_{S_{E_b}F_i/f_i}(0),\qquad
    g_i(z)=\log\mu_i+a_i(\log T+z)+b_i\log(1-Te^z).
\end{equation}
By independence $\mu_i>0$. For real $-H_*\le t\le0$, and also at complex centers within $.05$ of the interval,
\begin{equation}\label{pathcost}
             \log m_{S_{E_b}F_i/f_i}(t)=\log\mu_i+O(L_N).
\end{equation}
Indeed the retained exponent differences have absolute values at most $D_N$ on both fixed axes. Apply \eqref{pathmany} both ways over real distances at most $H_*$, and \eqref{moving} for the extra short displacement. The powers contribute $O(H_*D_N)=O(L_N)$. The list sizes are $O(N)$, and the remaining terms contribute at most
\[
  C\left(N^2(\log Y+H_*\ell)+N^{7/3}\ell^{2/3}(1+H_*)^{2/3}\right)=O(L_N).
\]
Here $N^{1/3}(1+H_*)^{2/3}=O(n^{1/2}\ell^{5/12})$. No size bound on removed exponents enters the estimate.

\subsection{Using the same curves after removal}\label{comparecells}
In stage $j^{\prime}$ set $E_*$ equal to $E_0\cup E^0_{j^{\prime}}$ together with the temporarily lost stage groups. Within a surviving stage group take any nonempty collection of cells and write $F'$ for their sum. Let $E$ contain $E_*$ and additional indices outside these cells. Suppose the extra indices within the group are whole cells and $|E|=O(N)$. Choose a reference $f_*$ anywhere in the group, not necessarily in the collection. We claim that at any real center $t$ in the stage,
\begin{equation}\label{models}
   \log m_{S_E F'/f_*}(t)
    =\log \nu(T)+\max_{i\ {\rm in\ collection}}
                  \big(g_i(t)-\log f_*(Te^t)\big)+O(L_N).
\end{equation}
The upper estimate holds also at complex centers within $.05$ of this stage, using real parts of logarithms. The number $\nu(T)$ in Section~\ref{extra} is taken for $E_b,E\setminus E_b$ and the shift by $f_*$. In particular it is common to all collections in the group with the same removal list and shift.

Indeed all group exponents after shifting satisfy
\[
           |a_i-a_*|+T|b_i-b_*|\le2e^{H_*}n U^2\le Y.
\]
For the extra removals outside the stage group, first separate the ones to either side of its first coordinate group and then those on either side of its second coordinate group. These cuts have gaps greater than $U^2$ by the stage grouping, even for temporarily lost terms. No other group remains. The grid density bound applies to the remaining comparisons. Equation~\eqref{further} therefore applies with base list $E_b$. Use \eqref{pathcost} and change the shift from $f_i$ to $f_*$. This changes the logarithms of the norms by the log modulus of $f_i/f_*$ at the center up to $O(1)$ since $\rho Y\ll1$. This proves \eqref{models}.
\subsection{The coarse and fine intervals}\label{twolevels}
All partitions include the stage boundaries. For each grid use the parameters
\[
           B_c=C_* L_N,\qquad B_f=B_c,
\]
with an absolute constant $C_*$ chosen sufficiently large below.

\stephead{Coarse intervals.} Apply Lemma~\ref{shared} with allowance $Q$ to the fixed families of cells of each core, using their numbers $p_i$ of terms as weights and $B=B_c$. Include the cores even in stages where they are temporarily removed. This gives
\begin{equation}\label{coarsenumber}
              O\big(H_*+\ell n/Q\big)
                          =O(n^{\gamma}\ell^{5/8})
\end{equation}
coarse intervals. Fix one, denoted $J_0$. For each surviving stage group denote by $A$ the terms outside its assigned core, if any, together with the cells of that core discarded by the lemma. For a group with no core take $A$ to be the entire group after deletion of $E_b$. All these sets consist of whole cells in the assigned grid. The terms of $A$ are still present. By \eqref{twogap} and the allowance of the lemma,
\begin{equation}\label{aside}
                         \sum |A|\le C Q
\end{equation}
over all surviving groups in the stage.

If a core has cells left outside $A$, let $g$ be its fixed maximizing curve. Write $H$ for the original sum on its remaining cells with $g_i\ge g-4B_c$ throughout $J_0$, including $g$. Write $D'$ for the sum on the other remaining core cells. They satisfy $g_i\le g-2B_c$ throughout. If both inequalities hold we keep the cell in $H$. When there is no such core, put $H=D'=0$ and omit $g$. The three parts $A,H,D'$ are fixed over $J_0$. The functions $H,D'$ have no operators applied to them yet.

Only points at distance at least $d_c=n^{-30}/U_c$ from the two ends of $J_0$ are needed for the fine analysis. We cover the other points separately in Section~\ref{ends}. If this leaves no interval of positive length, omit the fine analysis there.

\stephead{Fine intervals.} Within $J_0$ consider each group with $A$ nonempty. Use the cells in $A$, with their usual weights, together with the curve $g$ if present, with artificial weight $1+|A|$. By \eqref{aside} the total weight is $O(Q)$, and all formulas are fixed here. Use Lemma~\ref{shared} on this single interval with allowance $S$ and $B=B_f$. If the lemma would discard $g$, retain it and discard all the cells in $A$ in that group instead. This removes fewer terms and leaves a single curve, which satisfies the conclusion. If $A$ is empty we simply retain $g$ whenever present without any deletions. Thus there are $O(1+\ell Q/S)=O(n^{\gamma}\ell^{5/8})$ fine pieces per coarse interval and
\begin{equation}\label{stagesum}
                    O(n^{2\gamma}\ell^{5/4})
\end{equation}
fine intervals in total. At each the additional actual removals consist only of whole cells from the lists $A$ and contain at most $S$ terms.

On a fine interval $I$ keep for comparison all remaining cells of its fine family with curves within $4B_f$ of the fine maximum throughout $I$. If $g$ is included in this choice, include all of $H$. In every nonempty surviving group this gives a sum
\begin{equation}\label{type}
                         \epsilon H+F_{A'},\qquad
                \epsilon\in\{0,1\},\quad A'\subset A .
\end{equation}
Write $g_0$ for the fine maximum. All cells in the comparison sum satisfy
\[
                        g_0-8B_f\le g_i\le g_0
\]
on $I$, using also the coarse tolerance on $H$. All other cells still present satisfy $g_i\le g_0-2B_c$. Indeed $D'$ has this gap from $g$, and the fine test gives a gap of $2B_f$ for every excluded curve, including $g$ when $H$ is omitted. The comparison sum includes a maximizing cell.
\subsection{What a small difference between curves implies}\label{slowterms}
We give two observations used at both levels. Write $I$ for either interval, $d_I=|I|>0$, $t_c$ for its midpoint, $x_c=Te^{t_c}$. Suppose $g_0$ is the corresponding maximum and $-B'\le g_i-g_0\le0$ throughout, with $B'=8B_f$ for fine intervals or $B'=4B_c$ for coarse ones. For $u_i=g_i-g_0$,
\begin{equation}\label{curvature}
         x_c|\Delta b|d_I^2+|u_i'(t_c)|d_I\le C B' .
\end{equation}
Indeed $u_i''=-\Delta b\,x/(1-x)^2$ has constant sign and magnitude comparable to $x_c|\Delta b|$ as $d_I\le1$. Use the centered second difference at the endpoints and then a first difference. This controls $|u_i|$ by $C B'$ up to complex distance $c d_I$ from $I$ for a small absolute $c>0$, by Taylor's formula. It also gives a bound $C(B'/d_I+D_N)$ on the real absolute log slopes of all the individual terms relative to the reference of $g_0$, by adding the within-cell differences.

Let $F'$ be the comparison sum and use any removal list $E$ of length $O(N)$ leaving it intact. After shifting by the reference of $g_0$, each of its individual powers satisfies \eqref{thincoefs} with $B=C(B'+L_N)$ on $I$ and its enlargement by $d_I/20$. Indeed apply \eqref{curvature} and the second derivative bound, adding the within-cell differences in both coordinates. In the uses below $d_I\ge Y^{-2}$, and the shifted exponent sizes satisfy Section~\ref{thin} by the stage widths. On fine intervals we apply \eqref{finecount} or \eqref{centralcount} to $S_E F'/\exp(g_0)$. On coarse intervals we apply \eqref{coarsecount} or \eqref{centralcount} to $H$, including the case where a different fine comparison was used. The constant in $\exp(g_0)$ does not affect zeros or variation.
\subsection{Counting away from the endpoints}\label{interior}
Use
\[
                          d_f=n^{-30}/U,\qquad w=n^{-1000}/U .
\]
For a fine interval $I$, let $J$ consist of its points at distance at least $d_f$ from its ends and at least $d_c$ from the ends of its coarse interval. If empty or a single point, the endpoint intervals below suffice. Remove $E_*$ together with the cells actually discarded by the fine partition. Call this list $E$, with $q=O(S)$. It removes no terms of $H$ or $D'$.

Fix one nonempty remaining stage group. Let $h$ be its full sum after $S_E$, $h_0$ its comparison sum after $S_E$. We claim that
\begin{equation}\label{reducepiece}
 Z(h\text{ on the rectangle of size }10w\text{ about }J)
 \le Z(h_0\text{ on the rectangle of size }20w\text{ about }J).
\end{equation}
The argument condition of Proposition~\ref{addprop} holds for $h$ with the reference from $g_0$.

\begin{proof}
Divide by $\nu(T)e^{g_0}$. Write $p$ for the normalized $h_0$ and $q_*$ for the normalized $h-h_0$. On disks of radius $10^4w$ about any real point of $J$, \eqref{models} bounds both $\log|p|$ and $\log|p+q_*|$ above by $C L_N$ and gives lower samples with loss $C L_N$ within $\rho$. Moreover
\[
                            |q_*|\le\exp(-2B_c+C L_N).
\]
Indeed the real projections remain in $I$ and vertical displacement changes the real parts of the differences $g_i-g_0$ by $O(nU^2w^2)$, by the second derivative. For these bounds the constants are independent of $C_*$, since we use only the maximum and the gap for the excluded cells. Section~\ref{disk} gives the required argument bound since $L_N=O(n^3)$.

For every point $z_0$ of the smaller rectangle there is a circle about $z_0$ of radius between $w$ and $2w$ on which
\begin{equation}\label{goodlevel}
                          |p|\ge \exp(-C_1 L_N).
\end{equation}
At the nearest real point in $J$ use the proof of Section~\ref{disk} with radius parameter $100w$. On the candidate circles the nonvanishing part is bounded below in log modulus by $-O(L_N)$. A removed Blaschke factor with zero $\zeta$ has modulus at least $|z-\zeta|/(Cw)$. The mean over $w\le u\le2w$ of
\[
                     \log^+\frac{Cw}{|u-|z_0-\zeta||}
\]
is bounded by an absolute constant. Sum over $O(L_N)$ factors and choose one radius. This proves \eqref{goodlevel}. Choose $C_*$ large enough that $|q_*|<\frac14\exp(-C_1 L_N)$ throughout the larger rectangle.

There are only finitely many zeros to consider in the smaller rectangle. For each zero of $p+q_*$ choose one of these circles. The strict inequality $|q_*|<|p|$ persists for a small perturbation of each radius. On the boundary of the union of their disks use Rouch\'e's theorem as in Section~\ref{long}. All the disks are inside the larger rectangle. This proves \eqref{reducepiece}.
\end{proof}

For a small group of original stage size $k_0\le S$, use \eqref{straight} on the right in \eqref{reducepiece}. The slopes of the comparison terms in the shift by the fine reference are at most $n^{80}U$ by \eqref{curvature}, since $d_I\ge2d_f$. The bound is valid on the required extension of $J$, and the second exponents in this shift satisfy $|xb_i|\le C n U^2$ there. As in the proof of Lemma~\ref{phase} this gives bounded variation for each shifted power. Thus the zero count is $O(k_0 S^2)$. For a small group with $k_0>S$ we have $N=O(Q)$, hence $B=C(B'+L_N)=O(N n^{5/4}\ell^{13/8})$ for $B'=8B_f$. On a noncentral outer interval use \eqref{finecount}. On a central one use \eqref{centralcount}. The required rectangle fits since $|I|\ge2d_f\gg n^{10}w$. For $d_I=|I|$ and $\chi$ equal to one on a central outer interval and zero otherwise, the resulting bound is
\[
       O\left(N n\ell^{3/2}+N^{7/3}n^{1/12}\ell^{17/24}d_I^{2/3}
                                 +\chi N n^{23/20}\ell^{11/8}\right).
\]
For the noncentral estimate $N^2\ell/\alpha=O(N n\ell^{3/2})$ since $N=O(Q)$. For the central estimate use $\alpha=n^{-1/5}$, so $B\alpha=O(N n^{21/20}\ell^{13/8})$ and $N^2\ell/\alpha^2=O(N n^{23/20}\ell^{11/8})$. Summing over these groups using Section~\ref{follow}, and including $k_0\le S$, gives
\begin{equation}\label{smallcost}
       O\left(n^2\ell^{3/2}+n^{25/12}\ell^{29/24}d_I^{2/3}
                                  +\chi n^{43/20}\ell^{11/8}\right)
\end{equation}
per fine interval. The sum of the $d_I$ on one outer interval is at most $H_*$. Thus by H\"older's inequality and \eqref{stagesum}
\[
              \sum_I d_I^{2/3}\le C(n^{1/2}\ell^{5/4})^{1/3}H_*^{2/3}
                                      =O(n^{1/3}\ell^{5/6}).
\]
The total is $O(n^{5/2}\ell^{11/4}+\chi n^{53/20}\ell^{21/8})$ since $25/12+1/3<5/2$.

In a large group the same application of \eqref{curvature} gives \eqref{slow} for the comparison terms with $Z=U$. Their count on the right in \eqref{reducepiece} will be summed over many intervals below. To accommodate radius $20w$ in Lemma~\ref{phase} take the generic heights strictly between $30w$ and $40w$, with the same proof. All arguments of Section~\ref{complexremove} then apply with the inner rectangle of size $20w$.

Use Proposition~\ref{addprop} on $J$ with $h_{\rm out}=n^{18000}U^2$ in place of $h$, and with the surviving first coordinate groups reversed in sign. Their widths are at most $nU^2$, gaps exceed $V>3h_{\rm out}$, and $h_{\rm out}\ge n^{13000}/w^2$. Within one first group the slope intervals belonging to different second coordinate groups have gaps at least $e^{-1}V-nU^2$ since $x/(1-x)\ge e^{-1}T_{j^\prime}$. This exceeds $n^{1000}\sqrt{h_{\rm out}}$. The separate functions satisfy the individual cubic upper bound required in that proposition, including large groups, by \eqref{reducepiece} and \eqref{straight} applied to the comparison sums. Thus we can use the sharper counts upon summation. The contribution of the real removals in \eqref{real} and the additive terms in Proposition~\ref{addprop} fit \eqref{smallcost}.

\subsection{A disk estimate at an endpoint}\label{enddisk}
We give one estimate for use at both kinds of endpoints. For a real center $t_0$ put $x_0=Te^{t_0}$. Use the two coordinates
\[
                         a_i,\qquad \sigma_i=a_i-b_i x_0/(1-x_0).
\]
Let $Z\ge n^{20000}$, $d=n^{-30}/Z$, $w=n^{-1000}/Z$ and $h_Z=n^{18000} Z^2$. Suppose after $O(S)$ removals we have groups in the first coordinate with widths at most $C n Z^2$ and gaps at least $n^{29000} Z^2$. Within each use slope groups with widths at most $C n Z$ and gaps at least $n^{29000} Z$. Call each such intersection an endpoint group. Assume $C n Z^2\le Y/10$ for all needed absolute constants.

On a real interval within $2d$ of $t_0$, the hypotheses of Proposition~\ref{addprop} hold at $h_Z,w$ for the sums in these endpoint groups after the removals, with any term in each as reference. Moreover each endpoint group of size $k$ has a zero count on the required rectangle bounded by
\begin{equation}\label{endcost}
                C\min\{k(1+(S+k)^2),\ \max(k,S)^2\ell\}.
\end{equation}
Indeed after the reference shift every term has
\[
    |a_i|+x_0|b_i|\le C n Z^2,\qquad
       |a_i-b_i x/(1-x)|\le C(nZ+n Z^2d)=O(nZ)
\]
throughout a disk in the $z$ plane of radius $10^4d$, by differentiating the slope. Take $N=\max(k,S)$ and a sample of radius $d n^{-20}$ about $t_0$. We propagate to a disk of radius $100d$ using a regular starting point and target circle as for \eqref{tinyr}, with clearance $d n^{-40}$. Use \eqref{single} with averaging radius $n^5 d$. The displayed slope bound still holds there since $n Z^2 n^5 d\le nZ$. The power term is $O(nZd)=O(1)$, and the other contributions are $O(N^2\ell+n^{-5}N^{5/2})$. The conversion contributes $O(N\log Y)=O(N^2\ell)$ since $d\ge Y^{-2}$ and $N\ge S$. Thus Section~\ref{disk} gives the argument bound and the second estimate in \eqref{endcost}. Equation~\eqref{straight} gives the first. For the separation of two reference slopes within the same first group put $r=x/(1-x)$, $r_0=x_0/(1-x_0)$. Their difference is
\[
                      (r/r_0)\Delta\sigma+(1-r/r_0)\Delta a .
\]
Here $r/r_0=1+O(d)$, so the slope gap is at least $n^{29000}Z/2$, as required. These arguments use no size bound on the removed exponents.

\subsection{Covering all endpoints}\label{ends}
At each end $t_0$ of a coarse or a fine interval start afresh from the original list. Use the real interval of radius $d_c$ at the former and $d_f$ at the latter, clipped to the stage. For $1\le l\le J_1$ take $Z=n^{30000l}$. Choose $l$ minimizing the combined weights of the gaps in
\[
              (Z^2,n^{30000}Z^2]\ \text{on the first axis},\qquad
              (Z,n^{30000}Z]\ \text{on the slope axis}.
\]
These ranges are disjoint on each axis as $l$ varies. The rule of Section~\ref{global} permits discarding $O(n\ell/J_1)=O(S)$ terms and yields the hypotheses of Section~\ref{enddisk}. Indeed $Z\le n^{30000J_1}\le U_c\le U$, so $d_f\le d_c\le d$.

For $k\le S$ use the first bound of \eqref{endcost}, which is $O(kS^2)$. For $k>S$ use the second bound, since $k^2\ell\le k n\ell\le kS^2$. The endpoint groups are disjoint. Proposition~\ref{addprop} and \eqref{real} now give $O(n S^2)$ for the original sum at this endpoint, including the contribution $O(S^3+S)$ of removing terms. By \eqref{coarsenumber} and \eqref{stagesum} the total for all endpoints on one outer interval is
\[
              O\big(n^{1/2}\ell^{5/4}\cdot n S^2\big)
                            =O(n^{5/2}\ell^{11/4}).
\]
\subsection{Removing terms in a common order for a large group}\label{combining}
Fix a coarse interval $J_0$ and a large group of size parameter $N$. Take the nonempty fine interiors $J$ in this coarse interval. Their extensions by $d_f/10$ are disjoint and lie in $J_0$. From each we need a count for at most one sum of type \eqref{task}, by \eqref{type} and \eqref{reducepiece}. The lists $E_j$ of additional removals can vary, with size $O(S)$, and are disjoint from $H$. The sum $H$ and the list $A$ are fixed throughout. We apply \eqref{treecost} in blocks.

\stephead{Checking the additions.} We verify \eqref{dichotomy} for every term that could be added after the initial removals, with $Z=U$. Write $\Delta a,\Delta b$ for its differences from the fine reference. All terms from the same stage group satisfy $|x\Delta b|\le CnU^2$ throughout. Every other term that can be added comes from another surviving stage group, since the lost groups have already been removed in $E_*$. Therefore $|\Delta a|\ge V$ or $|x\Delta b|\ge cV$. On the two horizontal sides
\[
 \left|\Delta a-\Delta b\,x/(1-x)\right|
     \ge c w\big(|\Delta a|+|x\Delta b|\big)\ge n^{3000}U .
\]
Indeed $x/(1-x)$ has imaginary part of magnitude at least $c w |x|$ there, and the first exponent is real. The bound follows directly if the first exponent dominates, and otherwise from the imaginary part. The assumption \eqref{slow} for the terms being counted was checked in Section~\ref{interior}.

\stephead{Checking the last function.} Let $m_0$ denote the number of fine interiors here, counting them even if a particular large group makes no contribution. Use blocks of at most
\begin{equation}\label{blocksize}
            R_f=\left\lceil N/Q+|A|/S\right\rceil
\end{equation}
of these intervals, where $f$ indexes the stage group. The blocks may be in any order. In a block make the tree of Section~\ref{removaltree}, using only the intervals needed by this group. At its top the total number of removals is
\[
         O(R_f S+|A|)=O(S+N n^{-\gamma}\ell^{3/8}+|A|)=O(N)
\]
since $A$ belongs to this group. Within the group all extra removals are whole cells in $A$, and every such cell is removed at the top. Outside the group the removals can be arbitrary. Suppose $H$ is used. Use the reference of $g$ and let $E'$ be the full removal list at the top. By the last display and \eqref{aside}, $|E'|=O(Q)=O(N)$. Section~\ref{slowterms} gives \eqref{thincoefs} for $H$ with $B=C N^2n^{1/2}\ell^{5/4}$, since $B'=4B_c$ and $L_N=N^2n^{1/2}\ell^{5/4}$. The coarse interval has length at least $2d_c\ge Y^{-2}$. The heights of all required segments are less than $n^{-100}|J_0|$, and their margins satisfy the conditions in Section~\ref{thin} by construction.

On a noncentral outer interval use \eqref{coarsecount} for $S_{E'}H$ on $J_0$. We verify \eqref{parentpadding} with the original parent before any removals. For $i$ in $H$ and any original index $j$ satisfying \eqref{parentpadding}, the first and fixed scaled second differences satisfy
\[
        |a_i-a_j|\le n^{310},\qquad
               T |b_i-b_j|\le e^{H_*}n^{-9}.
\]
Both are smaller than $W_*^2$, so no gap defining the parent can separate them. All parts and lists in Section~\ref{localend} can be chosen once for this $J_0$ and parent, since $H$ and its reference are fixed for every block using them. Let $p_f(J_0)$ be the corresponding $p(J_0)$, zero if unnecessary. On a central outer interval use \eqref{centralcount} and put $p_f(J_0)=0$.

The sum of the variations at the top is bounded by a constant times
\begin{equation}\label{parentcost}
 U_f(J_0)=N^2\left(n^{1/4}\ell^{9/8}+
            n^{1/12}\ell^{17/24}p_f(J_0)^{1/3}+\chi n^{2/5}\ell\right).
\end{equation}
Here we used $\alpha=n^{-1/4}\ell^{-1/8}$ on the noncentral intervals, and $\alpha=n^{-1/5}$ on the central ones. On fine interiors where $H$ enters the comparison one may need to change the shift to the reference of $g_0$. Both references have bounded relative argument variation there by \eqref{slow}, since $g$ enters whenever $H$ does. The change contributes $O(1)$ per segment. Consequently \eqref{treecost} bounds the total for this block by
\begin{equation}\label{blockfinal}
                         C\left(U_f(J_0)+R_f^3 S^3\right).
\end{equation}
This also holds if $H$ is absent, by the stopping rule in Section~\ref{removaltree}.

\subsection{Summing over all outer intervals}\label{allsums}
There are $O(n^{1/4}\ell^{5/8})$ coarse intervals on each outer interval. Each has at most $m_0=O(n^{1/4}\ell^{5/8})$ fine interiors, by Section~\ref{twolevels}. The number of blocks for a parent is at most
\[
           1+m_0/R_f\le C n\ell/N
\]
per coarse interval since $R_f\ge N/Q$. Recall that $N$ for a large group is the size of its parent before the removals. Each parent gives at most one such group at any stage.

First sum the second term of \eqref{blockfinal}. On one coarse interval, for $j=2,3$, we have
\[
    \sum_f R_f^j\le C(n/Q+(n/Q+Q/S)^j)=O((n^{1/4}\ell^{-3/8})^j).
\]
The first term bounds the effect of rounding the block sizes up to integers. For the unrounded sizes use \eqref{aside}, disjointness of the parents and $\sum u_i^j\le(\sum u_i)^j$ for nonnegative $u_i$. Thus on a single outer interval the contribution of this term is at most
\[
 C n^{1/4}\ell^{5/8}\, S^3
   \left((n^{1/4}\ell^{-3/8})^3+n^{1/4}\ell^{5/8}(n^{1/4}\ell^{-3/8})^2\right)
                             =O(n^{5/2}\ell^{11/4}).
\]

For the first term of \eqref{blockfinal} sum over all pairs of a coarse interval and a large parent on it, over all outer intervals. For this sum write $p=p_f(J_0)$. Then
\[
              \sum N=O(n^{3/2}\ell^{1/4}),\qquad
              \sum\chi N=O(n^{5/4}\ell^{5/8}),\qquad
              \sum p=O(n\ell).
\]
The first two follow from $\sum_f N\le n$ on each coarse interval and the hypotheses of Proposition~\ref{shortprop}. The third is \eqref{sharedprefix}, since the parents are disjoint on each stage, the coarse intervals have disjoint interiors in one outer interval, and the outer intervals have bounded overlap. All grids used in Section~\ref{localend} were on the original exponents, independent of $T$. H\"older's inequality gives
\[
       \sum N p^{1/3}\le \left(\sum N^{3/2}\right)^{2/3}
                          \left(\sum p\right)^{1/3}
                          =O(n^{5/3}\ell^{1/2}).
\]
Multiplying \eqref{parentcost} by the bound for the number of blocks and summing gives at most
\[
 C n\ell\left(n^{1/4}\ell^{9/8}\sum N+
                 n^{1/12}\ell^{17/24}\sum N p^{1/3}+
                 n^{2/5}\ell\sum\chi N\right)
                             =O(n^{11/4}\ell^{19/8}).
\]

All remaining counts fit $O(n^{5/2}\ell^{11/4}+\chi n^{11/4}\ell^{19/8})$ on each outer interval. Indeed use the sum following \eqref{smallcost} on the fine interiors, and the bound from Section~\ref{ends} at the endpoints, including removals and additions. Since there are $O(n^{1/4}\ell^{-3/8})$ outer intervals and only a bounded number of central ones, this proves Proposition~\ref{shortprop}.
\clearpage
\section{Collecting the estimates}\label{powersummary}

We record where the final exponents enter. Recall that \(\ell=\log(en)\). On each half of \((0,1)\), Section~\ref{global} gives
\(O(n^{1/4}\ell^{-3/8})\) ordinary intervals and at most that many exceptional intervals after extension. Among the latter, only a bounded number have right endpoint at least \(n^{-100}\).

\stephead{Ordinary intervals.}
On each interval we removed \(O(K)\) terms, with \(K=\lceil n^{3/4}\ell^{11/8}\rceil\). A group of size \(s\) contributes at most \(O(s n^{3/2}\ell^{11/4})\) by Proposition~\ref{longprop}. The factor \(n^{3/2}\ell^{11/4}\) is of order \(K^2\). It occurs both when we differentiate a short list and when we count the coefficients retained in the Taylor approximation in \eqref{rankbound}. On the way to that approximation, the choice \(r=s n^{-1/2}\) in \eqref{initial} gives
\[
       r L\ell=s n^{3/2}\ell^{11/4},
       \qquad s^3/r=s^2 n^{1/2}\le s n^{3/2}.
\]
Summing over the groups and including the \(O(K^3)\) contribution from the removals gives \(O(n^{5/2}\ell^{11/4})\) per interval.

\stephead{Exceptional intervals.}
For the smaller groups and the endpoints of the subdivisions we use \eqref{smallcost} and \eqref{endcost}. For larger groups, counting every polynomial anew on each interval would lose the saving. Instead, \eqref{sharedprefix} bounds the sum of the weighted counts of roots of the common polynomials by \(O(n\ell)\). This is the step that allows the sum involving \(p^{1/3}\) in Section~\ref{allsums} to be bounded by \(O(n^{5/3}\ell^{1/2})\). In its contribution to \eqref{parentcost} after summing over blocks, the powers of \(n\) and \(\ell\) are respectively
\[
    1+\frac1{12}+\frac53=\frac{11}4,
       \qquad 1+\frac{17}{24}+\frac12=\frac{53}{24}<\frac{19}8.
\]
The first term of \eqref{parentcost} gives the larger logarithmic exponent \(1+9/8+1/4=19/8\).

\begin{center}
\small
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}ll@{}}
\toprule
Contribution & Bound\\
\midrule
One ordinary interval & \(O(n^{5/2}\ell^{11/4})\)\\
One noncentral exceptional interval, apart from \eqref{parentcost} & \(O(n^{5/2}\ell^{11/4})\)\\
All central intervals, apart from \eqref{parentcost} & \(O(n^{11/4}\ell^{19/8})\)\\
Sum of the bounds \eqref{parentcost} over all blocks & \(O(n^{11/4}\ell^{19/8})\)\\
\bottomrule
\end{tabular}
\end{center}

For each of the first two rows we multiply by the number of intervals. In both cases the product is bounded by a constant times
\[
            n^{1/4}\ell^{-3/8}\, n^{5/2}\ell^{11/4}
                              =n^{11/4}\ell^{19/8}.
\]
The other two rows are already totals. This completes the proof of Theorem~\ref{main}.

\clearpage
\section{What remains open}\label{questions}

The two bounds imply that \(N(3,m)/m\) grows without bound and \(N(3,m)/m^3\) tends to zero. Yet the upper estimate divided by the lower estimate still grows like
\[
                     m^{7/4}(\log m)^{11/8}.
\]
The gap is large enough to leave all three of the following questions open.

\subsection*{Can one obtain a quadratic upper bound?}
The natural target is
\[
                             N(3,m)=O(m^2).
\]
Section~\ref{powersummary} separates two difficulties. Even if one could sum over all distances from zero without the factor \(m^{1/4}\), the estimates on a single ordinary interval would still have power \(5/2\). For a group with \(s\) comparable to \(m\), ignoring logarithms, the two terms in \eqref{initial} have sizes \(rm^2\) and \(m^3/r\). Their product is \(m^5\). At least one is therefore at least \(m^{5/2}\), whatever the radius \(r\). One specific question is whether one can estimate the zeros near the real axis without summing the effect of every polynomial root in every row of the differential system.

\subsection*{Can the lower bound gain a fixed power of \(m\)?}
Is there an absolute \(\delta>0\) for which \(N(3,m)\ge m^{1+\delta}\) for all sufficiently large \(m\)? The construction in Section~\ref{construction} uses the terms of a completed group again when the next larger group is half complete. At each depth the sizes of the left halves sum to \(DS/2\). Even improving the number of certified crossings from \((s-1)/10\) to any fixed multiple of \(s\) in each gap would still give only a logarithmic gain by this count. A new construction might use more intervals for the same terms, or produce more crossings in a single interval.

\subsection*{How large must the exponents be?}
The examples use the simple first equation \(X^d+Y=1\), but the integer \(d\) and the exponents of the other polynomial can be very large. For \(d=1\) the linear bound in Section~\ref{reduction} applies. If \(Q\) has total degree \(D_Q\), then \(Q(X,1-X^d)\) has degree at most \(dD_Q\). Thus \(R\) isolated intersections require \(dD_Q\ge R\). How close can this elementary restriction come to being attained when \(R\) is of order \(m\log m\)?

Even if a quadratic upper bound were proved, it would leave open whether \(N(3,m)\) grows faster than \(m\) times every fixed power of \(\log m\). Determining the true order of growth remains the central problem.

\bigskip
\noindent\textit{Use of AI.} OpenAI's ChatGPT was used extensively in developing the arguments, checking intermediate calculations and preparing the manuscript. The proofs do not rely on numerical experiments.

\clearpage
\pdfbookmark[1]{References}{biblio}

\end{document}